\makeatletter
\AddToHook{package/thm-restate/after}{%
  \@ifundefined{newcounteralias}{}{%
    \renewcommand\thmt@autorefsetup{%
      \@xa\def\csname\thmt@envname autorefname%
      \@xa\endcsname\@xa{\thmt@thmname}%
    }%
  }%
}
\makeatother
\documentclass[a4paper,USenglish,cleveref,thm-restate]{lipics-v2021}
\hideLIPIcs

\title{A Polynomial-Time Approximation Scheme for Two-Dimensional Geometric Knapsack Without Rotations}
\titlerunning{A PTAS for 2D Geometric Knapsack Without Rotations}

\author{Stefano {Huber}}{Università della Svizzera Italiana, Dalle Molle Institute for Artificial Intelligence, Switzerland}{stefano.huber@usi.ch}{https://orcid.org/0009-0001-7592-6401}{}%

\author{Klaus {Jansen}}{Kiel University, Germany}{kj@informatik.uni-kiel.de}{https://orcid.org/0000-0001-8358-6796}{}

\author{Lis {Pirotton}}{Kiel University, Germany}{lpi@informatik.uni-kiel.de}{https://orcid.org/0009-0001-4984-3696}{}

\authorrunning{S. Huber, K. Jansen, and L. Pirotton} %

\Copyright{Stefano Huber, Klaus Jansen, and Lis Pirotton} %



\crefname{observation}{Observation}{Observations}
\Crefname{observation}{Observation}{Observations}
\crefname{claim}{Claim}{Claims}
\Crefname{claim}{Claim}{Claims}

\usepackage{mathtools}
\usepackage{xspace}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc,patterns}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\area}{\mathrm{area}}
\newcommand{\Lin}{L_{\mathrm{in}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\eps}{\varepsilon}
\newcommand{\dotcup}{\mathbin{\dot\cup}}

\newcommand{\calB}{\mathcal{B}}

\newcommand{\calL}{\mathcal{L}}
\newcommand{\calU}{\mathcal{U}}

\newcommand{\hor}{\mathrm{hor}}
\newcommand{\ver}{\mathrm{ver}}
\newcommand{\len}{\ell}                          
\newcommand{\thi}{t}                             
\newcommand{\problem}[1]{\textnormal{\textsc{#1}}\xspace}
\newcommand{\TwoDK}{\problem{2D Knapsack}}
\newcommand{\StackP}{\problem{Stack Packing}}

\makeatletter
\newcommand{\ps@fullversion}{%
  \def\@oddhead{\normalfont\small\sffamily A PTAS for 2D Geometric Knapsack Without Rotations\hfil\thepage}%
  \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\begin{document}
\maketitle
\pagestyle{fullversion}
\thispagestyle{plain}
\raggedbottom

\begin{abstract}
Given a rectangular knapsack and axis-parallel rectangular items with profits, we seek a maximum-profit subset that admits a packing by translations. We give a polynomial-time approximation scheme for this problem without rotations. For every fixed $\eps>0$, the algorithm returns a packing of profit at least $\mathrm{OPT}/(1+\eps)$ in time polynomial in the binary input length, without enlarging the knapsack. The dimensions and profits may be rational. A published polynomial-time bound for arbitrary profits is $13/7+\eps$ (Kar, Khan and Wiese, STOC~2026). A companion manuscript gives $5/3+\eps$.

We show that a near-optimal packing can be represented by a bounded number of containers and interlocking stacks. To obtain these stacks we cut the Z-bends of thin corridors by shifting parts of neighboring strips in a coordinated way. We then reorganize the stack lists so that at every thickness threshold the thinner packets form a bounded number of runs. Two nested dynamic programs use these runs to process one scale at a time. The number of states is polynomial in the number of items for fixed accuracy, and the coordinates have polynomial encoding length.
\end{abstract}

\section{Introduction}\label{sec:intro}

The two-dimensional geometric knapsack problem combines the selection of valuable items with the geometric constraints of placing them in a limited space.
An instance consists of an axis-aligned rectangular knapsack $K=[0,W]\times[0,H]$ and $n$ rectangular items with positive dimensions and nonnegative profits.
After the preprocessing (see \cref{sec:prelim}), we assume that $K=[0,1]\times[0,1]$ and that each item $i\in I$ has width $w_i\in(0,1]$, height $h_i\in(0,1]$, and profit $p_i\in\R_{>0}$.
The objective is to select a subset $S\subseteq I$ and assign each selected item a position $(x_i,y_i)$ such that
\[
  [x_i,x_i+w_i]\times[y_i,y_i+h_i]\subseteq K\qquad\forall i\in S,
\]
the interiors of the selected rectangles are pairwise disjoint, and the total profit $p(S)\coloneqq\sum_{i\in S}p_i$ is maximized.
Boundary contacts are allowed.
We study the fixed-orientation version, which we call \TwoDK: items may be translated, but their widths and heights may not be interchanged, i.e., they may not be rotated.
We write $\OPT$ for the maximum feasible profit; an $\alpha$-approximation returns a feasible packing of profit at least $\OPT/\alpha$.
All input numbers $W,H,w_i,h_i,p_i$ are rational and encoded in binary, and we write $\Lin$ for the total binary encoding length of the instance.

Geometric feasibility creates a difficulty beyond the selection problem.
A bound on the total area is necessary but does not ensure that the selected rectangles can be packed; in particular, long horizontal and vertical items may obstruct each other even when each occupies little area.
The problem is strongly NP-hard~\cite{LeungTWYC90}. Even a fully polynomial-time approximation scheme would imply $\mathrm{P}=\mathrm{NP}$. Indeed, for $n$ unit-profit squares, setting $\eps=1/(2n)$ distinguishes a packing of all the squares from an optimum of at most $n-1$, by integrality.
Whether a PTAS exists has been a central open question of the area~\cite{ChristensenKPT17,GalvezGIHKW21,KarKW26}.

\subsection{Related Work}

For arbitrary profits, Caprara and Monaci~\cite{CapraraM04} gave a polynomial-time $(3+\eps)$-approximation for \TwoDK.
Jansen and Zhang~\cite{JansenZ04soda,JansenZ07} improved the ratio to $2+\eps$; for the cardinality case, where all profits are equal, they gave a simpler algorithm with the same guarantee~\cite{JansenZ04swat}.
G{\'a}lvez, Grandoni, Ingala, Heydrich, Khan and Wiese~\cite{GalvezGIHKW21} obtained $17/9+\eps$ for arbitrary profits and $558/325+\eps$ in the cardinality case, breaking the factor-two barrier.
They also proved a limitation of container packings~\cite[Lemma~12]{GalvezGIHKW21}. For each fixed $0<\xi<1/2$ there are unit-profit instances in an $N\times N$ square on which a $(2-\xi)$-approximation requires $\Omega(\xi\log N)$ containers of the horizontal, vertical and area types with area smallness at most $1/2$ (see \cref{def:container}). Singletons can be treated as horizontal containers. Thus a bound depending only on the accuracy cannot suffice for these types.
Their key new object was the \emph{L-packing}, a packing of long items into an L-shaped region at the boundary of the knapsack, for which they gave a PTAS.
Kar, Khan and Wiese~\cite{KarKW26} improved the polynomial-time guarantee for arbitrary profits to $13/7+\eps$. A companion manuscript~\cite{FiveThirds26} gives bounds of $5/3+\eps$ for arbitrary profits and $3/2+\eps$ for unit profits.

For a square knapsack, Buchem, Deuker and Wiese~\cite{BuchemDW24} give near-linear-time and dynamic algorithms with ratios $2+\eps$ without rotations and $17/9+\eps$ with rotations.

Larger running times permit stronger bounds.
G{\'a}lvez, Grandoni, Khan, Ram{\'i}rez-Romero and Wiese~\cite{GalvezGKRW21} obtained a $(4/3+\eps)$-approximation in pseudo-polynomial time $(nN)^{O_\eps(1)}$ for integral data and an $N\times N$ knapsack, using L-shapes and spirals.
Adamaszek and Wiese~\cite{AdamaszekW15} gave a quasi-polynomial-time approximation scheme (QPTAS) for quasi-polynomially bounded integer data. Their corridor decomposition is the starting point of our structural argument.

For a square knapsack with $90^\circ$ rotations, Kar, Khan and Wiese~\cite{KarKW26} obtained a polynomial-time $190/127+\eps$ approximation for arbitrary profits and a PTAS for unit profits. Independent rescaling of the two axes would change the rotation constraint, so the shape of the knapsack matters in these comparisons.
Deciding whether some $k$ of the $n$ items fit is W[1]-hard parameterized by $k$, with or without rotations~\cite{GrandoniKW19}. There are parameterized approximation schemes for unit profits with rotations in a square~\cite{GrandoniKW19} and, without rotations, for $w_i\ge h_i$ with polynomially bounded integral dimensions and bounded knapsack aspect ratio~\cite{MariPP23}.

Other special cases admitting approximation schemes include a bounded ratio between the largest and smallest profit densities~\cite{BansalCJPS09} and square items. For squares see~\cite{BakerCCL83,LanDHZB13} for earlier work, \cite{JansenZ04swat} for unit profits, \cite{JansenS12} for a weighted PTAS and~\cite{HeydrichW19} for an efficient PTAS. For higher-dimensional cubes see~\cite{Harren09,JansenKLS22}.
Under resource augmentation the solution is compared with the optimum for the original knapsack. There are schemes allowing a factor $1+\eps$ increase in both dimensions~\cite{FishkinGJS08} or in only one~\cite{JansenS09}. Heydrich and Wiese~\cite{HeydrichW19} also give an efficient scheme under augmentation.
For the guillotine optimum there is a QPTAS for unit profits with quasi-polynomially bounded integer data~\cite{AbedCCKPSW15}, and a pseudo-polynomial-time approximation scheme~\cite{KhanMSW21}.

\subsection{Our Contribution}

Our result applies to arbitrary aspect ratios and exact capacities.

\begin{restatable}{theorem}{mainthm}\label{thm:main}
For every fixed $\eps>0$, there is an algorithm for two-dimensional geometric knapsack without rotations that computes a packing of profit at least $\OPT/(1+\eps)$ in time $n^{O_\eps(1)}\cdot\mathrm{poly}(\Lin)$, where $\Lin$ is the binary encoding length of the input.
\end{restatable}

The polynomial degree may depend on the requested accuracy. Throughout the paper $O_\eps(1)$ denotes a quantity bounded in terms of $\eps$ alone.
Some dependence of the exponent on $\eps$ is unavoidable under a standard hypothesis: Kar, Khan, and Wiese~\cite{KarKW26} show that, assuming the $k$-Sum conjecture, every approximation scheme for the problem needs time $n^{\Omega(1/\eps)}$, even in the cardinality case.
We follow the terminology and several reductions of~\cite{FiveThirds26}. For clarity we give the proofs needed here beyond the published inputs, including a proof of the obstacle version of the corridor partition in \cref{app:obstacles}.
We now briefly describe the key components of the proof.

\subparagraph*{Stacks.}
In the example behind the container lower bound~\cite[Lemma~12]{GalvezGIHKW21}, wide items piled at the bottom of the knapsack and tall items lined up along its left side interlock. Their order of alternation in the common corner matters.
We call such a pile a \emph{stack}.
Our central object is a system of a bounded number of stacks, each of which may interlock with at most two others, one at each end; this includes L-shapes, U-shapes, spirals and rings.
We define a purely combinatorial problem, \StackP, in which each stack is a list of items and each corner is an \emph{interleaving} of two lists (\cref{sec:model}).

\subparagraph*{Structure.}
We show that a near-optimal packing consists of a bounded number of containers and a solution of \StackP for a bounded number of stacks (\cref{thm:structure}).
We start from the corridor decomposition of~\cite{AdamaszekW15,GalvezGIHKW21}, refined to avoid a bounded number of fixed rectangles.
A corridor is a path or cycle of thin rectangular strips.
Two obstacles have to be overcome.
First, corridors contain \emph{Z-bends}, in which the two neighbors of a strip continue on opposite sides.
At a Z-bend, the items of the middle strip are constrained from one side at one end and from the other side at the other end, so they do not form a stack.
A cut across a strip at such a bend can meet many valuable items. Although spirals and Z-shaped corridors can be treated in the pseudo-polynomial setting~\cite{GalvezGKRW21}, here we need a representation whose size depends only on the accuracy.
We show that all Z-bends can be cut with a loss of an $\eps$ fraction (\cref{thm:zigzag,cor:acute}): after deleting a thin, cheap part of a strip, the remainder of the strip can be shifted sideways, which gives its neighbors room in their long direction; this room suffices to separate a neighbor from a thin slice of the strip by a straight line.
Choosing the slices such that the gained room and the thickness of the slices match is the technical core of this part.
Second, the dimensions of the corridors are not comparable with the dimensions of the knapsack, because the decomposition is applied in a distorted coordinate system.
We show how to control the thickness of all items relative to their strip and the depth by which they enter the corners (\cref{lem:corridors}).

\subparagraph*{Algorithm.}
The pseudo-polynomial algorithm of~\cite{GalvezGKRW21} uses knapsack coordinates to describe boxes in spirals. We seek a polynomial-size family of coordinates for interlocking stacks.
Our algorithm for \StackP (\cref{thm:stack}) works with binary-encoded numbers.
Its main idea is the following.
After discarding a low-profit residue of thickness classes, we partition the vertical items into blocks by width. Each packet in a higher block is thicker than all packets in a solution from lower blocks together.
We mark a low-profit set that meets the first $k$ eligible packets for every block threshold with at least $k$ such packets. Moving thinner packets into the space of earlier marked packets yields a bounded number of runs simultaneously at all thresholds (\cref{lem:runs}).
A dynamic program can therefore process the blocks in order and store only a bounded number of coordinates per stack.
The horizontal stacks do not have this structure with respect to the blocks of the vertical ones; here we use that, in a suitable normal form, the position of a horizontal item in its list is determined by its width, so that the horizontal items that have to be inserted together with a block of vertical items are those whose widths lie in a bounded number of intervals (\cref{lem:outer}).
Inserting one block is again a problem with many scales, now in the heights of the horizontal items, and it is solved by a second dynamic program of the same kind.
At the innermost level, a comparison solution has only $O(\log n)$ step positions and colors after grouping. Each color may still have polynomially many options. We enumerate the interleavings and optimize the choices by a dynamic program over subsets of colors (\cref{lem:colored}).

\subparagraph*{How the representations fit together.}
A strip is a geometric rectangle. A track describes the progress of a transverse cut through it. After bending paths have been separated, each surviving rectangular piece becomes a stack in a layout. Its list records individual items and auxiliary rectangles. In the algorithm a packet represents a set of items, and a charged step represents a packet or reserved space. Each edge orders the steps of its two stacks. At a stage boundary we remember only where these orders alternate between completed and pending steps.

\subparagraph*{Organization.}
\Cref{sec:prelim} contains the preliminaries.
\Cref{sec:model} defines \StackP.
\Cref{sec:structure} proves the structural theorem, \cref{sec:algorithm,sec:cycles} give the algorithm for \StackP, and \cref{sec:together} combines the two parts.

\section{Preliminaries}\label{sec:prelim}

\subparagraph*{Notation.}
For an item $i\in I$, write $\area(i)\coloneqq w_ih_i$. For a set of items $X\subseteq I$, let
\[
  p(X)\coloneqq\sum_{i\in X}p_i,\qquad \area(X)\coloneqq\sum_{i\in X}\area(i).
\]
For a rectangular region $B$, $w(B)$ and $h(B)$ denote its width and height, and $\area(B)\coloneqq w(B)h(B)$.
A \emph{packing} $\Pi$ consists of a selected item set and a placement of it with pairwise disjoint interiors inside the knapsack, and $p(\Pi)$ is the profit of the selected set.
We write $[m]\coloneqq\{1,\dots,m\}$ and $\dotcup$ for a disjoint union.
Throughout, a \emph{constant} is a quantity that depends only on the accuracy $\eps$, and not on the number of items, their sizes, or their profits; we also say that such a quantity is \emph{bounded}.
We write $O_{\eps}(\cdot)$ for bounds whose hidden factor is a constant in this sense.

\subparagraph*{Preprocessing.}
We discard every item of profit zero and every item that does not fit into the knapsack on its own, and we scale the knapsack to $K=[0,1]^2$.
The scaling may stretch the two axes by different factors.
This is harmless because items are never rotated: a width remains a width and a height remains a height.
Discarding these items preserves the optimum. Scaling gives a profit-preserving bijection for the remaining items and increases the encoding length by at most a polynomial factor.
From now on, every item satisfies $0<w_i,h_i\le 1$ and $p_i>0$, and $n\coloneqq\abs{I}\ge 2$ (instances with fewer items are trivial).

\subsection{Containers}\label{sec:containers}

We use the container framework of G{\'a}lvez et al.~\cite{GalvezGIHKW21} in the notation of~\cite{FiveThirds26}.

\begin{definition}[Container packing]\label{def:container}
A \emph{container} is a rectangle $C\subseteq K$ of size $a_C\times b_C$ together with a \emph{type} (horizontal, vertical, area, or singleton).
A set of items $S$ is \emph{packed in} $C$ if the items of $S$ are placed inside $C$ with pairwise disjoint interiors and, depending on the type of $C$, the following holds:
\begin{itemize}
  \item \emph{Horizontal:} the items are stacked on top of each other, i.e., their $y$-intervals have pairwise disjoint interiors.
  \item \emph{Vertical:} the items are placed side by side, i.e., their $x$-intervals have pairwise disjoint interiors.
  \item \emph{Area with smallness $\delta\in(0,1)$:} every $i\in S$ satisfies $w_i\le\delta a_C$ and $h_i\le\delta b_C$.
  \item \emph{Singleton:} $\abs{S}\le 1$.
\end{itemize}
A \emph{container packing} of $S$ consists of containers $C_1,\dots,C_m$ with pairwise disjoint interiors and a partition $S=S_1\dotcup\dots\dotcup S_m$ such that $S_j$ is packed in $C_j$ for every $j\in[m]$.
\end{definition}

We use exact tests for horizontal and vertical containers and a sufficient area bound for small items.
The second part of the following lemma is the classical guarantee of the Next-Fit-Decreasing-Height algorithm (NFDH).

\begin{lemma}[What fits into a container {\cite[Theorem~8]{GalvezGIHKW21}}, cf.\ {\cite{FiveThirds26}}]\label{lem:fits}
Let $C$ be a container of size $a_C\times b_C$ and let $S$ be a set of items.
\begin{enumerate}
  \item If $C$ is horizontal, then $S$ can be packed in $C$ if and only if $w_i\le a_C$ for all $i\in S$ and $\sum_{i\in S}h_i\le b_C$. The vertical case is symmetric.
  \item If $C$ is an area container with smallness $\delta<1/2$, every $i\in S$ satisfies $w_i\le\delta a_C$ and $h_i\le\delta b_C$, and $\area(S)\le(1-2\delta)a_Cb_C$, then NFDH packs $S$ in $C$.
\end{enumerate}
In both cases, a packing can be computed in polynomial time if the conditions hold.
\end{lemma}

\begin{theorem}[Steinberg's packing criterion~\cite{Steinberg97}]\label{thm:steinberg}
Let $X$ be a nonempty set of items, and let $w_{\max}\coloneqq\max_{i\in X}w_i$ and $h_{\max}\coloneqq\max_{i\in X}h_i$. If
\[
  w_{\max}\le u,\qquad h_{\max}\le v,\qquad 2\area(X)\le uv-\max\{2w_{\max}-u,0\}\cdot\max\{2h_{\max}-v,0\},
\]
then $X$ can be packed into a $u\times v$ rectangle.
\end{theorem}

The next lemma states that if a box is enlarged slightly in one direction, then almost all profit packed in it can be rearranged into a bounded number of containers.

\begin{lemma}[Resource augmentation {\cite[Lemmas~11 and~54]{GalvezGIHKW21}}]\label{lem:ra}
There are absolute constants $C_{\mathrm{RA}}\ge 1$ and $0<r_{\mathrm{RA}}\le 1/C_{\mathrm{RA}}$ such that the following holds.
For every $s\in(0,r_{\mathrm{RA}}]$, if a set of items $X$ has a packing in a box of size $u\times v$, then there is a subset $X'\subseteq X$ with
\[
  p(X')\ge(1-C_{\mathrm{RA}}\,s)\,p(X)
\]
that has a container packing in a box of size $u\times(1+s)v$ with at most $N_{\mathrm{RA}}(s)$ containers, where $N_{\mathrm{RA}}(s)$ depends only on $s$, and whose area containers have smallness at most $s$.
The symmetric statement, with a box of size $(1+s)u\times v$, holds as well.
\end{lemma}

Here we use the profit bound of Lemma~11 and the area-container smallness specified immediately after Lemma~54 in Appendix~C of~\cite{GalvezGIHKW21}. Only the existence and number of the containers matter at this point. Independent positive scalings of the axes preserve each container type and relative smallness, so the formulation for rectangles follows from that for squares. See also~\cite{FiveThirds26}.

\subsection{Elementary Tools}\label{sec:tools}

The following two tools are standard; we state them in the form of~\cite{FiveThirds26}.

\begin{lemma}[Weighted gap selection, cf.\ {\cite[Lemma~6]{GalvezGIHKW21}}]\label{lem:gap}
Suppose that each item $i\in X$ is associated with at most $q$ positive real numbers, called its \emph{measurements}.
For thresholds $a_0>a_1>\dots>a_k>0$, let $M_j$ be the set of items with at least one measurement in $(a_{j+1},a_j]$.
Then some $j\in\{0,\dots,k-1\}$ satisfies $p(M_j)\le\frac{q}{k}\,p(X)$.
\end{lemma}
\begin{proof}
Each measurement belongs to at most one gap, so $\sum_{j=0}^{k-1}p(M_j)\le q p(X)$. Average over $j$.
\end{proof}

\begin{lemma}[Protection of valuable exceptions]\label{lem:protect}
Let a set of items $X$ have profit $p(X)>0$, let $0<\theta<1$, and start with the protected set $A=\emptyset$.
Let $b\colon\Z_{\ge 0}\to\Z_{\ge 0}$ be a function that depends only on the fixed parameters, and not on the instance.
Suppose a construction yields, for every protected set $A\subseteq X$, a set of exceptions $E(A)\subseteq X\setminus A$ with $\abs{E(A)}\le b(\abs{A})$.
Whenever $p(E(A))>\theta\,p(X)$, replace $A$ by $A\cup E(A)$ and restart.
There are fewer than $1/\theta$ enlargements, and the terminal protected set has size bounded by a constant that depends only on $\theta$ and $b$.
At termination, $p(E(A))\le\theta\,p(X)$.
\end{lemma}
\begin{proof}
The increments are pairwise disjoint and each has profit strictly greater than $\theta p(X)$. This bounds their number. Starting with $B_0=0$, the recurrence $B_{i+1}=B_i+\max_{0\le j\le B_i}b(j)$ bounds the size after $i+1$ increments without any monotonicity assumption on $b$.
\end{proof}

Finally, we use a standard derandomization tool.
For integers $n\ge k\ge 1$, an \emph{$(n,k)$-family of perfect hash functions} is a family $\mathcal{H}$ of functions $[n]\to[k]$ such that for every $S\subseteq[n]$ with $\abs{S}\le k$ some $f\in\mathcal{H}$ is injective on $S$.

\begin{theorem}[Naor, Schulman, and Srinivasan~\cite{NaorSS95}]\label{thm:hash}
An $(n,k)$-family of perfect hash functions of size $e^{k}k^{O(\log k)}\log(2n)$ can be constructed deterministically in time polynomial in $n$ and the size of the family.
In particular, for $k=O(\log n)$, the size and the construction time are $n^{O(1)}$.
\end{theorem}

\section{Stack Packings}\label{sec:model}

In this section we define the combinatorial problem that the algorithm solves, show that its solutions are packings, and prove an exchange lemma that is used throughout.

\subsection{The Problem \StackP}

In a horizontal \emph{stack}, items lie one above another. In a vertical stack, they lie side by side.
Two perpendicular stacks can share a corner. An \emph{interleaving} records the order in which the two stacks occupy space in that corner.
See \cref{fig:model}.

\begin{definition}[\StackP]\label{def:stack}
An instance of \StackP consists of the following.
\begin{itemize}
  \item A simple bipartite graph $G=(S_{\hor}\dotcup S_{\ver},E)$ of maximum degree two. Its vertices are called \emph{stacks}. Those in $S_{\hor}$ are \emph{horizontal} and those in $S_{\ver}$ are \emph{vertical}. We write $S\coloneqq S_{\hor}\dotcup S_{\ver}$, and $u\sim s$ if $\{s,u\}\in E$.
  \item For every stack $s$, a \emph{span} $L_s>0$ and a \emph{thickness budget} $T_s>0$.
  \item A finite set $\calB$ of \emph{bins}; every bin $b$ has a capacity $\mathrm{cap}_b\ge 0$.
  \item A finite set $J$ of items. Every item $j\in J$ is a rectangle with width $w_j>0$, height $h_j>0$ and profit $p_j>0$. For every $j$ there is a set $\mathrm{El}(j)\subseteq S\cup\calB$ of stacks and bins for which $j$ is \emph{eligible}, and a cost $c_{j,b}\ge 0$ for every bin $b\in\mathrm{El}(j)$.
\end{itemize}
For an item $j$ and a stack $s$, the \emph{length} and the \emph{thickness} of $j$ in $s$ are
\[
  (\len_j,\thi_j)\coloneqq\begin{cases}(w_j,h_j) & \text{if } s\in S_{\hor},\\ (h_j,w_j) & \text{if } s\in S_{\ver}.\end{cases}
\]
Whenever we write $\len_j$ and $\thi_j$, the stack is clear from the context.

A \emph{solution} consists of
\begin{itemize}
  \item pairwise disjoint sets $J_s\subseteq J$ for $s\in S$ and $J_b\subseteq J$ for $b\in\calB$, where every item is eligible for the stack or bin it is assigned to;
  \item for every stack $s$, a linear order of $J_s$, called the \emph{list} of $s$, and
  \item for every edge $\{s,u\}\in E$, an \emph{interleaving}, a linear order of $J_s\dotcup J_u$ that extends the lists of $s$ and of $u$.
\end{itemize}
We do not require a single linear order extending the interleavings on all edges of a cycle.
For $j\in J_s$ and $u\sim s$, let $x_{u,j}$ be the total thickness of the items of $J_u$ that precede $j$ in the interleaving of $\{s,u\}$.
The solution is \emph{feasible} if
\begin{align}
  \sum_{j\in J_b}c_{j,b}&\le\mathrm{cap}_b &&\text{for every bin } b, \label{eq:bin}\\
  \sum_{j\in J_s}\thi_j&\le T_s &&\text{for every stack } s, \label{eq:budget}\\
  \len_j+\sum_{u\sim s}x_{u,j}&\le L_s &&\text{for every stack } s \text{ and every } j\in J_s. \label{eq:length}
\end{align}
Its profit is the total profit of all assigned items, and the goal is to maximize the profit.
\end{definition}

We call~\eqref{eq:length} the \emph{length test} of $j$.
It says that $j$ has to make room, at each end of its stack, for those items of the neighboring stack that come before $j$ in the interleaving.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.52,font=\small]
  \draw[gray!60,dashed] (0,0) rectangle (10,3);
  \draw[gray!60,dashed] (0,0) rectangle (3,8);
  \filldraw[fill=blue!18,draw=blue!60!black] (0,0) rectangle (10,1); \node at (6,0.5) {$a_1$};
  \filldraw[fill=blue!18,draw=blue!60!black] (1,1) rectangle (9.5,2); \node at (6,1.5) {$a_2$};
  \filldraw[fill=blue!18,draw=blue!60!black] (3,2) rectangle (9,3); \node at (6,2.5) {$a_3$};
  \filldraw[fill=orange!25,draw=orange!70!black] (0,1) rectangle (1,8); \node at (0.5,5) {$b_1$};
  \filldraw[fill=orange!25,draw=orange!70!black] (1,2) rectangle (2,7.5); \node at (1.5,5) {$b_2$};
  \filldraw[fill=orange!25,draw=orange!70!black] (2,2) rectangle (3,7); \node at (2.5,5) {$b_3$};
  \draw[very thick,red!75!black] (0,0)--(0,1)--(1,1)--(1,2)--(3,2)--(3,3);
  \fill[red!75!black] (0,0) circle (3pt);
  \node[below left] at (0,0) {outer vertex};
  \draw[<->] (10.5,0)--(10.5,3) node[midway,right] {$T_s$};
  \draw[<->] (0,-0.6)--(10,-0.6) node[midway,below] {$L_s$};
  \draw[<->] (0,8.5)--(3,8.5) node[midway,above] {$T_u$};
  \draw[<->] (-0.6,0)--(-0.6,8) node[midway,left] {$L_u$};
  \node[right] at (10.9,2.4) {stack $s$};
  \node[right] at (3.2,7.6) {stack $u$};
  \draw[<->] (0,2.5)--(3,2.5);
  \node[fill=white,inner sep=1pt] at (1.5,2.5) {\scriptsize $x_{u,a_3}$};
\end{tikzpicture}
\caption{A horizontal stack $s$ with list $(a_1,a_2,a_3)$ and a vertical stack $u$ with list $(b_1,b_2,b_3)$, realized in an L-shaped layout. The interleaving is $(a_1,b_1,a_2,b_2,b_3,a_3)$; it can be read off the red staircase, which starts at the outer vertex of the corner. The item $a_3$ is preceded by all three items of $u$, so $x_{u,a_3}=\thi_{b_1}+\thi_{b_2}+\thi_{b_3}$, and its length test is $\len_{a_3}+x_{u,a_3}\le L_s$. The item $b_2$ is preceded by $a_1$ and $a_2$, so it has to stay above them.}
\label{fig:model}
\end{figure}

\subsection{From Solutions to Packings}

A solution of \StackP becomes a packing once the stacks are drawn as strips that overlap exactly in their corners.

\begin{definition}[Layout]\label{def:layout}
Consider an instance of \StackP with graph $G$.
A \emph{layout} assigns to every stack $s$ a rectangle $R_s\subseteq K$, its \emph{strip}, together with one of its two longitudinal sides, called its \emph{outer side}.
For a horizontal stack $s$, we write $R_s=X_s\times Y_s$, call the interval $X_s$ the \emph{long interval} and $Y_s$ the \emph{transverse interval} of $s$, and the outer side is the bottom or the top side of $R_s$.
For a vertical stack, $Y_s$ is the long and $X_s$ the transverse interval, and the outer side is the left or the right side.
Here and below, the term \emph{long} specifies the longitudinal direction, irrespective of which side is longer.
The \emph{outer endpoint} of the transverse interval is its endpoint on the outer side.
We require:
\begin{enumerate}
  \item\label{lay:size} For every stack $s$, the long interval has length at least $L_s$ and the transverse interval has length at least $T_s$.
  \item\label{lay:corner} For every edge $\{s,u\}$, the transverse interval of $u$ is contained in the long interval of $s$, and the outer endpoint of the former is an endpoint of the latter; the same holds with the roles of $s$ and $u$ exchanged. (Hence $R_s\cap R_u$ is the product of the two transverse intervals; we call it the \emph{corner} of $s$ and $u$, and its vertex that lies on both outer sides the \emph{outer vertex}.)
  \item\label{lay:ends} If a stack $s$ has two neighbors, then the outer endpoints of their transverse intervals are different endpoints of the long interval of $s$.
  \item\label{lay:disjoint} The strips of non-adjacent stacks have disjoint interiors.
\end{enumerate}
\end{definition}

In \cref{fig:model}, the outer sides are the bottom side of $R_s$ and the left side of $R_u$.
Requirement~\ref{lay:corner} says that each of the two strips ends exactly at the outer side of the other.
Note that both corners of a stack with two neighbors use the \emph{same} outer side; this is what makes the list of a stack meaningful at both of its ends.

\begin{lemma}[Realization]\label{lem:realize}
Given a layout and a feasible solution of an instance of \StackP, one can compute in polynomial time a placement of all items assigned to stacks such that every item of $J_s$ lies in $R_s$ and all placed items have pairwise disjoint interiors.
\end{lemma}

\begin{proof}
Let $s$ be a horizontal stack. For a vertical stack, exchange the two axes.
Let $X_s=[\alpha,\beta]$, and assume that the outer side of $R_s$ is its bottom side $y=\gamma$ (if it is the top side, reflect the following description).
For $j\in J_s$, let $\theta_j$ be the total thickness of the items that precede $j$ in the list of $s$.
We place $j$ at
\[
  [\alpha+x^{-}_j,\ \alpha+x^{-}_j+\len_j]\times[\gamma+\theta_j,\ \gamma+\theta_j+\thi_j],
\]
where $x^{-}_j\coloneqq x_{u,j}$ if $s$ has a neighbor $u$ such that $\alpha$ is the outer endpoint of the transverse interval of $u$, and $x^{-}_j\coloneqq 0$ otherwise.
Define $x^{+}_j$ analogously for the endpoint $\beta$.
By requirement~\ref{lay:ends}, $x^-_j+x^+_j=\sum_{u\sim s}x_{u,j}$.

\emph{The item lies in $R_s$.} By~\eqref{eq:budget} and requirement~\ref{lay:size}, $\theta_j+\thi_j\le T_s\le\abs{Y_s}$. By~\eqref{eq:length} and requirement~\ref{lay:size},
\begin{equation}\label{eq:rightend}
  \alpha+x_j^-+\len_j\le\alpha+L_s-x_j^+\le\beta-x_j^+ .
\end{equation}

\emph{Items of the same stack} have $y$-intervals with pairwise disjoint interiors by the definition of $\theta_j$.

\emph{Items of adjacent stacks.} Let $u\sim s$, $j\in J_s$ and $j'\in J_u$. By requirement~\ref{lay:corner}, the outer endpoint of the transverse interval $X_u$ of $u$ is $\alpha$ or $\beta$; assume that it is $\alpha$ (the case of $\beta$ is symmetric and uses~\eqref{eq:rightend}).
Then $X_u=[\alpha,\alpha']$ with outer side $x=\alpha$, and the $x$-interval of $j'$ is $[\alpha+\theta_{j'},\alpha+\theta_{j'}+\thi_{j'}]$.
Also by requirement~\ref{lay:corner}, the long interval $Y_u$ of $u$ has the endpoint $\gamma$, and since $\gamma=\min Y_s$ and $Y_s\subseteq Y_u$, we have $Y_u=[\gamma,\gamma']$.
If $j'$ precedes $j$ in the interleaving, then $x_{u,j}\ge\theta_{j'}+\thi_{j'}$, so $j$ starts at an $x$-coordinate of at least $\alpha+\theta_{j'}+\thi_{j'}$, where $j'$ ends.
If $j$ precedes $j'$, then $x_{s,j'}\ge\theta_j+\thi_j$, and $j'$ starts at a $y$-coordinate of at least $\gamma+\theta_j+\thi_j$, where $j$ ends.
In both cases the interiors are disjoint.

\emph{Items of non-adjacent stacks} lie in strips with disjoint interiors by requirement~\ref{lay:disjoint}.
\end{proof}

\subsection{The Exchange Lemma}

The following lemma lets us replace a list by any eligible, available set of items that is \emph{dominated} by the old list. For every length threshold, the new items longer than the threshold must be together at most as thick as the corresponding old items.
In particular, taking the same set, we may sort a list by non-increasing length, placing its longest items at the outer side.

\begin{lemma}[Exchange]\label{lem:exchange}
Consider a feasible solution of an instance of \StackP and a stack $s$ with list $J_s$.
Let $Y$ be a set of items that are eligible for $s$ and are not assigned to any other stack or bin, such that
\begin{equation}\label{eq:tail}
  \sum_{j\in Y:\ \len_j>z}\thi_j\ \le\ \sum_{j\in J_s:\ \len_j>z}\thi_j\qquad\text{for every } z\ge 0 .
\end{equation}
Then there is a feasible solution in which the list of $s$ consists of the items of $Y$ in order of non-increasing length, all other lists and all bins are unchanged, and the interleavings of the edges not incident to $s$ are unchanged.
\end{lemma}

\begin{proof}
If $Y=\emptyset$, erase the items of $J_s$ from their list and the incident interleavings. All charges to neighboring items can only decrease.
Suppose henceforth that $Y\ne\emptyset$.
For a set $Z$ of items and $z\ge 0$ write $\tau_Z(z)\coloneqq\sum_{j\in Z:\len_j\ge z}\thi_j$.
Since the sets are finite, \eqref{eq:tail} applied to thresholds slightly below $z$ gives $\tau_Y(z)\le\tau_{J_s}(z)$ for every $z>0$.
Let $y_1,\dots,y_m$ be the items of $Y$ in order of non-increasing length, and let $\Theta_q\coloneqq\sum_{r=1}^q\thi_{y_r}$ for $0\le q\le m$.
Then $\Theta_m=\tau_Y(\len_{y_m})\le\tau_{J_s}(\len_{y_m})\le T_s$, so \eqref{eq:budget} holds for the new list.

\emph{New interleavings.} Let $u\sim s$.
For $j'\in J_u$, let $a_{j'}\coloneqq x_{s,j'}$ be the thickness of $s$ that $j'$ sees in the old solution; it is non-decreasing along the list of $u$.
In the new interleaving of $\{s,u\}$, the item $y_q$ precedes $j'\in J_u$ if and only if $\Theta_q\le a_{j'}$.
This is consistent with both lists, because $\Theta_q$ is increasing in $q$ and $a_{j'}$ is non-decreasing along the list of $u$.

\emph{Items of the neighbors.} In the new solution, $j'\in J_u$ is preceded by a prefix $y_1,\dots,y_q$ with $\Theta_q\le a_{j'}$.
So it sees at most the thickness of $s$ that it saw before, and nothing changes at its other neighbor.
Its length test still holds.

\emph{Items of $Y$.} Fix $y_q$ and put $z\coloneqq\len_{y_q}$.
All of $y_1,\dots,y_q$ have length at least $z$, hence $0<\Theta_q\le\tau_Y(z)\le\tau_{J_s}(z)$.
In particular, $J_s$ contains an item of length at least $z$; let $i^\ast$ be the last such item in the old list of $s$.
All items of $J_s$ of length at least $z$ precede $i^\ast$ or are equal to it, so the total thickness of the items up to and including $i^\ast$ in the old list is at least $\tau_{J_s}(z)\ge\Theta_q$.
Now let $u\sim s$ and let $j'\in J_u$ precede $y_q$ in the new interleaving, that is, $a_{j'}<\Theta_q$.
Then $j'$ preceded $i^\ast$ in the old interleaving: otherwise it would have seen $i^\ast$ and all items before it, which gives $a_{j'}\ge\Theta_q$.
Hence $x^{\mathrm{new}}_{u,y_q}\le x^{\mathrm{old}}_{u,i^\ast}$ for every $u\sim s$, and
\[
  \len_{y_q}+\sum_{u\sim s}x^{\mathrm{new}}_{u,y_q}\ \le\ \len_{i^\ast}+\sum_{u\sim s}x^{\mathrm{old}}_{u,i^\ast}\ \le\ L_s .
\]
So the length test of $y_q$ holds.
\end{proof}

We can apply the lemma simultaneously to pairwise nonadjacent stacks, for instance all horizontal stacks, provided their replacement sets are pairwise disjoint and meet the hypotheses of the lemma.
Each edge order changes at most once. If an unchanged stack has two modified neighbors, the two charges against each of its items can only decrease.

\section{From an Optimal Packing to Stack Packings}\label{sec:structure}

We reduce an optimal packing to a layout with boundedly many containers and stacks, at a small loss in profit.
First we obtain thin corridors and bound the penetration of their items into the corners (\cref{sec:corridors}).
We then remove the Z-bends (\cref{sec:zigzag}) and turn the remaining pieces into lists and containers (\cref{sec:lists}).

\subsection{Thin Corridors with Small Corner Penetration}\label{sec:corridors}

We use the corridor framework of~\cite{AdamaszekW15,GalvezGIHKW21}, following the formulation in~\cite[Appendix~C]{FiveThirds26}. We give the geometric conventions explicitly.

\subparagraph*{Corridors.}
A \emph{corridor} consists of a path (\emph{open} corridor) or a cycle (\emph{closed} corridor) of axis-parallel rectangles in $K$, called \emph{strips} or subcorridors.
A strip $S$ has a specified longitudinal direction, horizontal or vertical, and \emph{thickness} $T_S$ in the perpendicular direction.
The \emph{width} of the corridor is the largest thickness of its strips.
Consecutive strips are perpendicular. They meet in a \emph{corner}, the product of their transverse intervals, which occupies an end of each strip.
In particular, after reflections and a translation, a turn from a horizontal to a vertical strip has the form
\[
  [0,L]\times[0,b],\qquad [0,a]\times[0,L'],\qquad
  Q=[0,a]\times[0,b].
\]
The \emph{outer vertex} of this corner $Q$ is $(0,0)$ and its \emph{inner vertex} is $(a,b)$.
The two corners of a strip with two neighbors are at opposite ends and have disjoint interiors. Nonconsecutive strips have disjoint interiors.
The portions of the longitudinal sides on the boundary of the corridor are its \emph{longitudinal edges}.

A closed corridor runs between two nested simple rectilinear polygons. The boundary of an open corridor may touch itself. In particular, two boundary edges can coincide along a segment. We retain both edges as cuts, even where the planar union of the strips fills both sides of the segment. An item lies \emph{inside} a corridor if it is contained there and its interior meets no such boundary edge.
We allow contact between boundaries throughout. A curve \emph{cuts} an item if it meets the interior of the item, and two rectangles \emph{meet} if their intersection has positive area.

A \emph{boundary curve} in a corner is a monotone rectilinear curve in the corner from the outer to the inner vertex. An end edge of an open corridor serves as the boundary curve at that end.
The \emph{private region} of a strip is the closed part between its two boundary curves.
For instance in $Q$ above the horizontal strip receives the part to the right of the curve and the vertical strip the part above it. The private regions cover the corridor and have pairwise disjoint interiors.
A strip with two neighbors is \emph{acute} if both neighbors continue on the same side of it (a U-bend) and \emph{obtuse} if they continue on opposite sides (a Z-bend). A strip with at most one neighbor is acute. See \cref{fig:corridor}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.5,font=\small]
  \fill[gray!10] (0,0) rectangle (2,7);
  \fill[gray!10] (0,0) rectangle (12,2);
  \fill[gray!10] (10,0) rectangle (12,6);
  \fill[gray!10] (10,4) rectangle (18,6);
  \draw[thick] (0,7)--(0,0)--(12,0)--(12,4)--(18,4)--(18,6)--(10,6)--(10,2)--(2,2)--(2,7)--cycle;
  \draw[dotted] (2,0)--(2,2)--(0,2);
  \draw[dotted] (10,0)--(10,2)--(12,2);
  \draw[dotted] (10,4)--(12,4)--(12,6);
  \draw[very thick,red!75!black] (0,0)--(0.6,0)--(0.6,0.7)--(1.3,0.7)--(1.3,1.4)--(2,1.4)--(2,2);
  \draw[very thick,red!75!black] (12,0)--(11.2,0)--(11.2,0.9)--(10.5,0.9)--(10.5,2)--(10,2);
  \draw[very thick,red!75!black] (10,6)--(10,5.3)--(10.8,5.3)--(10.8,4.6)--(12,4.6)--(12,4);
  \filldraw[fill=blue!18,draw=blue!60!black] (0.6,0.05) rectangle (11.2,0.65);
  \filldraw[fill=blue!18,draw=blue!60!black] (1.3,0.75) rectangle (10.5,1.35);
  \filldraw[fill=blue!18,draw=blue!60!black] (2.1,1.45) rectangle (9.9,1.95);
  \filldraw[fill=orange!25,draw=orange!70!black] (0.05,0.75) rectangle (0.55,6.8);
  \filldraw[fill=orange!25,draw=orange!70!black] (0.65,1.45) rectangle (1.25,6.5);
  \filldraw[fill=orange!25,draw=orange!70!black] (10.55,2.05) rectangle (11.15,4.55);
  \filldraw[fill=orange!25,draw=orange!70!black] (11.25,0.95) rectangle (11.95,4.4);
  \filldraw[fill=blue!18,draw=blue!60!black] (10.85,4.65) rectangle (17.8,5.25);
  \filldraw[fill=blue!18,draw=blue!60!black] (10.05,5.35) rectangle (17.5,5.9);
  \node at (6,-0.65) {$S_2$ (acute)};
  \node[rotate=90] at (-0.68,4.6) {$S_1$ (acute)};
  \node (obtusethree) at (7.25,4.0) {$S_3$ (obtuse)};
  \draw[->] (obtusethree.east)--(10.4,3.4);
  \node at (15,6.65) {$S_4$ (acute)};
  \draw[<->] (2,2.5)--(10,2.5) node[midway,above] {core of $S_2$};
  \draw[<->] (12.5,0)--(12.5,2) node[midway,right] {$T_{S_2}$};
  \fill (0,0) circle (3pt);
  \node[below left] at (0,0) {outer vertex};
  \fill (2,2) circle (3pt);
\end{tikzpicture}
\caption{An open corridor with three corners (dotted). The black dots mark the outer and inner vertices of the first corner. The red staircases separate the two families of items at each corner. Both neighbors of $S_2$ extend upward, whereas the neighbors of $S_3$ extend in opposite directions. The arrow shows the core of $S_2$ when both its corners are active.}
\label{fig:corridor}
\end{figure}

\subparagraph*{The protected grid.}
Fix a packing of a set $X$ in $K$ and a set $U\subseteq X$ of \emph{protected} items.
The edge coordinates of the protected items, together with $0$ and $1$, define a grid with $m_x$ columns and $m_y$ rows, where $m_x,m_y\le 2\abs{U}+1$. Each cell is either covered by a protected item or \emph{free}~\cite[protected grid]{FiveThirds26}.
The \emph{uniform map} $F=(f_x,f_y)\colon K\to K$ is the piecewise affine increasing map that sends the columns to columns of equal width $1/m_x$ and the rows to rows of equal height $1/m_y$.
We call the image under $F$ the \emph{stretched picture} and write $\tilde w_i$ and $\tilde h_i$ for the width and height of the image of an item $i$.
Both $F$ and $F^{-1}$ preserve axis-parallel rectangles, containment, disjointness of interiors, and the relations left/right and below/above.
Consequently they preserve the strip orientations and the types of bends, and map boundary curves and private regions to boundary curves and private regions.
Lengths and thicknesses can change.

We need the following form of the corridor partition around obstacles from~\cite[Appendix~C, corridor partition around obstacles]{FiveThirds26}, building on~\cite{AdamaszekW15} and~\cite[Appendix~B]{GalvezGIHKW21}.

\begin{lemma}[Corridor partition around obstacles]\label{lem:obstacles}
There is an absolute constant $c_{\mathrm{cor}}\ge1$ with the following property.
Let $\eps_{\mathrm{cor}},\delta_{\mathrm{cor}}>0$ and $s\in\Z_{\ge0}$.
Let $X$ be a set of items packed in $K$ such that every item has width larger than $\delta_{\mathrm{cor}}$ or height larger than $\delta_{\mathrm{cor}}$.
Let $\mathcal{P}$ be a set of at most $s$ rectangles in $K$, the \emph{obstacles}, with pairwise disjoint interiors, each of width and height larger than $\delta_{\mathrm{cor}}$ and interior-disjoint from all items of $X$.
Then there is a partition of $K$ into the rectangles of $\mathcal{P}$ and corridors, with pairwise disjoint interiors, and there are sets $X_{\mathrm{cross}}\subseteq X_{\mathrm{corr}}\subseteq X$ with the following properties.
\begin{enumerate}
  \item $p(X_{\mathrm{corr}})\ge(1-c_{\mathrm{cor}}\,\eps_{\mathrm{cor}})\,p(X)$.
  \item Every item of $X_{\mathrm{corr}}\setminus X_{\mathrm{cross}}$ lies inside one corridor at its given position, respecting all cuts.
  \item $\abs{X_{\mathrm{cross}}}$ and the number of corridors are bounded by a constant depending only on $\eps_{\mathrm{cor}}$, $\delta_{\mathrm{cor}}$ and $s$;
  \item every corridor has width at most $\delta_{\mathrm{cor}}$ and at most $b_{\mathrm{cor}}$ bends, for a constant $b_{\mathrm{cor}}$ depending only on $\eps_{\mathrm{cor}}$ and $s$.
\end{enumerate}
\end{lemma}

A proof is given in \cref{app:obstacles}.

\begin{lemma}[Strip assignment and boundary curves]\label{lem:strip-curves}
Suppose items are packed inside a corridor and each has a side longer than the width of the corridor.
Each such item lies in a single strip parallel to that side. There are boundary curves that cut no item and put every item in the private region of its strip.
\end{lemma}

\begin{proof}
We recall the argument of~\cite[Appendix~C, boundary curves]{FiveThirds26}.
Let the width of an item exceed the corridor width. Intersect the item's interior with a horizontal line avoiding the vertices of the strips.
The resulting segment cannot lie across a vertical strip outside its corners, since there it would be confined between two longitudinal edges at distance at most the corridor width.
It must therefore lie in a horizontal strip. As the line moves through the item, the strip cannot change.
Indeed, a transition from one horizontal strip to another would have to pass through their common vertical neighbor, since contact of boundary edges is a cut.
The whole horizontal section at the transition would then have to fit in the width of this neighbor.
In a four-strip cycle, where there are two such neighbors, the two horizontal strips are separated by the positive height of the inner rectangle.
This proves the assertion for wide items. Interchanging the axes proves it for tall ones.

Use the coordinates of $Q$ above.
Any horizontal item meeting the corner extends to its right edge and beyond, and any vertical item meeting it extends to its top edge and beyond.
Write the intersection of each vertical item with $Q$ as $[u,v]\times[t,b]$ and extend it to $[0,v]\times[t,b]$.
No horizontal item's interior meets the interior of an extension. In fact, a horizontal item reaching to the left of $v$ at a level above $t$ would intersect the original vertical item in positive area.
Take the lower and right staircase of the union of extensions, completing it along the left and top edges of $Q$ from $(0,0)$ to $(a,b)$.
For the empty union use those two edges.
The curve separates the two sets, including when items touch it. Choosing these curves independently at all corners proves the claim.
\end{proof}

\subparagraph*{Active corners and cores.}
We shall keep some corners \emph{active}. At each inactive corner one strip receives the entire corner and the other is shortened by it. We break the adjacency there and regard the resulting strips as paths or cycles joined only at active corners. These are the \emph{components}, including isolated strips.
For a resulting strip $S$, the \emph{core} is the rectangle left after trimming its active corners at both ends where present. We write $C_S$ for its longitudinal length. Thus a corner received in full forms part of the core.

\begin{lemma}[Thin corridors]\label{lem:corridors}
For all $\eta,\lambda\in(0,1/10]$ there is a constant $\kappa_1=\kappa_1(\eta,\lambda)$ such that the following holds for every optimal packing $O^\ast$ with $\OPT>0$.
There are
\begin{itemize}
  \item a set $U\subseteq O^\ast$ of at most $\kappa_1$ protected items with its grid, and a number $\tau>0$;
  \item in every free cell $C$, a rectangle $\mathrm{Res}(C)\subseteq C$ of size $\tau w(C)\times\tau h(C)$, the \emph{reserve} of $C$;
  \item components with at most $\kappa_1$ strips in total, at most $\ceil{1/\eta}$ strips per component, positive core lengths and a boundary curve at every active corner, and
  \item disjoint sets $O_{\mathrm{as}},O_{\mathrm{def}}\subseteq O^\ast\setminus U$, an assignment of every item of $O_{\mathrm{as}}$ to a strip, and an assignment of every item of $O_{\mathrm{def}}$ to a free cell,
\end{itemize}
such that the components have pairwise disjoint interiors and are interior-disjoint from the protected items and the reserves.
The following properties hold. Containment in a strip refers to the given positions in $O^\ast$.
\begin{enumerate}
  \item\label{tc:profit} $p(U)+p(O_{\mathrm{as}})+p(O_{\mathrm{def}})\ge(1-6\eta)\OPT$.
  \item\label{tc:private} Every item assigned to a strip $S$ lies in the private region of $S$ and has thickness (its size across $S$) at most $\lambda T_S$. No boundary curve of an active corner cuts an assigned item.
  \item\label{tc:pen} Every item assigned to $S$ lies in the core of $S$ extended by $\lambda C_S$ at each end of $S$ that has an active corner.
  \item\label{tc:def} For every free cell $C$, the items of $O_{\mathrm{def}}$ assigned to $C$ can be packed into $\mathrm{Res}(C)$ as an area container with smallness $\eta$.
\end{enumerate}
\end{lemma}

To obtain property~\ref{tc:pen} we compare each item with the \emph{widest} column and the \emph{tallest} row that it meets.
The usual cell-wise classification alone permits penetration much larger than the core length (\cref{rem:classification}).

\begin{proof}
We describe one \emph{round} of a construction for a given protected set $U$ and then apply \cref{lem:protect}.
Let $s\coloneqq\abs{U}$, $\bar m\coloneqq 2s+1\ge\max\{m_x,m_y\}$ and $\tau\coloneqq\eta/(4\bar m^2)$.
A round sets aside three kinds of exceptions. Only the terminal round incurs any profit loss.

\emph{Order of the parameters.}
For a proposed upper threshold $x\in(0,\tau^2/16]$, apply the bounds of \cref{lem:obstacles} with
\[
  \eps_{\mathrm{cor}}=\eta/c_{\mathrm{cor}},\qquad
  \delta_{\mathrm{cor}}=\lambda x/(2\bar m),\qquad
  \text{at most } s+\bar m^2 \text{ obstacles}.
\]
Write $c_1(x)$ and $c'_1(x)$ for positive integer bounds on the total number of strips and on $\abs{X_{\mathrm{cross}}}$, respectively. For the former we may multiply the bound on the number of corridors by $b_{\mathrm{cor}}+2$.
These bounds depend only on $s,\eta,\lambda,x$, so we can now prescribe the lower threshold
\begin{equation}\label{eq:gs}
  g_s(x)\coloneqq\min\Bigl\{\frac{x}{2},\ \eta\tau,\,
       \frac{\tau^2}{4(12+25c_1(x)+c_1(x)/\lambda)}\Bigr\}.
\end{equation}

\emph{Classification.}
For an unprotected item $i$, let $W_i$ be the largest width of a column that $i$ meets and $H_i$ the largest height of a row that $i$ meets. Choose a maximizing column and row, breaking ties arbitrarily, and let $C^\ast(i)$ be their intersection.
Since $i$ is a rectangle, it meets $C^\ast(i)$, so $C^\ast(i)$ is free.
The measurements of $i$ are $w_i/W_i$ and $h_i/H_i$.
Let $a_0\coloneqq\tau^2/16$, $a_{j+1}\coloneqq g_s(a_j)$ and $k_{\mathrm{gap}}\coloneqq\ceil{2/\eta}$.
By \cref{lem:gap} with $q=2$, there is $j<k_{\mathrm{gap}}$ such that the unprotected items with a measurement in $(a_{j+1},a_j]$ have profit at most $\eta\OPT$.
We delete them and put $\eps_\ell\coloneqq a_j$ and $\eps_s\coloneqq a_{j+1}$.
Use the above parameters for $x=\eps_\ell$. In particular, $\delta_{\mathrm{cor}}=\lambda\eps_\ell/(2\bar m)$ and we abbreviate $c_1=c_1(\eps_\ell)$ and $c'_1=c'_1(\eps_\ell)$.
Every column that $i$ meets has width at most $W_i$, and $f_x$ has slope $1/(m_xw(c))$ on a column $c$. Hence
\begin{equation}\label{eq:stretchlb}
  \tilde w_i\ \ge\ \frac{w_i}{m_xW_i}\ \ge\ \frac{1}{\bar m}\cdot\frac{w_i}{W_i},\qquad\text{and symmetrically}\qquad \tilde h_i\ge\frac{1}{\bar m}\cdot\frac{h_i}{H_i}.
\end{equation}
A remaining unprotected item is
\begin{itemize}
  \item an \emph{exception of the first kind} if $\tilde w_i>\delta_{\mathrm{cor}}$ and $\tilde h_i>\delta_{\mathrm{cor}}$; these items have disjoint images of area more than $\delta_{\mathrm{cor}}^2$, so there are fewer than $1/\delta_{\mathrm{cor}}^2$ of them;
  \item a \emph{horizontal bar} if it is not such an exception and $w_i>\eps_\ell W_i$; then $\tilde w_i>\eps_\ell/\bar m>\delta_{\mathrm{cor}}$ by~\eqref{eq:stretchlb}, hence $\tilde h_i\le\delta_{\mathrm{cor}}$;
  \item a \emph{vertical bar} if it is not such an exception and $h_i>\eps_\ell H_i$; then $\tilde h_i>\delta_{\mathrm{cor}}\ge\tilde w_i$;
  \item \emph{small} otherwise; then $w_i\le\eps_sW_i=\eps_s\,w(C^\ast(i))$ and $h_i\le\eps_s\,h(C^\ast(i))$, and $\tilde w_i\le\delta_{\mathrm{cor}}$ or $\tilde h_i\le\delta_{\mathrm{cor}}$.
\end{itemize}
An item cannot be a horizontal and a vertical bar, because then it would be an exception of the first kind by~\eqref{eq:stretchlb}.

\emph{Reserves.}
Let $i$ be a bar or a small item, say with $\tilde h_i\le\delta_{\mathrm{cor}}$, and let $C$ be a free cell.
Since $f_y$ is affine on the row of $C$ with slope $1/(m_yh(C))$, the part of $i$ in this row has height at most $\bar m\,\delta_{\mathrm{cor}}\,h(C)\le\tau h(C)$.
Place a rectangle of size $\tau w(C)\times\tau h(C)$ in $C$ with its lower left vertex chosen uniformly at random among the positions for which it lies in $C$.
By projecting to the $y$-axis, it meets $i$ with probability at most $2\tau/(1-\tau)\le3\tau$; the same bound holds by projecting to the $x$-axis if $\tilde w_i\le\delta_{\mathrm{cor}}$.
Doing this independently in all free cells, the expected profit of the bars and small items that meet a rectangle is at most $3\bar m^2\tau\OPT\le\eta\OPT$.
We fix positions for which the profit is at most the expectation, call the rectangles the reserves, and delete the bars and small items that meet a reserve.

\emph{Corridors.}
Apply \cref{lem:obstacles} in the stretched picture to the images of the surviving bars, taking the images of the protected items and of the reserves as obstacles.
There are at most $s+\bar m^2$ obstacles. A protected item maps to a union of uniform grid cells, and a reserve has image of size $(\tau/m_x)\times(\tau/m_y)$. Thus each obstacle side has length at least $\tau/\bar m>\delta_{\mathrm{cor}}$.
Each bar has a stretched side longer than $\eps_\ell/\bar m>\delta_{\mathrm{cor}}$.
We delete the bars outside $X_{\mathrm{corr}}$, of profit at most $\eta\OPT$, and set aside the bars of $X_{\mathrm{cross}}$ as \emph{exceptions of the second kind}.
By \cref{lem:strip-curves}, the remaining bars lie in strips of their own orientation and admit boundary curves that keep each bar in its private region.
We apply $F^{-1}$ to the corridors and curves, preserving these assignments.

\emph{Thick bars.}
Let $S$ be a horizontal strip.
For any horizontal line, the bars of $S$ whose interiors intersect it have images with interior-disjoint sections on the corresponding line. Each section is longer than $\eps_\ell/\bar m$, so the number of these bars is less than $\bar m/\eps_\ell$.
Integrating the count over the original height of $S$ bounds the sum of the bar heights by $(\bar m/\eps_\ell)T_S$. Thus fewer than $\bar m/(\lambda\eps_\ell)$ bars have height greater than $\lambda T_S$.
Set aside these bars, and the analogous bars of vertical strips, as \emph{exceptions of the third kind}. Only the remaining bars are used below.

\emph{Short components.}
Let $D\coloneqq\ceil{1/\eta}$. Give each strip weight equal to the profit of its remaining bars.
In a closed corridor with more than $D$ strips, delete the bars of a minimum-weight strip. This costs at most an $\eta$ fraction of the corridor weight.
Treat the remaining sequence in this corridor as a path. On each such path and on each originally open corridor, number the strips consecutively and delete the bars in a minimum-weight residue class modulo $D$. This costs at most a further $1/D$ fraction of the total original weight.
The two steps cost at most $2\eta\OPT$ together. No run of $D$ consecutive strips in any of these paths has a bar in every strip.
Closed corridors of at most $D$ strips require no deletions. Small items have yet to be assigned and do not participate in this step.

\emph{Active corners.}
A corner is \emph{active} if each of its two strips has a surviving bar meeting that corner. Otherwise award it to the strip with such a bar, choosing either strip when neither has one. Replace the boundary curve by the two-edge route that awards the whole corner to the chosen strip, and truncate the other strip accordingly.
For example, to give $Q$ above to the horizontal strip, use $(0,0),(0,b),(a,b)$.
No surviving bar is cut, and every such bar stays in the private region of its strip.
A strip without bars is now isolated. Discard any such strip of zero length, which contains no item interior.
The remaining components have at most $D$ strips each. A nontrivial component contains only strips with bars and either lies in a short closed corridor or follows a run in one of the paths above.

\emph{Penetration of the bars.}
Let $S$ be a horizontal strip and let $i$ be a bar of $S$ that meets an active corner $Q$ of $S$.
The image of $Q$ has width at most $\delta_{\mathrm{cor}}$, and $i\cap Q$ lies in columns that $i$ meets, on which $f_x^{-1}$ has slope at most $\bar mW_i$.
Hence the width of $i\cap Q$ is at most
\begin{equation}\label{eq:pen}
  \bar m\,W_i\,\delta_{\mathrm{cor}}=\tfrac{\lambda}{2}\,\eps_\ell\,W_i<\tfrac{\lambda}{2}\,w_i .
\end{equation}
For any strip $S$ with bars let $M_S$ be their maximum length.
A horizontal bar of width $M_S$ lies in the core together with at most two active corners. By~\eqref{eq:pen}, $M_S\le C_S+\lambda M_S$, so $C_S\ge(1-\lambda)M_S>0$.
Every penetration is therefore less than $\frac{\lambda}{2}M_S<\lambda C_S$.
An isolated strip has its entire positive length as its core.
Vertical strips are symmetric.

\emph{Small items.}
We \emph{defer} a surviving small item $i$ to its free cell $C^\ast(i)$ if any of the following hold.
\begin{enumerate}[(a)]
  \item $i$ meets more than one cell;
  \item the interior of $i$ meets any side of a remaining strip (including a coincident boundary edge) or the boundary curve in any active corner;
  \item $i$ meets an active corner that meets more than one column or more than one row;
  \item $i$ lies in the private region of a strip $S$ and its thickness is larger than $\lambda T_S$.
\end{enumerate}
Every other small item lies in one cell and in the private region of a single strip, to which we assign it.
Indeed, it avoids all protected items and reserves in its interior, and the new components still cover the remaining space up to their boundaries. Their private regions are separated by the curves and sides tested in (b), since every edge of an active corner lies on a strip side.
Consider a small item of a horizontal strip $S$ meeting an active corner $Q$ of $S$. By (c), $Q$ lies in one column $c$ and one row.
The width of $Q$ is at most $\bar m\,\delta_{\mathrm{cor}}\,w(c)=\frac\lambda2\eps_\ell\,w(c)$.
Some bar $i'$ of $S$ meets $Q$, hence the column $c$, so $w_{i'}>\eps_\ell W_{i'}\ge\eps_\ell\,w(c)$.
Thus the width of $Q$ is less than $\frac\lambda2M_S<\lambda C_S$.
So every item assigned to $S$, bar or small, lies in the core of $S$ extended by $\lambda C_S$ at each end with an active corner.

\emph{Area of the deferred items.}
Fix a free cell $C$ and consider the deferred items $i$ with $C^\ast(i)=C$.
All of them meet $C$, are pairwise interior-disjoint, and have width at most $\eps_s w(C)$ and height at most $\eps_s h(C)$. For the area estimates, scale $C$ to the unit square. This scales the area of each item by $1/\area(C)$, including any part outside $C$.
\begin{itemize}
  \item In case (a) an item crosses a cell edge. It lies in the outer square $[-\eps_s,1+\eps_s]^2$ and outside the interior of $[\eps_s,1-\eps_s]^2$. The frame has area $8\eps_s$.
  \item In case (b), excluding (a), every item cut by a given monotone curve lies in the union of the translates of $[-\eps_s,\eps_s]^2$ centered on the part of that curve in the unit square.
    This part is connected if nonempty, by monotonicity. Sweeping the small square along it starts with area $4\eps_s^2$. A horizontal or vertical move of length $t$ adds at most $2\eps_s t$, and the total length is at most~$2$.
    The area is therefore at most $4\eps_s^2+4\eps_s\le5\eps_s$ per curve, as in the monotone-curve estimate of~\cite[Appendix~C]{FiveThirds26}.
    There are at most $5c_1$ curves, counting all four sides per strip and at most one active corner per strip on average.
  \item In case (c), excluding (a), a corner meeting two columns crosses a vertical grid line in the stretched picture. Its stretched width is at most $\delta_{\mathrm{cor}}<1/m_x$, so the part inside $C$ is within relative distance $m_x\delta_{\mathrm{cor}}$ of a vertical cell edge. The row argument is symmetric.
    The items thus lie in four bands along the cell edges of relative thickness $\bar m\delta_{\mathrm{cor}}+\eps_s$, of total area at most $2\lambda\eps_\ell+4\eps_s$.
  \item In case (d), excluding (a), a horizontal strip $S$ with such an item has $\lambda T_S<h_i\le\eps_s h(C)$ in the original coordinates. The area of $S\cap C$ after scaling is at most $T_S/h(C)<\eps_s/\lambda$. The vertical case is symmetric and there are at most $c_1$ strips.
\end{itemize}
The sum of the scaled areas is at most
\[
  \eps_s(12+25c_1+c_1/\lambda)+2\lambda\eps_\ell
  \ \le\ \bigl(\tfrac14+\tfrac1{80}\bigr)\tau^2
  \ \le\ (1-2\eta)\tau^2 .
\]
Here we used~\eqref{eq:gs}, $\eps_\ell\le\tau^2/16$ and $\lambda\le1/10$.
The scaled reserve is a square of side $\tau$ and $\eps_s\le\eta\tau$. Therefore \cref{lem:fits} packs the deferred items into it with smallness $\eta$. Scaling back gives property~\ref{tc:def}.

\emph{The protection loop.}
Let $E(U)$ be the set of the exceptions of the three kinds of the round.
Their number is less than $1/\delta_{\mathrm{cor}}^2+c'_1+c_1\bar m/(\lambda\eps_\ell)$.
Take $b(s)$ to be the ceiling of the maximum of this bound over the candidates $a_0,\dots,a_{k_{\mathrm{gap}}-1}$ for $\eps_\ell$. By the parameter choice, this depends only on $s$, $\eta$ and $\lambda$.
By \cref{lem:protect} with $X=O^\ast$ and $\theta=\eta$, there is a protected set $U$ of bounded size for which the exceptions of the round have profit at most $\eta\OPT$.
We take this round and delete its exceptions.
Let $O_{\mathrm{as}}$ be the set of the assigned bars and small items and $O_{\mathrm{def}}$ the set of the deferred items.
The deleted items are those of the gap, those that meet a reserve, the bars outside $X_{\mathrm{corr}}$, the exceptions, and those of the short components step; their profit is at most $6\eta\OPT$, which is property~\ref{tc:profit}.
Property~\ref{tc:private} holds because no boundary curve cuts a bar, thick bars are exceptions, and small items that are cut or thick are deferred.
Property~\ref{tc:pen} was shown above.
The size of $U$ is bounded in terms of $\eta,\lambda$. Taking the maximum of the strip bound over the resulting finite ranges of $s$ and $\eps_\ell$ gives a uniform bound for the total number of strips as well.
\end{proof}

\begin{remark}[On the classification]\label{rem:classification}
Comparing an item with each cell that it meets separately, as in~\cite{GalvezGIHKW21,FiveThirds26}, need not by itself give property~\ref{tc:pen}.
Take $e>0$ arbitrarily small with $e\le\min\{\eps_s/4,m_x\delta_{\mathrm{cor}}/8\}$ and put $d=e^2$. Consider adjacent columns $[1/2-d,1/2]$ and $[1/2,1]$ in a free row.
A sufficiently thin item with $x$-interval $[1/2-0.9d,1/2+e]$ covers $90\%$ of the narrow column's width, so it is locally horizontal there. In the wide column it covers only a $2e$ fraction of the width.
A horizontal strip can have the narrow column as its core interval and a right corner of width $2e$ in the wide column. The latter width becomes $4e/m_x\le\delta_{\mathrm{cor}}/2$ after stretching. A vertical bar can enter the unused right half of the corner.
The horizontal item's penetration is then $e$, or $1/e$ times the core length. Arbitrarily many such horizontal items can be stacked by choosing their heights small enough.
By contrast, their full width is $0.9d+e\le\eps_s/2=\eps_s W_i$, and our rule classifies them as small and defers them because they cross a cell edge.
\end{remark}

\subsection{Removing the Z-Bends}\label{sec:zigzag}

In a layout, the two corners of a strip use the same outer side.
Our goal is to cut each component of \cref{lem:corridors} into a bounded number of pieces with this property.
First we encode the boundary curves by ordered steps.
We then give a criterion for moving the steps and cutting out smaller rectangles.
The key is to retain enough space at a cut for items on \emph{both} sides of it.

\subparagraph*{Long and short items.}
Fix a strip $S$ of thickness $T_S$ and core length $C_S$.
An assigned item is \emph{long} if its longitudinal length exceeds $C_S$, and \emph{short} otherwise.
The designation refers to the original strip throughout the construction.
By property~\ref{tc:pen} of \cref{lem:corridors}, all these items lie in a common longitudinal interval of length at most $(1+2\lambda)C_S<2C_S$.
Thus a line parallel to the longitudinal axis meets the interior of at most one long item.
A short item whose interior meets such a line together with a long item lies in one of the two end zones of length $2\lambda C_S$ of the common interval.
Set aside all such short items, of total area at most $4\lambda C_ST_S$.
We call the items set aside here and at subsequent cuts \emph{junk} of $S$ and repack them in \cref{sec:lists}.
Each is short and has thickness at most $\lambda T_S$.
In the remaining packing, the open transverse interval of a long item is disjoint from the open transverse interval of every other item of its strip.

\subparagraph*{Coordinates in a corner.}
Consider a path of strips $S_1,\dots,S_Q$ and orient a transverse coordinate in $[0,T_i]$ on each $S_i$, where $T_i=T_{S_i}$.
At a corner the two transverse coordinates give coordinates on the product $[0,T_i]\times[0,T_{i+1}]$.
Choose the orientation on the first strip arbitrarily, then each successive orientation so that the boundary curve can be traversed non-decreasingly from $(0,0)$ to $(T_i,T_{i+1})$.
A corner has type P if its outer vertex is $(0,0)$ and type F if the outer vertex is $(T_i,T_{i+1})$.
In the corner, distance from the incident end of $S_i$ equals the transverse coordinate of $S_j$ at type P and its complement in $T_j$ at type F.
An interior strip is acute precisely when its two corners have the same type.

\begin{definition}[Track system]\label{def:track}
A \emph{track system} on a path consists of the following data.
\begin{itemize}
  \item Each track $i\in[Q]$ has a thickness $T_i>0$ and a span $L_i>0$.
  Each consecutive pair is joined by a corner of type F or P at a specified end of each track.
  Two corners of one track use distinct ends.
  \item There is a finite sequence of \emph{steps} $1,\dots,N$, each on one track and of positive thickness.
  Write $z_i(t)$ for the total thickness advanced by track $i$ through step $t$, with $z_i(0)=0$ and $z_i(N)=T_i$.
  A step $t$ of $i$ has \emph{slice} $[z_i(t-1),z_i(t)]$.
  \item The items of track $i$ are rectangles with pairwise disjoint interiors in its longitudinal and transverse coordinates $[0,L_i]\times[0,T_i]$.
  A step may be designated an \emph{atom} for an item if its slice is the transverse interval of the item and the open slice meets no other item's transverse interior on this track.
  All other steps are \emph{divisible}.
\end{itemize}
For an item $x$ on $i$, let $\tau_{\mathrm f}(x)$ and $\tau_{\mathrm l}(x)$ be the first and last steps \emph{of $i$} whose open slices meet its transverse interior.
For a neighbor $j$ the \emph{charge} against $x$ is
\[
  \mathrm{ch}_j(x)=
  \begin{cases}
    T_j-z_j(\tau_{\mathrm f}(x)) & \text{at type F},\\
    z_j(\tau_{\mathrm l}(x)) & \text{at type P}.
  \end{cases}
\]
The system is \emph{feasible} if every item keeps at least this distance from the corresponding end of its track for each neighbor.
\end{definition}

A \emph{drawing} realizes the tracks as rectangles of the specified spans and thicknesses, with perpendicular consecutive tracks overlapping in the full product of their transverse intervals at the prescribed ends and with the distance conventions above.
The two corners of one track have disjoint interiors, as do rectangles of non-neighbors.
Subdividing a divisible step leaves all charges unchanged.
We may also view time as continuous by advancing linearly during each step.

\begin{lemma}[Tracks describe corridors]\label{lem:tracks}
After the initial removal of junk, every path component of \cref{lem:corridors} is a drawing of a feasible track system with the long items as atoms.
The same representation exists on each individual edge of a cycle, with common slices on the two edges of each strip.
Conversely, in a drawing of a feasible track system all items have pairwise disjoint interiors.
\end{lemma}

\begin{proof}
\emph{Flattening.}
In a corner with coordinates $(u,v)$ of tracks $i,j$, consider a long item of $i$ with open transverse interval $(a,b)$.
Traverse the curve in increasing coordinates.
Let $(a,A)$ be the \emph{last} point with $u=a$ and $(b,B)$ the \emph{first} point with $u=b$.
The heights attained over $a<u<b$ have infimum $A$ and supremum $B$.
In type P the item clears distance at least $B$ from this end, since its longitudinal interval is constant throughout the slab and the item lies in the private region of $i$.
Replace the subpath between the selected points by the two segments through $(a,B)$.
In type F the distance is at least $T_j-A$, and we use the two segments through $(b,A)$.
In either case the private region of $j$ grows, and the part taken from $i$ contains no item interior.
Indeed the long item clears the new boundary and no other retained item of $i$ meets the open slab.

These changes preserve previous flattenings.
Slabs on the same track have disjoint interiors.
For a slab $(c,d)$ already flattened on $j$, the curve makes no positive horizontal advance at any $v\in(c,d)$.
The original subpath starts and ends with horizontal advances, by our endpoint conventions.
Thus neither $A$ nor $B$ lies in $(c,d)$, and the new horizontal segment preserves this property.
Interchanging the axes gives the same conclusion for changes made on behalf of $j$.
After all changes each long slab is traversed without any intervening progress of the other track.

\emph{Synchronizing a path.}
Mark the endpoints of each axis, all its coordinates at bends of either incident curve, and all long-slab endpoints.
Subdivide the advances of the curves at these marks and omit zero lengths.
No mark lies inside a long slab.
We now have one ordered list of slices per track and an interleaving of the two lists at each corner.
Start with the first list.
To append track $i+1$, match the occurrences of $i$ in the current sequence with those in the interleaving of $i,i+1$.
In each gap, including the initial and final gaps, insert the steps of $i+1$ in the prescribed order, leaving all earlier projections unchanged.
This gives a single sequence on a path.
On a cycle we keep the individual interleavings.

For type P the largest opposite coordinate while the curve advances across the transverse interior of $x$ is $z_j(\tau_{\mathrm l}(x))$.
For type F the smallest is $z_j(\tau_{\mathrm f}(x))$.
Privacy gives exactly the required bounds.
Conversely, at a P corner let the last step of $x$ on $i$ precede the last step of $y$ on $j$.
The distance required of $y$ is at least $z_i(\tau_{\mathrm l}(x))$, which bounds the upper transverse endpoint of $x$.
This separates the items.
Reversing the sequence and complementing both coordinates proves the F case.
Disjointness on one track and on non-neighboring tracks is part of the hypotheses.
\end{proof}

\subparagraph*{Cuts and moves.}
A cut at time $t$ cuts each transverse axis at $z_i(t)$.
We subdivide divisible steps as needed and round a proposed time inside an atom back to the beginning of that atom.
An item cut through its transverse interior becomes junk.
For an original strip $S$ the items meeting such a cut have total area at most
\begin{equation}\label{eq:zig-cut-area}
  2\lambda T_S(1+2\lambda)C_S .
\end{equation}
Indeed, they lie in a transverse band of thickness at most $2\lambda T_S$ and occupy length at most $(1+2\lambda)C_S$ on each longitudinal line, counting interiors.
We will preserve this latter bound through all moves.

We use two levels of subdivision.
\emph{Material cuts} divide the old sequence into blocks on which we may delete items or translate all items of a track together.
\emph{Geometric cuts} delimit the intervals in which we draw new rectangles.
They may be fewer, since compaction of several surviving blocks can give one rectangle.
We also allow extra advances of empty space at a cut.
Junk is charged only at cuts through material, and separately from the profit of deleted items.

Consider a drawing with a choice of material cuts including the endpoints.
In a \emph{move}, let $Z_i$ be the new progress of each track.
The following conventions describe the allowed changes of the sequence.
\begin{enumerate}[(i)]
  \item\label{mv:order} Each $Z_i$ increases weakly from $0$ to $T_i$.
  An old step may advance only its own track.
  On a retained block the steps of $i$ keep their thicknesses, so $Z_i=z_i+s_i$ for a constant transverse shift $s_i$ there.
  Translate all retained items of the block on $i$ by $s_i$ transversely and by a common amount longitudinally.
  On a deleted block of $i$, replace its advances by empty advances of any nonnegative thicknesses, including zero.
  Additional empty steps, each on one track, may be inserted at material cuts.
  Keep the old step order and suppress zero advances, retaining the positions of cuts.
  \item\label{mv:trans} Partition this sequence at geometric cuts at block boundaries, allowing cuts before and after the inserted empty steps.
  In each geometric interval specify which corners remain and, for each removed corner with material on both sides, which track clears the other.
  Omit tracks of zero variation and their incident corners. A track with no retained item may also be omitted. For a shared terminal we keep its coordinate record until the two subdivisions have been matched, even when the geometric piece is absent.
\end{enumerate}
An advance inside a deleted block is empty on that track only.
On each track, the order in~\ref{mv:order} makes the transverse intervals of distinct retained blocks interior-disjoint.
Every new longitudinal line through item interiors therefore inherits a subset of the items on one old line by a common translation.
This proves preservation of the length bound used in~\eqref{eq:zig-cut-area}.

For an item $p$ on $i$ let $D_{ij}(p)$ be its distance after the move from the original end at $j$, measured positively into $i$.
Its endpoint in the coordinate of $j$, extended beyond the corner, is
\[
  R_{ij}(p)=
  \begin{cases}
  T_j-D_{ij}(p)&\text{at type F},\\
  D_{ij}(p)&\text{at type P}.
  \end{cases}
\]
In the corner $p$ can reach coordinates at most $R_{ij}(p)$ at F and at least $R_{ij}(p)$ at P.

\begin{lemma}[Moves]\label{lem:moves}
Consider a move of a feasible system in a drawing.
At a free end require containment in the original track.
For every geometric interval $[a,b]$ and every retained item $p$ on $i$ there, impose the following tests for each original neighbor $j$.
The step indices of $p$ refer to its retained steps in the new sequence.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Relation in $[a,b]$ & Type F & Type P\\
\midrule
Corner remains & $R_{ij}(p)\le Z_j(\tau_{\mathrm f}(p))$
               & $R_{ij}(p)\ge Z_j(\tau_{\mathrm l}(p))$\\
$i$ clears $j$ & $R_{ij}(p)\le Z_j(a)$ & $R_{ij}(p)\ge Z_j(b)$\\
$j$ clears $i$ or $j$ is omitted
               & $R_{ij}(p)\le Z_j(b)$ & $R_{ij}(p)\ge Z_j(a)$\\
\bottomrule
\end{tabular}
\end{center}
Then the moved items form a packing.
In each interval they lie in rectangular \emph{pieces} forming paths with precisely the remaining corners, each path described by a feasible track system with the retained atoms.
Pieces of distinct intervals have disjoint interiors.
Each piece contains the part of its track outside the old corners in its transverse interval, and its new corners are contained in the old ones.
\end{lemma}

\begin{proof}
Put $\Sigma_i=[Z_i(a),Z_i(b)]$.
For each non-omitted track use $\Sigma_i$ as its transverse interval. Omit a piece of zero longitudinal extent and its edges. The containment tests below imply that it has no retained item.
Clip its longitudinal interval at the end incident to $j$ up to the outer endpoint of $\Sigma_j$, namely $Z_j(b)$ at F and $Z_j(a)$ at P.
If $i$ clears $j$, clip instead up to the inner endpoint of $\Sigma_j$.
Leave free ends unchanged.
All tests imply containment in these rectangles, including the test on the reverse side of a clearance.
Clipping affects only the old corners.
At a remaining corner the two rectangles overlap exactly in $\Sigma_i\times\Sigma_j$ in corner coordinates.
A cleared corner separates the two rectangles along the line through the specified inner endpoint.

For different intervals, consider an earlier piece on $i$ and a later piece on $j$.
At F the earlier piece reaches at most the upper endpoint of the earlier $\Sigma_j$, which is at most the lower endpoint of the later one.
At P the later piece on $j$ reaches only coordinates at or above the lower endpoint of the later $\Sigma_i$, hence at or above the upper endpoint of the earlier one.
These comparisons use the clipping rule even if the corresponding piece is absent.
On one track the transverse order suffices, and non-neighbors were disjoint from the outset.

For a remaining path restrict the new sequence to its tracks and this interval, using $Z_i(a)$ as the local origin on $i$.
At F the charge is $Z_j(b)-Z_j(\tau_{\mathrm f}(p))$ and at P it is $Z_j(\tau_{\mathrm l}(p))-Z_j(a)$.
The first row of the table gives exactly the required distance from the newly clipped end.
An empty advance is divisible, and each retained atom still occupies a whole step by itself.
The same-track items are disjoint by~\ref{mv:order}, so \cref{lem:tracks} applies.
\end{proof}

\subparagraph*{Using a difference of shifts.}
Only obtuse tracks will be translated longitudinally.
Measure the translation $x_i$ positively towards the P end.
It subtracts $x_i$ from $R_{ij}$ at \emph{both} ends.
If shifts on the F and P neighbors $j,j'$ are constant on an interval, the ordinary tests in \cref{lem:moves} follow from
\begin{equation}\label{eq:zig-allow}
  -s_j\le x_i\le -s_{j'} .
\end{equation}
The difference $s_j-s_{j'}$ is the \emph{allowance}.
If it is at least the variation $Z_j(b)-Z_j(a)$, the upper endpoint $x_i=-s_{j'}$ clears $j$ at F.
Indeed the new reach is at most $Z_j(b)-(s_j-s_{j'})\le Z_j(a)$.
Likewise the lower endpoint clears $j'$ at P if the allowance covers its variation.
At a neighbor with variable shift use the lower bound on its shift at F and the upper bound at P for the ordinary test.
Whenever we clear a corner we also check the reverse side.
An ordinary test there already implies the last row of the table.

\subparagraph*{Trimmed variation.}
For a time interval $I$ and integer $a\ge0$, let $f^i_a(I)$ be the variation of $z_i$ on $I$ minus the $a$ largest thicknesses of the parts of atoms of $i$ traversed in $I$, using all such parts if there are fewer.
This function is continuous in the endpoints and monotone under inclusion.
Indeed it is the minimum over fixed sets of at most $a$ atoms of the variation contributed by the remaining steps.
Write $\hat I$ for the interval obtained by rounding both endpoints as above.
Fix an integer $k\ge4$ and put $m=k-2$.

\begin{lemma}[Trimmed variation]\label{lem:trim}
\begin{enumerate}
  \item\label{tv:round} $f^i_{k+2}(\hat I)\le f^i_k(I)\le f^i_m(\hat I)$ for every interval $I$ and track $i$.
  \item\label{tv:balance} For every $[\alpha,\omega]$ and tracks $i_1,\dots,i_g$, there exist $\alpha=t_0\le t_1\le\dots\le t_g=\omega$ such that all $f^{i_q}_k([t_{q-1},t_q])$, $q\in[g]$, are equal.
  \item\label{tv:hole} If $f^i_m(\hat I)\ge c>0$, there is a consecutive range of steps of track $i$ in $\hat I$, allowing subdivision of divisible steps, of thickness at least $c/m$ such that the profit of its fully contained items is at most $1/m$ of the profit of the items of $i$ fully contained in $\hat I$.
  \item\label{tv:sub} If $f^i_{k+2}(\hat I)\le c$ with $c>0$, we can cut $\hat I$ into at most $70k$ intervals, each consisting of one atom of $i$ or having variation at most $c/(16m)$ on $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{tv:round}. Only the portions of at most two endpoint atoms can change.
Ignore them in addition to the $k$ atoms trimmed on $I$ for the first inequality and in addition to the $m$ atoms trimmed on $\hat I$ for the second.

\ref{tv:balance}. Perturb each function to $f^{i_q}_k(I)+\nu\abs{I}$, $\nu>0$.
For the first $g$ perturbed functions the unique balanced partition of $[\alpha,y]$ has a common value $\phi_g(y)$ continuous and strictly increasing in $y$, starting at 0.
For $g=1$ this is immediate.
For $g+1$, the last cut $t$ is the unique solution of
\[
  \phi_g(t)=f^{i_{g+1}}_k([t,y])+\nu(y-t).
\]
The two sides vary strictly in opposite directions from the left and right endpoints.
The solution depends continuously on $y$ by uniqueness and compactness, and increases strictly with $y$.
This proves the induction.
Take a convergent subsequence of cut vectors as $\nu$ decreases to zero.

\ref{tv:hole}. Form $m$ consecutive ranges greedily, closing each as soon as its thickness reaches $c/m$.
Only an atom can overshoot, and distinct overshoots use distinct atoms.
After $j<m$ ranges, the thickness used is at most $jc/m$ plus the sum of the $m$ thickest atoms.
At least $(m-j)c/m$ remains, so all $m$ ranges exist.
The fully contained item sets are disjoint, giving the desired range by averaging.

\ref{tv:sub}. Isolate the $k+2$ thickest atoms, or all if fewer, and all further atoms thicker than $c/(16m)$.
The latter number at most $16m$.
Within each intervening gap take greedy maximal intervals of variation at most $c/(16m)$, subdividing divisible steps as needed.
Two successive intervals in one gap have combined variation greater than $c/(16m)$.
Pairing intervals within each gap and using total remaining variation at most $c$ bounds the count, including isolated atoms, by
$32m+2(k+2+16m)+1\le70k$.
\end{proof}

We call the deletion of a range given by~\ref{tv:hole} a \emph{hole}.
It needs just two cuts, before its first and after its last step.
Other tracks may advance between these times.
Whenever $f^i_{k+2}(\hat I)=0$, isolating at most $k+2$ atoms leaves zero variation on $i$ in the rest of $\hat I$.
In a time interval consisting of a single atom no other track advances.
In either situation some track of any run containing $i$ and a neighbor has no material.

\begin{theorem}[Opening a zigzag]\label{thm:zigzag}
In a drawing of a feasible track system let a \emph{run} consist of $q\ge3$ consecutive tracks whose interior tracks are obtuse and whose two terminal tracks are acute or ends of the path.
Assume all long items are designated atoms.
Write $P$ for the profit on the run.
For every $\delta\in(0,1/4)$ there is a move satisfying \cref{lem:moves} with the following properties.
\begin{itemize}
  \item Apart from short items set aside at cuts, only items of the run are moved or deleted.
  Deleted profit is at most $\delta P$ and no cut splits an atom.
  \item In every geometric interval at least one corner of the run is removed.
  The numbers of material cuts and geometric intervals are bounded in terms of $q$ and $\delta$.
  \item Each terminal has longitudinal translation zero.
  Its new coordinate during the old steps is at least its old coordinate if its incident run corner is F, and at most its old coordinate if that corner is P.
\end{itemize}
\end{theorem}

\begin{proof}
Set $K=\ceil{4/\delta}$, $k=4+\ceil{16K/\delta}$ and $m=k-2$.
Write the run as $A_0,B_1,A_1,B_2,\dots$.
By reversing time and complementing all transverse coordinates we may take the first corner to be F.
The types alternate.
Each interior $B_i$ has F neighbor $A_{i-1}$ and P neighbor $A_i$.
The corresponding neighbors of an interior $A_i$ are $B_{i+1}$ and $B_i$.

Outside the run we keep all positions.
A terminal shift with the sign in the statement is called \emph{outward}.
Since a terminal is acute, its exterior corner, if present, has the same type as its run corner.
The exterior neighbor thus passes the ordinary test with zero translation, and the terminal sees unchanged exterior progress.
This remains true on deleted terminal ranges when their replacement advances satisfy the same sign condition.

All cuts below are material and geometric unless specified otherwise.
Round simultaneous cuts in the old sequence, omit duplicates and take common refinements within the indicated intervals.
Set aside short items crossing any material cut.
When counting profits in a time interval, count only the items fully contained in its transverse ranges.
This convention gives disjoint profit sums on intervals with disjoint interiors.
Each group of inserted initial or restoring advances occupies a separate geometric interval without retained items, except for the trailing advances explicitly included in the even suffix below.

\subparagraph*{Odd case.}
The run is $A_0,B_1,\ldots,B_r,A_r$ with last corner P.
By \cref{lem:trim}\,(\ref{tv:balance}), partition time into $I_r,I_{r-1},\dots,I_0$ in that order, with
\[
  f^{A_i}_{k+2}(\hat I_i)\le f^{A_i}_k(I_i)=c\le f^{A_i}_m(\hat I_i)
  \qquad(0\le i\le r).
\]
Here and below the outer inequalities follow from~\ref{tv:round}.
If $c=0$, isolate the exceptional atoms on $A_i$ in each $\hat I_i$ as above.
This suffices without moving any item.

Otherwise put $d=c/(2m)$.
Make a hole of thickness $H_i\ge2d$ on $A_i$ in $\hat I_i$ by~\ref{tv:hole}.
Shift $A_i$ by $+d$ before its hole and $-d$ after it, with two exceptions.
On $A_0$ use zero after its hole, and on $A_r$ use zero before its hole.
Across each hole interpolate the shift linearly in the progress of $A_i$ between its two values.
The slope of $Z_{A_i}$ as a function of $z_{A_i}$ is at least $1-2d/H_i\ge0$.
Supply any initial positive shift by an empty advance at the beginning, and restore any final negative shift by an empty advance at the end.
The terminal shifts are outward.
All $B$ tracks keep their transverse coordinates, so all $A$ tracks pass the ordinary tests with longitudinal translation zero.

During $\hat I_i$ the shifts at indices $j<i$ are $+d$ and those at $j>i$ are $-d$.
Thus outside the hole all $B$ tracks have nonnegative allowance.
For $0<i<r$, before the hole $B_{i+1}$ has allowance $2d$ and after it $B_i$ has allowance $2d$.
For $i=0$ or $r$ the only adjacent $B$ track has allowance at least $d$ on either side.
Use~\ref{tv:sub} within $\hat I_i$, keeping both ends of the hole as cuts.
Outside the hole, unless an isolated atom already suffices, the variation of $A_i$ is at most $c/(16m)=d/8$.
Choose the endpoint in~\eqref{eq:zig-allow} that lets the indicated $B$ track clear $A_i$.
Use any admissible translation in~\eqref{eq:zig-allow} on the other $B$ tracks.
The reverse test holds by the ordinary bound on $A_i$.

During an interior hole take $x_{B_i}=-d$ and $x_{B_{i+1}}=d$.
Indeed $-d\le s_{A_i}\le d$ throughout the hole, and the other neighbors of these two tracks have shifts $+d$ and $-d$, respectively.
These translations pass the ordinary tests throughout, including the bounds towards the omitted track.
During a terminal hole take translation zero on its sole adjacent $B$ track, using $s_{A_0}\ge0$ or $s_{A_r}\le0$.
All other $B$ tracks again use~\eqref{eq:zig-allow}.
The omitted track breaks the run.
The holes together cost at most $P/m$.
See \cref{fig:zigzag}.

\subparagraph*{Even case.}
The run is $A_0,B_1,\ldots,A_r,B_{r+1}$ with $r\ge1$.
Both terminal corners are F.
A positive shift on a terminal can be paid for by a deletion later in time.
We use this observation on a bounded sequence of stages.
If there is still a suffix, we erase one inexpensive stage to make room for a different move on the suffix.

List the profits of the atoms on the two terminals in non-increasing order $p_1,p_2,\dots$, padded with zeros.
Choose $h\ge1$ bounded in terms of $k,\delta$ with
\[
  h p_{h+1}\le\frac{\delta P}{16(k+2)}.
\]
Indeed, for $P>0$, failure up to $H$ would imply
$\sum_{h=1}^H p_{h+1}>\frac{\delta P}{16(k+2)}\sum_{h=1}^H 1/h>P$
for sufficiently large $H$.
For $P=0$ take $h=1$.
Isolate the first $h$ atoms, or all if fewer, and leave them in place.
Each is alone in its time interval.
Treat each of the at most $h+1$ intervening intervals $[\alpha,\omega]$ separately.
We restore all coordinates at both endpoints of each such interval.
Denote its profit by $P_{\alpha,\omega}$.

\emph{Selecting the stages.}
Start with $\beta=\alpha$.
Choose the first $\gamma\in[\beta,\omega]$ with
\begin{equation}\label{eq:stage}
\begin{aligned}
  \min_{1\le j\le r} f^{A_j}_k([\beta,\gamma])
    &\ge f^{A_0}_k([\gamma,\omega]),\\
  \min_{1\le j\le r} f^{B_j}_k([\beta,\gamma])
    &\ge f^{B_{r+1}}_k([\gamma,\omega]).
\end{aligned}
\end{equation}
Both inequalities hold at $\omega$, so continuity gives such a first point.
If $\gamma=\beta$, both right sides vanish.
In the remaining rounded interval isolate the at most $k+2$ exceptional atoms of $A_0$.
This breaks a corner everywhere in the remainder.
Call this the \emph{zero case}.
Otherwise at least one inequality is tight.
Record $[\beta,\gamma]$ as a stage and continue from $\beta=\gamma$ until we reach $\omega$, encounter the zero case, or have $K$ stages.

If we reach $\omega$ or the zero case, retain all recorded stages.
Otherwise choose a stage $[\beta,\gamma]$ of least profit on its rounded interval $[\hat\beta,\hat\gamma]$.
Retain only the stages preceding it.
Delete the material of the run in $[\hat\beta,\hat\gamma]$ and treat the entire remaining $[\hat\gamma,\omega]$ as one \emph{suffix}.
On each terminal in the suffix delete the $k+2$ thickest atoms, or all if fewer.
The choice of this discarded stage and all subsequent calculations use the original sequence.

\emph{Planning a retained stage.}
Suppose $[\beta,\gamma]$ has equality in the first inequality of~\eqref{eq:stage}.
If only the second is tight, reverse the order of the tracks and exchange the letters.
The first corner is still F.
Partition the stage into $I_r,\ldots,I_1$ with $f^{A_i}_k(I_i)=w$ by \cref{lem:trim}\,(\ref{tv:balance}).
By inclusion and rounding,
\[
  w\le\min_j f^{A_j}_k([\beta,\gamma])
    = f^{A_0}_k([\gamma,\omega])
    \le f^{A_0}_m([\hat\gamma,\omega]).
\]
For $w=0$ isolate the exceptional atoms of $A_i$ in each $\hat I_i$.
Otherwise put $d=w/(2m)$.
Since $f^{A_i}_m(\hat I_i)\ge w$, make a hole of thickness at least $2d$ on $A_i$ within $\hat I_i$ for each $1\le i<r$.
Also mark one range of thickness at least $2d$ of $A_0$ in $[\hat\gamma,\omega]$ for deletion.
Use~\ref{tv:hole} for all these choices.
The marked terminal range may intersect those of other stages.

\emph{Compacting the terminals.}
Before taking unions, cut at both endpoints of \emph{every} marked range on either terminal, including endpoints covered by other marks. Also cut at the ends of the discarded stage, if present, and of each selected suffix atom. Within a suffix these are only material cuts. Set aside the short items cut in this way. Now delete on each terminal the union of its marked ranges, the discarded stage if present, and its selected suffix atoms. Every remaining item deleted in the union of the marks lies wholly in at least one of the ranges used in the profit estimate.
For either terminal $J$, let $s_J(t)$ be the total thickness of its deleted advances in $[t,\omega]$.
Use the new coordinate
\[
  Z_J(t)=z_J(t)+s_J(t)\qquad(\alpha\le t\le\omega).
\]
Insert the initial slack $s_J(\alpha)$ as empty space before the first old step of the interval.
This formula holds after that insertion.
It keeps $Z_J$ constant on deleted advances, preserves every surviving advance, gives $s_J\ge0$ and reaches $z_J(\omega)$.
In each retained stage of the first kind with $w>0$ the shift of $A_0$ is at least $2d$ throughout, since its own marked range is still to come.
Overlapping marks do not affect that guarantee.
Both terminals have longitudinal translation zero.

\emph{Opening a retained stage.}
In the zero case and in stages with $w=0$, leave all interior tracks fixed.
The outward terminal shifts preserve the ordinary tests.
For a first-kind stage with $w>0$, shift each $A_i$ with $1\le i<r$ by $+d$ before its hole in the stage and by zero afterwards.
Interpolate across its hole as in the odd case.
Insert the initial $d$ as an empty advance at the stage start.
Every such track ends the stage at its original coordinate.
Keep $A_r$ and the interior $B$ tracks transversely fixed.
All $A$ tracks pass the ordinary tests with longitudinal translation zero, since the interior $B$ shifts vanish and $s_{B_{r+1}}\ge0$ at the F end of $A_r$.
The terminal $B_{r+1}$ sees $s_{A_r}=0$.

During $\hat I_i$ the shifts at $A_j$ for $0<j<i$ are $d$, and those for $j>i$ are zero.
Use $d$ as a uniform lower bound on $s_{A_0}$ for the F test on $B_1$.
Outside the hole the resulting allowances are nonnegative.
Before the hole of $A_i$, $B_{i+1}$ has allowance at least $d$, and after it $B_i$ has allowance at least $d$.
For $i=r$, $B_r$ has this allowance throughout, including when $r=1$.
Use~\ref{tv:sub} with $f^{A_i}_{k+2}(\hat I_i)\le w$.
As in the odd case clear $A_i$ by~\eqref{eq:zig-allow} on intervals of variation at most $d/8$, and use the isolated-atom rule on the others.
Here $A_i$ is always an interior track with constant shift outside its hole.
During a hole use $x_{B_i}=-d$ and $x_{B_{i+1}}=0$.
These choices work throughout since $s_{A_i}\in[0,d]$, $s_{A_{i-1}}\ge d$ and $s_{A_{i+1}}=0$.
All unassigned interior $B$ translations are chosen in~\eqref{eq:zig-allow}.
This verifies all rows of \cref{lem:moves} needed in the retained stages.

\emph{The discarded stage and the suffix.}
Return to the original lettering.
Let $[\beta,\gamma]$ be the discarded stage, if one was chosen.
For each track $J$ put
\[
 b_J=z_J(\hat\beta),\qquad c_J=z_J(\hat\gamma),\qquad e_J=z_J(\omega).
\]
Write $u,v$ for the thicknesses of the surviving suffix advances on $A_0,B_{r+1}$, respectively.
Because the largest terminal atoms of the suffix were deleted, for every $j\in[r]$ we have
\begin{align*}
 u &\le f^{A_0}_{k+2}([\hat\gamma,\omega])
    \le f^{A_0}_k([\gamma,\omega])
    \le f^{A_j}_k([\beta,\gamma])\\
   &\le f^{A_j}_m([\hat\beta,\hat\gamma])
    \le c_{A_j}-b_{A_j}.
\end{align*}
The second inequality of~\eqref{eq:stage} gives $v\le c_{B_j}-b_{B_j}$ in the same way.
For an interior track $J$ put $\Delta_J=u$ on the $A$ tracks and $\Delta_J=v$ on the $B$ tracks.

Replace the interior advances of the discarded stage by empty advances from $b_J$ to $c_J-\Delta_J$.
This is possible since $c_J-\Delta_J\ge b_J$.
For example, rescale these advances proportionally, using no advance if $c_J=b_J$.
The terminals stay at the compacted coordinates throughout the discarded stage.
There is no surviving run material there, and exterior contacts satisfy the outward condition.

Treat the suffix as \emph{one geometric interval}, even when the terminal deletions require several material cuts.
On interior $J$ shift the suffix transversely by $-\Delta_J$ and preserve the original order of all surviving advances.
After \emph{all} these advances append an empty step of thickness $\Delta_J$ on each interior track with $\Delta_J>0$, inside the same geometric interval.
Thus its transverse interval is $[c_J-\Delta_J,e_J]$.
The compacted terminal intervals are $[e_{A_0}-u,e_{A_0}]$ and $[e_{B_{r+1}}-v,e_{B_{r+1}}]$.
See \cref{fig:zig-suffix}.

Translate the interior $A$ tracks longitudinally by $v$ and the interior $B$ tracks by $u$.
Across every interior edge each item's reach changes by exactly the shift of its neighbor.
The ordinary tests follow, as the trailing empty advances occur after all item steps.
At the F corner of $B_1$ with $A_0$, every old suffix reach of $B_1$ was at most $e_{A_0}$.
Its new reach is at most $e_{A_0}-u$, so $B_1$ clears the entire terminal interval.
In the reverse direction each $A_0$ reach is unchanged and at most $e_{B_1}$.
This is precisely the last row of \cref{lem:moves}.
The empty advance on $B_1$ matters here, since an old reach can exceed $e_{B_1}-v$.
The same reasoning with $u,v$ exchanged shows that $A_r$ clears $B_{r+1}$.
If a track is omitted, the same inequalities still give the required bounds.
Every interior track ends at $e_J$, so the construction fits the adjacent intervals.
Both terminal corners are removed in the suffix.

\emph{Profit and number of cuts.}
The discarded stage costs at most $P_{\alpha,\omega}/K$.
Over all retained stages the interior holes cost at most $P_{\alpha,\omega}/m$, and each of at most $K$ terminal marks costs at most $P_{\alpha,\omega}/m$.
The exceptional suffix atoms cost at most $2(k+2)p_{h+1}$.
Summing over the at most $h+1$ intervals, the deleted profit is at most
\[
 \frac{P}{K}+\frac{(K+1)P}{m}+2(k+2)(h+1)p_{h+1}
 \le \frac{\delta P}{4}+\frac{\delta P}{8}+\frac{\delta P}{4}
 \le \delta P .
\]
Here $h+1\le2h$ and $m\ge16K/\delta$.
Each stage has at most $q$ balanced intervals, each with $O(k)$ subdivisions and a bounded number of hole endpoints.
There are at most $K$ terminal marks per intervening interval and at most $2(k+2)$ additional suffix atoms.
Only the endpoints of a marked range are needed, regardless of how many steps it contains.
The number of inserted groups of empty advances and the number of cuts are therefore bounded in terms of $q,\delta$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,font=\small]
  \foreach \y/\lab in {3/{$A_0$},1.5/{$A_1$},0/{$A_2$}} {\node[left] at (-0.3,\y+0.25) {\lab};}
  \draw[->] (0,-0.9)--(15.6,-0.9) node[right] {time};
  \foreach \x in {0,5,10,15} {\draw (\x,-1.05)--(\x,-0.75);}
  \node at (2.5,-1.3) {$I_2$}; \node at (7.5,-1.3) {$I_1$}; \node at (12.5,-1.3) {$I_0$};
  \foreach \x in {5,10} {\draw[dashed,gray] (\x,-0.75)--(\x,3.8);}
  \fill[gray!25] (0,0) rectangle (1.8,0.5); \node at (0.9,0.25) {$0$};
  \draw[pattern=north east lines] (1.8,0) rectangle (2.9,0.5);
  \fill[orange!30] (2.9,0) rectangle (15,0.5); \node at (9,0.25) {$-d$};
  \fill[blue!20] (0,1.5) rectangle (6.6,2.0); \node at (3.3,1.75) {$+d$};
  \draw[pattern=north east lines] (6.6,1.5) rectangle (7.8,2.0);
  \fill[orange!30] (7.8,1.5) rectangle (15,2.0); \node at (11.4,1.75) {$-d$};
  \fill[blue!20] (0,3) rectangle (12.2,3.5); \node at (6.1,3.25) {$+d$};
  \draw[pattern=north east lines] (12.2,3) rectangle (13.3,3.5);
  \fill[gray!25] (13.3,3) rectangle (15,3.5); \node at (14.15,3.25) {$0$};
  \foreach \y in {0,1.5,3} {\draw (0,\y) rectangle (15,\y+0.5);}
  \node at (2.5,0.95) {\scriptsize $B_2$: $d$ / $2d$};
  \node at (7.5,2.5) {\scriptsize $B_1$: $0$ / $2d$};
  \node at (7.5,0.95) {\scriptsize $B_2$: $2d$ / $0$};
  \node at (12.5,2.5) {\scriptsize $B_1$: $2d$ / $d$};
\end{tikzpicture}
\caption{The odd run $A_0,B_1,A_1,B_2,A_2$. The three intervals have equal trimmed variation on their respective $A$ tracks before rounding. Hatching indicates holes of thickness at least $2d$. The labels between tracks give the allowances of the $B$ tracks before and after the indicated hole.}
\label{fig:zigzag}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.85cm,font=\small]
  \node[anchor=east] at (-0.2,2.4) {old $B_1$};
  \node[anchor=east] at (-0.2,0.65) {new $B_1$};
  \fill[red!12] (0,2.05) rectangle (3.4,2.75);
  \fill[blue!15] (3.4,2.05) rectangle (10.4,2.75);
  \draw (0,2.05) rectangle (10.4,2.75) (3.4,2.05)--(3.4,2.75);
  \node at (1.7,2.4) {discarded stage};
  \node at (6.9,2.4) {old suffix};
  \node[above] at (0,2.75) {$b$};
  \node[above] at (3.4,2.75) {$c$};
  \node[above] at (10.4,2.75) {$e$};
  \fill[gray!12] (0,0.3) rectangle (1.8,1);
  \fill[blue!15] (1.8,0.3) rectangle (8.8,1);
  \fill[pattern=north east lines,pattern color=gray] (8.8,0.3) rectangle (10.4,1);
  \draw (0,0.3) rectangle (10.4,1) (1.8,0.3)--(1.8,1) (8.8,0.3)--(8.8,1);
  \node at (0.9,0.65) {\scriptsize empty};
  \node at (5.3,0.65) {translated suffix};
  \node[fill=white,inner sep=1pt] at (9.6,0.65) {\scriptsize empty};
  \draw[->,thick,blue!65!black] (3.4,2.01)--(1.8,1.05);
  \draw[->,thick,blue!65!black] (10.4,2.01)--(8.8,1.05);
  \node at (6.1,1.52) {shift by $-v$};
  \node[below] at (0,0.3) {$b$};
  \node[below] at (1.8,0.3) {$c-v$};
  \node[below] at (8.8,0.3) {$e-v$};
  \node[below] at (10.4,0.3) {$e$};
  \draw[<->,thick] (1.8,-0.46)--(10.4,-0.46)
      node[midway,fill=white,inner sep=2pt] {one geometric interval};
\end{tikzpicture}
\caption{The even suffix on the transverse axis of $B_1$, with subscripts on $b,c,e$ suppressed. The discarded stage supplies $v\le c-b$. The hatched advance follows all retained suffix steps. It lets the terminal $A_0$ keep its old reach up to $e$, even though the translated steps of $B_1$ end at $e-v$.}
\label{fig:zig-suffix}
\end{figure}

\subparagraph*{Refining pieces.}
The construction of \cref{lem:moves} also applies with no movement.
In particular, on a path with prescribed cut coordinates on one or both terminal tracks, none inside an atom, we can refine all the pieces simultaneously.
Choose a time realizing each prescribed coordinate.
If some other track is in an atom at that time, go back to the beginning of that atom.
This preserves the prescribed coordinate since only one track advances.
Subdivide divisible steps where necessary and take the union of the chosen times.
Apply \cref{lem:moves} with unchanged positions and all available corners remaining.
Each requested coordinate adds at most one cut per track.
A prescribed cut on just one end creates exactly the prescribed coordinate on that end, even if several choices of time are possible.
Missing corners stay missing, since clipping at a free end leaves that end fixed.

\begin{corollary}[No Z-bends]\label{cor:acute}
For every $\eta\in(0,1/10]$ there is a positive integer $M=M(\eta)$ independent of $\lambda$ with the following property.
Consider a component of \cref{lem:corridors} of profit $P$ after setting aside the initial junk.
After deleting items of profit at most $\eta P$ and creating junk by at most $M$ cuts per original strip, the remaining items can be moved into at most $M$ rectangular pieces.
No cut splits a long item.
The pieces satisfy the following properties.
\begin{itemize}
  \item Each piece of $S$ lies in $S$ and contains the part of its original core in its transverse interval.
  These intervals on $S$ have disjoint interiors.
  At every transverse level the total longitudinal length of item interiors is at most $(1+2\lambda)C_S$.
  \item The pieces form paths and cycles of acute strips.
  Neighbors overlap exactly in the product of their transverse intervals at their designated ends, outside the original cores up to boundaries.
  All other pairs have disjoint interiors.
  \item Each path has a feasible track system, and each cycle has feasible two-track descriptions on its edges, with common slices at each strip.
  The retained long items are atoms.
\end{itemize}
\end{corollary}

\begin{proof}
Put $D=\ceil{1/\eta}$ and $\delta=\eta/(2D+3)$.
By \cref{lem:corridors} the initial component has at most $D$ strips.

\emph{Paths.}
A path without obtuse tracks needs no change. Otherwise choose a maximal nonempty sequence of consecutive obtuse tracks, together with the acute track or path end on each side.
Apply \cref{thm:zigzag} to this run in the full path.
Each geometric interval loses a corner of the run.
By \cref{lem:moves} every resulting path therefore has fewer tracks than its parent path.
Recurse on each path that still has an obtuse track.
The clipping rule preserves the original core inductively, since each new corner lies in an old one.
The transverse order and the occupied length bound are preserved as proved above.

\emph{Cycles.}
An all-acute cycle already has the required edge descriptions by \cref{lem:tracks}.
Otherwise follow the simple rectilinear loop joining consecutive corner centers along the strip midlines.
Its successive turns $t_i\in\{-1,1\}$, measured in quarter turns, sum to $\pm4$.
A strip is acute exactly when its two turns agree.
Since $\sum_i(t_i+t_{i+1})/2=\pm4$ with cyclic indices, at least four strips are acute.
The number of changes of sign is even, so the coordinate orientations can be continued consistently around the cycle.
Indeed corner types change exactly at obtuse strips.
We use this consistency only for the axes.

Choose a maximal sequence of obtuse strips and its two acute neighbors $E,E'$.
It forms a proper run $R$.
Let $Y$ be the complementary path from $E$ to $E'$.
The paths share exactly the two terminal strips, using opposite ends of each.
Merge the edge orders separately on $R$ and $Y$ as in \cref{lem:tracks}, starting with the same slices on each shared terminal.
Apply \cref{thm:zigzag} to $R$.

\emph{Updating the shared axes.}
On $Y$ perform the same changes to the advances of $E,E'$ as on $R$, before imposing geometric cuts on $Y$.
In detail, subdivide their divisible steps at the material boundaries, delete the same items and change each old terminal advance to its new thickness.
Copy the inserted empty advances at the corresponding places in each terminal's own order.
These insertions are possible in the sequence of $Y$, for example immediately before the next step of that terminal or at the end if there is none.
Keep all steps of the other tracks unchanged.
The two copies of each terminal now have identical transverse coordinates on their surviving slices, identical empty space and the same longitudinal positions of their items.

This change preserves feasibility on $Y$.
At an F contact, after any prefix of a terminal's old steps, its new progress is at least the old progress.
At a P contact it is at most the old progress.
These inequalities hold on either side of an inserted empty advance.
Indeed the initial slack of a positive shift begins at the old coordinate, and the final slack of a negative shift ends there.
All changes across deleted terminal advances have the outward sign by the construction of \cref{thm:zigzag}.
Hence every unchanged neighbor still clears the terminal.
Conversely each surviving terminal item sees unchanged neighboring coordinates at its first and last steps and has zero longitudinal translation.
This proves the assertion independently at the two terminals, including when a single strip neighbors both.

\emph{Matching the subdivisions.}
Take every geometric cut of $R$ at its \emph{new} coordinate on each of $E,E'$.
Apply the refinement above to $Y$ with all these prescribed coordinates.
No retained atom is split, since both systems use the same terminal atoms.
The cuts selected on behalf of one terminal may create additional cuts on the other, as in \cref{fig:terminal-marks}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.93cm,y=1cm,font=\small]
  \foreach \x/\y in {2/1,5/4,7/6,9/8}
     \draw[gray,thick,densely dotted] (\x,1.35)--(\y,0);
  \foreach \y/\axisname in {1.35/E,0/E'} {
    \draw[thick] (0,\y) node[left=4pt] {$\axisname$} -- (10,\y);
    \foreach \x in {0,10} \draw[thick] (\x,\y) ++(0,-.09) -- ++(0,.18);
  }
  \foreach \x/\y in {2/1.35,7/1.35,4/0,8/0}
    \draw[very thick,blue!60!black] (\x,\y) ++(0,-.15) -- ++(0,.30);
  \foreach \x/\y in {5/1.35,9/1.35,1/0,6/0}
    \draw[very thick,orange!75!black,fill=white] (\x,\y) circle (2.5pt);
  \node[fill=white,inner sep=2pt] at (3.15,.675) {$Y$};
\end{tikzpicture}
\caption{Matching cuts on the two terminal axes after the moves on $R$. Each bar is a prescribed cut from $R$. The dotted line joins the two coordinates at a time chosen on $Y$ for this cut. The circles mark the additional cuts to extend into the separated parts of $R$. The example shows distinct projections.}
\label{fig:terminal-marks}
\end{figure}

For each geometric interval of $R$, extend the additional cuts on its $E$ piece through the path attached to that piece, using its local feasible system.
Do the same at $E'$.
If a terminal piece is absent, its range contains no surviving item and needs no extension.
A removed corner separates the two terminals in every interval of $R$.
Thus the two extensions use disjoint paths and neither induces a further cut on the opposite terminal.
At the removed corner the previously clipped end stays fixed.

On each shared terminal keep the common transverse subdivision, ignoring zero widths and omitting ranges with no remaining item.
For a surviving subinterval take the longitudinal end determined by $R$ on its side and the one determined by $Y$ on the other side.
Equivalently intersect the two terminal rectangles.
They contain the same surviving items, and clipping at the two distinct ends affects disjoint original corners.
The edge descriptions on the two sides remain valid.
Their slices can be refined to a common subdivision, since no retained atom was split, and merged along each resulting path by the insertion argument of \cref{lem:tracks}.
All new short items cut in these refinements are set aside.
Every resulting path uses at most one interval of $Y$ and at most one attached part of an interval of $R$ at each end.
Paths lying entirely in $R$ may also remain.
If $R$ has $q$ tracks, the length is at most $(D-q+2)+2q\le2D+2$.
We now proceed as for paths.

\emph{Bounds.}
There are at most $2D+3$ levels of applications including the initial cycle step.
At any level the item sets of the runs are disjoint, so the total deleted profit is at most $(2D+3)\delta P=\eta P$.
The number of cuts and pieces in each application is bounded in terms of $D,\delta$ by \cref{thm:zigzag,lem:moves}.
For the cycle, projecting the terminal cuts and then extending the induced cuts requires only two rounds of path refinement, each on boundedly many paths of bounded length.

Here is one explicit bound. Put $Q=2D+2$, use $K,k$ from the proof of \cref{thm:zigzag}, and take the least integer $H$ with $\sum_{j=1}^H1/j>16(k+2)/\delta$. Set
\[
 G=1000(H+1)(K+1)(Q+1)(k+2),\qquad F=10(Q+1)(G+1).
\]
One application on at most $Q$ tracks uses at most $G$ cut times and intervals combined. Indeed, there are at most $H$ isolated terminal atoms and $H+1$ intervening intervals. Within each there are at most $K$ stages and one remainder, with at most $Q$ balanced intervals per stage. In each balanced interval we need at most $70k$ subdivisions or the two ends of each of at most $k+2$ isolated atoms, plus the two ends of a hole. Each stage adds at most two endpoints for a terminal mark and a group of initial empty advances. Each remainder needs at most $4(k+2)$ endpoints of suffix atoms and the boundaries of the discarded stage and suffix. The odd case uses just one balanced partition and two groups of empty advances.

Thus a path application produces fewer than $F$ pieces and cuts combined, counting a time separately on every track. In the cycle step there are at most $2G$ prescribed terminal coordinates, hence at most $2G$ new cut times on $Y$. Each such time induces at most two further cuts to extend along paths of length at most $Q$. Even counting every resulting interval and cut separately on every track, the cycle step produces fewer than $F^2$ pieces and cuts. Starting with at most $Q$ strips and allowing a factor $F^2$ at each of the $2D+3$ levels, including unchanged pieces and all earlier cuts, we may take
\[
 M(\eta)=Q F^{\,2(2D+3)} .
\]
None of these counts uses $\lambda$.
\end{proof}

\subsection{Lists, Auxiliary Rectangles and Containers}\label{sec:lists}

Each piece given by \cref{cor:acute} is acute, but it may contain arbitrarily many short items side by side.
We pack the items of a narrow band into containers and enclose these containers in a single auxiliary rectangle.
This rectangle enters the stack list as one item. A separate reserve takes care of items set aside earlier.

\begin{definition}[Structured packing]\label{def:structured}
A \emph{structure} with parameters $(c,\delta)$ consists of
\begin{itemize}
  \item a simple bipartite graph $G$ of maximum degree two on at most $c$ stacks, a layout as in \cref{def:layout} with $L_s$ and $T_s$ equal to the longitudinal and transverse lengths of $R_s$, respectively, and a number $c_s>0$ for every stack $s$,
  \item at most $c$ \emph{auxiliary rectangles}, each of positive width and height at most $1$ and belonging to a specified stack, and
  \item at most $c$ containers in total, with smallness $\delta$ for area containers. Each container is either \emph{free}, with a position in $K$, or has a position in the local coordinates of one auxiliary rectangle, inside that rectangle. Free containers are pairwise interior-disjoint and interior-disjoint from all strips. Within each auxiliary rectangle, the containers are pairwise interior-disjoint.
\end{itemize}
A \emph{structured packing} consists of a packing of items into the individual containers and a feasible solution of \StackP on $G$ without bins. In the solution, a stack $s$ may use its own auxiliary rectangles and items of $I$ whose length in $s$ lies in $[c_s,2c_s]$. Each auxiliary rectangle may occur at most once. No original item may occur more than once among all lists and containers.
The profit counts original items in the lists, in free containers and in the containers of auxiliary rectangles that occur in the lists. An unused auxiliary rectangle and its contents can be omitted.
\end{definition}

By \cref{lem:realize}, a structured packing gives a packing with the same profit. Realize the lists in the layout, translating the local container placements with their auxiliary rectangles.

\begin{theorem}[Structure]\label{thm:structure}
For every $\eta\in(0,1/10]$ there is a constant $c=c(\eta)$ such that every instance has a structured packing with parameters $(c,\eta)$ and profit at least $(1-c_{\mathrm{st}}\,\eta)\OPT$, where $c_{\mathrm{st}}$ is an absolute constant.
\end{theorem}

\begin{proof}
For $\OPT=0$ take the empty structure. In the rest of the proof we assume $\OPT>0$.

\emph{Parameters.}
Take a positive integer $M=M(\eta)$ bounding both the number of pieces per component and the number of cuts per strip in \cref{cor:acute}.
The essential point is that this bound depends only on $\eta$. We may therefore choose the parameters in the following order.
\[
  \begin{gathered}
    r\coloneqq\frac{1}{(2M+1)\ceil{4/\eta}},\qquad
    \sigma\coloneqq\frac{r}{16(M+1)},\\
    m\coloneqq\Ceil{\max\Bigl\{\frac{16}{r},\frac{9}{\eta},\frac{1}{r_{\mathrm{RA}}}\Bigr\}}^2,
    \qquad
    \lambda\coloneqq\min\Bigl\{\frac{r}{64(M+1)},\frac{\sigma}{10m^2}\Bigr\}.
  \end{gathered}
\]
Apply \cref{lem:corridors} with these $\eta,\lambda$ to an optimal packing.
Set aside the short items sharing an interior transverse level with a long item as in \cref{sec:zigzag}, and apply \cref{cor:acute} to every component.
The protected items become free singleton containers. The reserve of each free cell becomes a free area container holding its deferred items by property~\ref{tc:def} of \cref{lem:corridors}.

Fix an original strip $S$ of a component and put $T=T_S$ and $C=C_S$. We give the construction for a horizontal strip, exchanging the axes for a vertical one.
The pieces of $S$ have transverse intervals with disjoint interiors. Every piece contains the part of the core in its own transverse interval. Its remaining corners lie outside the interior of this core, which is also interior-disjoint from every piece of any other strip.

\emph{The reserve of a strip.}
The at most $M$ transverse intervals of pieces of $S$, together with at most $M+1$ gaps, cover the transverse interval of $S$. One interval or gap $\Xi$ has length at least $T/(2M+1)$.
If $\Xi$ is a gap, take a free rectangle of size $C\times rT$ spanned by the longitudinal interval of the core and a subinterval of $\Xi$.
If $\Xi$ belongs to a piece, choose $\ceil{4/\eta}$ consecutive subintervals of $\Xi$ of length $rT$ each. They fit by the choice of $r$.
Each item of the piece has thickness at most $\lambda T\le rT$, so its transverse interval overlaps at most two of these subintervals in positive length.
For some subinterval, the items with such an overlap have total profit at most $2/\ceil{4/\eta}\le\eta/2$ times the profit of the piece. Delete these items.
The product of the core interval and the chosen subinterval now gives an empty rectangle of size $C\times rT$ inside the piece.
In either case call the chosen rectangle the \emph{reserve} of $S$. When it lies in a piece it is an auxiliary rectangle, with a transverse interval disjoint in its interior from all remaining items of the piece.

\emph{Available length in a piece.}
For a piece $\varrho$, measure its transverse coordinate from its outer side. Acuteness gives a common outer side at both incident corners, and an isolated piece may use either side.
For every neighbor $\varrho'$ use the monotone traversal of their shared corner given by \cref{cor:acute}, from the outer to the inner vertex. Equivalently, traverse the corresponding two-coordinate staircase, reversing it if necessary, with both transverse coordinates increasing weakly from zero.
For $0\le y\le T_\varrho$, let $\chi_{\varrho'}(y)$ be the coordinate of $\varrho'$ when the coordinate of $\varrho$ \emph{first reaches} $y$ in this traversal. Here $T_\varrho$ is the transverse length of the piece.
This convention takes the value before any advance by $\varrho'$ at the level $y$.
Let $\Phi(y)$ be the longitudinal interval of $\varrho$ trimmed by $\chi_{\varrho'}(y)$ at the end of each incident neighbor $\varrho'$.
It contains the core interval since each trimming is at most the corresponding corner extent.

If an item's transverse interval ends at $b$, its longitudinal interval is contained in $\Phi(b)$.
Indeed, for each neighbor, the last advance of $\varrho$ through the open item interval reaches $b$ with the other coordinate $\chi_{\varrho'}(b)$. This is precisely the clearance required by the boundary curve, or by the last-step charge in a type P description.
Since the functions $\chi_{\varrho'}$ are nondecreasing, $\Phi(y')\subseteq\Phi(y)$ for $y'\ge y$. In particular, $\Phi(y)$ contains the longitudinal interval of every item starting at or after $y$.

\emph{Portions and bands.}
Remove the reserve interval if it lies in $\varrho$. Call the remaining positive-length intervals of $\varrho$ its \emph{portions}. There are at most $M+1$ portions in $S$ because only one piece can contain its reserve.
Every surviving item of the piece belongs to a single portion.
In a portion of thickness $\Psi\le\sigma T$, keep the long items and set aside the short ones as junk.
For a thicker portion we use the following construction.

Put $a=\Psi/m$ and divide the portion into $m$ consecutive \emph{bands} of thickness $a$, numbered from the outer side.
Assign each item to the band containing its transverse start, taking the later band at an internal boundary.
Consider the $\floor{\sqrt m/3}$ disjoint triples of bands $3q+1,3q+2,3q+3$, starting with $q=0$.
Delete the items assigned to the cheapest triple. Since $\sqrt m\ge9/\eta$, this costs at most $1/\floor{\sqrt m/3}\le\eta$ times the profit of the portion.
In all earlier bands we keep the long items and set aside the short items as junk.
Let $b$ be the coordinate where the deleted triple begins.

Index the bands after the triple by $g=0,1,\dots$ in order. The band starting at $y_g=b+(3+g)a$ has its assigned items packed within longitudinal interval $\Phi(y_g)$ and transverse length $a+\lambda T$, including any overhang into the next band.
Use \cref{lem:ra} with $s=1/(10m)$. We have $s\le r_{\mathrm{RA}}$ and
\[
  C_{\mathrm{RA}}s\le \frac{1}{10r_{\mathrm{RA}}m}
  \le \frac{1}{10\sqrt m}\le\eta.
\]
We lose at most this fraction of the band's profit and obtain at most $N_{\mathrm{RA}}(s)$ containers in an auxiliary rectangle $\Pi_g$ of longitudinal interval $\Phi(y_g)$.
All area containers satisfy smallness $\eta$ because $s\le\eta$.
Since $\lambda T\le\sigma T/(10m^2)\le a/(10m)$, the transverse length of $\Pi_g$ is bounded by
\[
 (a+\lambda T)\bigl(1+1/(10m)\bigr)
 \le a\bigl(1+1/(10m)\bigr)^2\le a+a/(3m).
\]
Place the rectangles $\Pi_g$ consecutively from transverse coordinate $b+\lambda T$, beyond the ends of all kept earlier items. The end of $\Pi_g$ is at most
\[
  b+\lambda T+(g+1)\bigl(a+a/(3m)\bigr)
  \le b+(g+2)a\le y_g ,
\]
where $g+1\le m$. Thus every rectangle stays within the portion and ends before its original band begins. We may omit rectangles of empty bands.

\emph{The stack solution.}
Use one stack per piece $\varrho$, with span $L_\varrho$ and thickness budget $T_\varrho$ equal to its two corresponding side lengths. Two pieces are adjacent exactly when their interiors overlap.
By \cref{cor:acute} the pieces form a layout, using the outer sides just specified.
The \emph{events} of $\varrho$ are its kept long items, the rectangles $\Pi_g$ of all its portions and, if present, its reserve.
Their transverse intervals have disjoint interiors. Indeed the kept long intervals in the transverse direction were isolated by the initial junk removal, and the band construction leaves room for their overhangs.
Read the events from the outer side to obtain the list. The total thickness is at most $T_\varrho$.

For each edge $\{\varrho,\varrho'\}$ use its continuous corner traversal. Give an event $e$ of $\varrho$ the time at which its transverse end $b_e$ is first reached. Use the same rule for $\varrho'$.
Order the events in this edge by these times. This extends each list. Times of events from opposite pieces are distinct, since a positive end coordinate is first reached by advancing its own coordinate and each segment advances only one coordinate.
This construction uses each edge separately and works on cycles as well.
All events of $\varrho'$ preceding $e$ have transverse intervals contained in $[0,\chi_{\varrho'}(b_e)]$. Hence
\[
  x_{\varrho',e}\le\chi_{\varrho'}(b_e).
\]
Every event fits in $\Phi(b_e)$. For kept items this follows from their original clearance in the piece. For $e=\Pi_g$ we have $\Phi(y_g)\subseteq\Phi(b_e)$ by $b_e\le y_g$. For a reserve the core interval is always available.
Consequently
\[
  \len_e+\sum_{\varrho'\sim\varrho}x_{\varrho',e}
  \le \abs{\Phi(b_e)}+\sum_{\varrho'\sim\varrho}\chi_{\varrho'}(b_e)
  =L_\varrho.
\]
These are the length tests. With $c_\varrho=C$, every original item kept directly on the list has length in $(C,(1+2\lambda)C]\subseteq[c_\varrho,2c_\varrho]$.
This uses the original length bound from property~\ref{tc:pen}, which translations preserve.

\emph{The junk.}
All junk from $S$ has length at most $C$ and thickness at most $\lambda T$.
We bound its area by source.
\begin{itemize}
  \item Items originally sharing an interior transverse level with a long item contribute at most $4\lambda CT$.
  \item At most $M$ cuts contribute at most $2\lambda(1+2\lambda)CT$ apiece. An item cut at a given level lies within distance $\lambda T$ of it on either side.
  \item The thin portions have total thickness at most $(M+1)\sigma T$.
  \item In a thicker portion, bands before the deleted triple occupy at most $\sqrt m\,a=\Psi/\sqrt m$ of its thickness. Including the overhangs and summing over portions gives at most $T/\sqrt m+(M+1)\lambda T$.
\end{itemize}
For each of the last three estimates, at a fixed transverse level the items whose transverse interiors contain that level cover total length at most $(1+2\lambda)C$. This bound holds initially by property~\ref{tc:pen} and is preserved by the moves of \cref{cor:acute}. Integrate the bound separately for each source at the time its items are set aside.
Since $4+2M+(M+1)\le4(M+1)$ for $M\ge1$, the total area is at most
\[
  (1+2\lambda)\Bigl(4(M+1)\lambda+(M+1)\sigma+\frac1{\sqrt m}\Bigr)CT
  \le1.2\cdot\frac{3r}{16}\,CT\le\frac r4\,CT .
\]
Each of the three terms inside parentheses is at most $r/16$ by the choice of parameters.
If there is any junk, \cref{thm:steinberg} packs it into a rectangle of size $C\times rT/2$. Indeed, twice the area is at most the rectangle area and $\lambda T\le rT/4$ makes the correction term vanish.
Apply \cref{lem:ra} with $s=\min\{\eta,r_{\mathrm{RA}}\}$. The enlarged rectangle fits in the reserve since $s\le1$. This gives boundedly many containers of the required types for all but at most a $C_{\mathrm{RA}}\eta$ fraction of the junk profit.
In a gap these are free containers. Inside a piece they are the local containers of the reserve event.

\emph{Size and profit.}
The grid and the total strip count are bounded by \cref{lem:corridors} once $\eta$ fixes $\lambda$. Each strip has at most $M$ pieces, at most $(M+1)m$ bands and one reserve. Each use of \cref{lem:ra} yields boundedly many containers. For clarity, let $N$ bound $1$ and the two values of $N_{\mathrm{RA}}$ used above, and take $\kappa_1$ from \cref{lem:corridors} to be an integer upper bound. The protected items induce at most $(2\kappa_1+1)^2$ grid cells. A common upper bound for the three counts in \cref{def:structured} is therefore
\[
 c(\eta)=\kappa_1+(2\kappa_1+1)^2+
 \kappa_1\bigl(M+((M+1)m+1)(N+1)\bigr).
\]
Free containers lie in protected items, cell reserves or disjoint portions of strip cores outside the pieces. No two intersect in their interiors and all are interior-disjoint from every piece.
Each batch of deletions or repackings acts on disjoint item sets within that batch.
Measured in units of $\eta\OPT$, the losses are at most $6$ for \cref{lem:corridors}, $1$ for \cref{cor:acute}, $1/2$ for the strip reserves, $1$ for the triples, $1$ for repacking the bands and $C_{\mathrm{RA}}$ for the junk.
Thus $c_{\mathrm{st}}=10+C_{\mathrm{RA}}$ suffices.
\end{proof}

\Cref{fig:bands} shows the construction for one portion.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.54,font=\small]
  \foreach \xoff in {0,13} {
    \begin{scope}[shift={(\xoff,0)}]
      \draw[thick] (0,0) rectangle (10,5);
      \ifnum\xoff=0
        \fill[red!16] (1.1,1.5) rectangle (10,3);
        \fill[pattern=north east lines,pattern color=red!28] (1.1,1.5) rectangle (10,3);
        \foreach \y in {0.5,1,...,4.5} {\draw[gray!65] (0,\y)--(10,\y);}
        \node[fill=red!16,inner sep=1pt] at (5.5,2.25) {deleted triple};
        \draw[<->] (10.4,3)--(10.4,3.5) node[midway,right] {$a$};
        \foreach \x/\y in {1.3/3.05,3.3/3.1,5.6/3.05,7.8/3.1,2.1/3.6,4.4/3.65,6.9/3.6,3.0/4.1,6.0/4.15,2.2/4.6,5.0/4.6}
          {\filldraw[fill=green!25,draw=green!50!black] (\x,\y) rectangle (\x+1.7,\y+0.3);}
      \else
        \foreach \g in {0,1,2,3} {
          \pgfmathsetmacro{\startx}{\g==0 ? 1.1 : 1.8}
          \filldraw[fill=yellow!35,draw=black] (\startx,1.52+0.51*\g) rectangle (10,1.52+0.51*\g+0.51);
          \node at (5.9,1.775+0.51*\g) {\scriptsize $\Pi_{\g}$};
        }
      \fi
      \filldraw[fill=blue!18,draw=blue!60!black] (0.55,0.06) rectangle (9.85,0.36);
      \filldraw[fill=blue!18,draw=blue!60!black] (0.65,0.56) rectangle (9.6,0.86);
      \filldraw[fill=blue!18,draw=blue!60!black] (1.2,1.06) rectangle (9.5,1.36);
      \draw[very thick,red!75!black] (0,0)--(0.5,0)--(0.5,1)--(1.1,1)--(1.1,3.4)--(1.8,3.4)--(1.8,5);
      \node[below] at (5,-0.1) {outer side};
    \end{scope}
  }
\end{tikzpicture}
\caption{Schematic detail of a portion, with the boundary curve of its left corner in red. On the left we retain long items (blue) before a deleted triple of bands. On the right each later band contributes one auxiliary rectangle. Moving these rectangles toward the outer side allows for their slightly increased thickness. Their longitudinal intervals are those available at the starts of the original bands.}
\label{fig:bands}
\end{figure}

\section{An Approximation Scheme for \StackP}\label{sec:algorithm}

We give a polynomial-time approximation scheme for \StackP with a constant number of stacks and bins under the two hypotheses of \cref{lem:pools} (see \cref{thm:stack}). These restrict the lengths of items eligible in both orientations and the cost functions of the bins.
The difficulty is that the thicknesses of the items may spread over arbitrarily many well-separated scales, so that a dynamic program cannot afford to remember, scale by scale, what the lists look like.
We show that a near-optimal solution can be reorganized such that, for every threshold on the thickness, the thin items of a list essentially precede the thick ones.
A dynamic program can then insert the items scale by scale and only has to remember a bounded number of coordinates.

Throughout this section, $d$ and $b$ bound the numbers of stacks and bins, respectively, and $n\ge2$ bounds the number of items.
We keep the same $n$ in all subproblems.
The parameters $d,b$ and the integer accuracy parameter $k\ge2$ are constants.
We may assume $n\ge n_0(k,d)$, since smaller instances can be solved by enumerating the assignments, lists and interleavings.
All running times below allow a polynomial factor in the binary encoding length.

\subsection{Charged Solutions}\label{sec:charged}

It is convenient to let an item occupy more of the thickness of its stack than its own thickness, and to allow empty steps.

\begin{definition}[Charged solution]\label{def:charged}
A \emph{charged solution} of an instance of \StackP is defined like a solution, with the following changes.
The list of a stack $s$ is a finite sequence of \emph{steps}.
A step is either \emph{real}, in which case it carries an item $j\in J_s$ (every item of $J_s$ is carried by exactly one step), or a \emph{ghost}, which carries no item.
Every step has a \emph{charge} $c\ge0$, with $c\ge\thi_j$ if it carries $j$; a real step is \emph{tight} if $c=\thi_j$.
The \emph{coordinate} of $s$ after a step is the sum of the charges of this step and of all earlier steps of $s$; the coordinate before the first step is $0$.
An interleaving of an edge $\{s,u\}$ is a linear order of the steps of $s$ and $u$ extending both lists, and for a step $j$ of $s$, the number $x_{u,j}$ is the coordinate of $u$ after the last step of $u$ that precedes $j$ in the interleaving (and $0$ if there is none).
A charged solution is \emph{feasible on the stacks} if the final coordinate of every stack $s$ is at most $T_s$ and every real step passes the length test~\eqref{eq:length}.
It is \emph{feasible} if in addition the bin capacities~\eqref{eq:bin} hold.
Both notions require eligibility and forbid repeated use of an item.
\end{definition}

A solution is a charged solution without ghosts in which all steps are tight.
Conversely, deleting the ghosts of a feasible charged solution and making all steps tight gives a feasible solution of the same profit, because no value $x_{u,j}$ increases.
We also allow a step to carry a \emph{packet} (\cref{sec:packets}) with thickness $\thi_B$ and length $\len_B$.
In all exchanges below we track the bin loads separately.
In particular, \cref{lem:exchange} applies to a solution feasible on the stacks, since its proof leaves the bin assignments unchanged.

\begin{definition}[Local word]
Let $s$ be a stack of a charged solution.
A \emph{local word} of $s$ is a linear order of the steps of $s$ and of its neighbors whose restriction to the steps of $s$ and $u$ is the interleaving of $\{s,u\}$, for every $u\sim s$.
\end{definition}

A local word exists.
In each gap between consecutive steps of $s$, and before its first and after its last step, concatenate the two neighbor subsequences in their given orders.
If $s$ has no step, use a single gap. The neighbors of $s$ are nonadjacent since $G$ is bipartite.
In a local word of $s$, let $e_1,\dots,e_m$ be the steps of the neighbors in their order, and define the \emph{availabilities}
\begin{equation}\label{eq:avail}
  A_0\coloneqq L_s,\qquad A_q\coloneqq L_s-\sum_{a\le q}\mathrm{charge}(e_a)\quad(1\le q\le m).
\end{equation}
The steps of $s$ between $e_q$ and $e_{q+1}$ form the \emph{gap} $q$ (gap $0$ is before $e_1$, gap $m$ after $e_m$).
The length test of a real step $j$ of $s$ in gap $q$ reads $\len_j\le A_q$.

\begin{lemma}[Exchange inside a list]\label{lem:alap}
Consider a charged solution feasible on the stacks, a stack $s$ with a local word and a nonempty consecutive sublist $\Sigma$ of $s$.
Let $Y$ be a set of items or disjoint packets eligible for $s$ and unused outside $\Sigma$, such that~\eqref{eq:tail} holds with $J_s$ replaced by the objects carried by $\Sigma$.
Let $q_1,q_2$ be the gaps of the first and last steps of $\Sigma$.
Replace the subword from the first to the last step of $\Sigma$, keeping the neighbor steps in order.
Put each $y\in Y$ as a tight real step in gap
\[
  g(y)\coloneqq\max\{q\in\{q_1,\dots,q_2\}:A_q\ge\len_y\}.
\]
Order the new steps in each gap by non-increasing length.
At the end of the replacement subword add one ghost that restores the coordinate just after $\Sigma$.
The resulting solution is feasible on the stacks, and no value $x_{v,j}$ of a step $j$ outside $\Sigma$ increases.
\end{lemma}

\begin{proof}
If $Y=\emptyset$, the ghost takes the entire charge of $\Sigma$ at its last position, which proves the assertion. Otherwise proceed as follows.
Let $\len_{\max}$ be the largest length in $Y$.
By~\eqref{eq:tail}, for every $0\le z<\len_{\max}$ the set $\Sigma$ carries an item longer than $z$, hence, by finiteness, an item of length at least $\len_{\max}$.
This item lies in a gap $q\ge q_1$ and passes its length test, so $\len_{\max}\le A_q\le A_{q_1}$.
Thus $g(y)$ is defined for every $y\in Y$, and $y$ passes its length test, because $A_{g(y)}\ge\len_y$.
Let $q_1<q\le q_2$.
The new real steps before $e_q$ are those with $g(y)\le q-1$, that is, with $\len_y>A_q$.
Every item of $\Sigma$ of length more than $A_q$ lies before $e_q$, since the steps after $e_q$ have availability at most $A_q$.
By~\eqref{eq:tail} with $z=\max\{0,A_q\}$, and since lengths are positive and charges are at least thicknesses, the total charge of the new steps before $e_q$ is at most that of the old steps of $\Sigma$ before $e_q$.
For $z=0$ we obtain that the total thickness of $Y$ is at most the total charge of $\Sigma$, so the ghost has a non-negative charge.
Hence the coordinate of $s$ seen by $e_q$ does not increase, and the steps outside the range of $\Sigma$ see the same coordinates as before.
The steps of $s$ outside $\Sigma$ keep their gaps.
\end{proof}

Taking for $Y$ the items of $\Sigma$ itself puts every item as late as possible within this subword.
For simultaneous replacements on one side of the bipartition, including changes to the bins, we first use distinct temporary copies of the new items.
The old items serve only to certify the tail inequalities. Once all replaced assignments have been removed we identify the copies with the original items, provided that the new assignments are pairwise disjoint and avoid every unchanged assignment.
The subwords of distinct sublists of one stack are disjoint, and the operations at different stacks on one side affect disjoint edge sets.

\subsection{Grouping Items into Packets}\label{sec:packets}

The first lemma replaces the items of similar thickness that a solution uses by $O(\log n)$ \emph{packets}.
It combines grouping by density (profit per thickness) with linear grouping by length, and it treats the bins and the lists of the stacks at the same time, because all of them compete for the same items.
We state it for an abstract pool so that it can be applied to vertical and to horizontal stacks.

\subparagraph*{Setting.}
Fix integers $C_0,d,b\ge 0$ and $\delta\in(0,1/10]$ with $1/\delta\in\Z$.
A \emph{pool} is a set $Q$ of at most $n$ items; every $i\in Q$ has a thickness $\thi_i$, a length $\len_i>0$ and a profit $p_i>0$, and there is $a>0$ with $a\le\thi_i\le n^{C_0}a$ for all $i\in Q$.
There are $d$ \emph{lists} and $b$ \emph{bins}. An item may be eligible for any subset of these destinations and has a cost $c_{i,j}\ge 0$ at each eligible bin $j$.
Ignore items having no eligible destination.
A \emph{reference} is a set $R\subseteq Q$ together with a map that sends every $i\in R$ to a list or bin for which it is eligible.
We write $R_s$ for the items sent to list $s$, $P_0\coloneqq p(R)$, and $\Lambda_j$ for the total cost of the items sent to bin $j$.

A \emph{packet} for a list $s$ is a nonempty set $B\subseteq Q$ of items eligible for $s$; its thickness is $\thi_B\coloneqq\sum_{i\in B}\thi_i$, its length is $\len_B\coloneqq\max_{i\in B}\len_i$, and its profit is $p(B)$.
A \emph{description} consists of a set $Q_j\subseteq Q$ of items eligible for bin $j$, for every bin $j$, and of a set of \emph{colors}; every color $c$ has a list $s(c)$ and a nonempty set of \emph{options}, which are packets for $s(c)$.
The options of one color are either a single packet or pairwise different singletons.
Options of different colors are disjoint from each other and from all sets $Q_j$, and the sets $Q_j$ are pairwise disjoint.
A \emph{choice} selects at most one option of every color.

\begin{lemma}[Packets]\label{lem:packets}
There is a constant $\kappa_0$, depending only on $C_0,d,b,\delta$, such that the following holds.
In time $n^{O(1)}$ one can enumerate a family of descriptions, each with at most $\kappa_0\log(2n)$ colors, such that for every reference there are a description of the family and a choice with the following properties.
\begin{enumerate}
  \item\label{pk:profit} The total profit of the sets $Q_j$ and of the chosen packets is at least $(1-7(b+1)\delta)P_0$.
  \item\label{pk:load} For every bin $j$, the total cost of $Q_j$ is at most $(1+7\delta)\Lambda_j$.
  \item\label{pk:dom} For every list $s$ and every $z\ge 0$, the chosen packets $B$ of the colors with $s(c)=s$ satisfy
  \[
    \sum_{B:\ \len_B>z}\thi_B\ \le\ \sum_{i\in R_s:\ \len_i>z}\thi_i .
  \]
\end{enumerate}
The exponent of the running time depends on $C_0,d,b,\delta$.
\end{lemma}

By property~\ref{pk:dom} and \cref{lem:exchange,lem:alap}, the chosen packets can replace the items of $R_s$ in a list or sublist of a stack.
To expand a packet, replace its step on every incidence by its items in a common order.
Their total thickness is $\thi_B$ and each has length at most $\len_B$.

\begin{proof}
The family contains the empty description, which covers $P_0=0$.
Assume $P_0>0$. We describe an enumeration of guesses and analyze those corresponding to the reference.
Reject any guess violating eligibility, disjointness or one of the specified size bounds.
Use the least remaining pool thickness for $a$ if no lower scale is supplied.

\emph{Guessing the scales.}
Guess the maximum profit $p_{\max}$ in $R$ and an integer $0\le e\le\ceil{\log_{1+\delta}n}$ such that $P=(1+\delta)^e p_{\max}$ satisfies $P_0\le P\le(1+\delta)P_0$.
Since $p_{\max}\le P_0\le np_{\max}$, there are $O(n\log n)$ guesses.
For every bin $j$ guess either $U_j=0=\Lambda_j$ or, by scaling the largest positive cost assigned there in the same way, a value $U_j$ with $\Lambda_j\le U_j\le(1+\delta)\Lambda_j$.
Remove from the pool all items with $p_i>P$ or $p_i<\delta P/n$. The latter have total profit at most $\delta P$ in $R$.
For a bin with $U_j=0$, forbid all items with $c_{i,j}>0$.
For a bin with $U_j>0$, put $r_{i,j}\coloneqq c_{i,j}P/(p_iU_j)$ and forbid the assignment of $i$ to $j$ if $r_{i,j}>1/\delta$.
The items of $R$ sent to $j$ with $r_{i,j}>1/\delta$ satisfy $p_i<\delta Pc_{i,j}/U_j$, so their total profit is at most $\delta P\Lambda_j/U_j\le\delta P$; we remove them from $R$.
Remove items with no remaining destination. So far, $R$ lost profit at most $(b+1)\delta P$. If the pool is now empty, use the empty description.

\emph{Groups.}
The \emph{record} of an item consists of the set of lists and bins for which it is (still) eligible and, for every such bin with $U_j>0$, the value $r_{i,j}$ rounded up to a multiple of $\delta$.
There are at most $2^{d+b}(1/\delta^2+1)^b$ records.
Group items by record and by the interval containing their density $p_i/\thi_i$ in the geometric grid starting at $\delta P/(n^{C_0+1}a)$ with ratio $1+\delta$.
Write $[\rho_g,(1+\delta)\rho_g)$ for the density interval of group $g$.
All remaining densities lie between $\delta P/(n^{C_0+1}a)$ and $P/a$, so the number $G$ of groups is $O(\log(2n))$, with a hidden constant depending on $C_0,d,b,\delta$.
Put $D\coloneqq\max\{1,d+b\}$, $q\coloneqq 1/\delta$ and $M\coloneqq 2GqD$.
An item is \emph{high} if $p_i>\delta P/M$ and \emph{low} otherwise.
Fewer than $M/\delta$ high items belong to $R$. Put $K_{\mathrm h}=\min\{n,\ceil{M/\delta}\}$.

\emph{Low items.}
Fix a group $g$, and let $T_g$ be the total thickness of its low items in $R$.
Guess the integer $\beta_g\coloneqq\floor{\rho_gT_gG/(\delta P)}$ and put $A_g\coloneqq\beta_g\,\delta P/(G\rho_g)\le T_g$.
Since $\sum_g\rho_gT_g\le P$, we have $\sum_g\beta_g\le G/\delta$, so there are at most $\binom{G+G/\delta}{G}=2^{O(G)}$ guesses for all groups together, which is $n^{O(1)}$.
If $A_g=0$, create no low packet or bin assignment for this group.
Otherwise, regard thickness as a divisible quantity. Reject a guess if $A_g$ exceeds the thickness of the low items of $g$ in the pool.
Order the low items of group $g$ in the pool by non-decreasing length, with ties broken by index, and lay them out consecutively on a line, item $i$ occupying an interval of length $\thi_i$; do the same with the low items of group $g$ in $R$.
We call the position on these lines the \emph{rank} in the pool and in $R$, respectively.
Since $R\subseteq Q$, for every $y$ the pool contains at least as much thickness of length at most $y$ as $R$ does.
Hence
\begin{equation}\label{eq:rank}
  \text{the length at pool rank } x \text{ is at most the length at rank } x' \text{ in } R \text{ whenever } x\le x'.
\end{equation}
Put $\tau_g\coloneqq A_g/q$. For $u=1,\dots,q-1$, the \emph{piece} $u$ is the part of the pool line with ranks in $[(u-1)\tau_g,u\tau_g)$, and its \emph{charged portion} is the part of the line of $R$ with ranks in $[u\tau_g,(u+1)\tau_g)$, which exists because $T_g\ge q\tau_g$.
By~\eqref{eq:rank}, every length in piece $u$ is at most every length in its charged portion.
For every $u$ and every list or bin $x$, guess the amount of thickness of the charged portion of $u$ that the reference sends to $x$, rounded down to a multiple of $\delta\tau_g/D$.
These are at most $(D/\delta+1)^{D}$ guesses per piece, hence $n^{O(1)}$ guesses for all $Gq$ pieces together.
Reject guesses whose amounts sum to more than $\tau_g$ or assign positive thickness to an ineligible destination.
Cut intervals of the guessed lengths from piece $u$, consecutively in a fixed order of the destinations, and discard the remainder.
Keep only the items entirely contained in each interval.
Add those from a bin interval to the corresponding set $Q_j$.
For a list $s$, if any items remain in its interval, they form one packet, the unique option of a new color for $s$.
This creates at most $GqD$ colors.

\emph{Property~\ref{pk:dom} for low items.}
A packet $B$ made from piece $u$ of group $g$ for list $s$ has thickness at most the thickness that $R_s$ has in the charged portion of $u$, and length at most every length in that portion.
The charged portions for different $u$ and $g$ are disjoint parts of the items of $R$.
Hence, for every $z$, the packets for $s$ of length more than $z$ are together at most as thick as the low items of $R_s$ of length more than $z$.

\emph{Profit of low items.}
Measure a part of a line by $\rho_g$ times its thickness.
The low part of $R$ has measure $\sum_g\rho_gT_g$, which is at least $1/(1+\delta)$ times its profit.
Rounding $T_g$ down to $A_g$ loses measure at most $\delta P/G$ per group.
Omitting the last piece costs $\rho_gA_g/q=\delta\rho_gA_g$ and rounding all destination amounts down costs at most $\delta\tau_g$ in thickness per piece, hence at most $\delta\rho_g A_g$ in measure per group.
As $\sum_g\rho_gA_g\le P$, the chosen intervals have measure at least $\sum_g\rho_gT_g-3\delta P$.
At most $2GqD=M$ low items straddle interval endpoints. Each costs at most $\delta P/M$ in profit, and the profit of every whole retained item is at least its measure.
Since the difference between the low profit of $R$ and its measure is at most $\delta P$, the total loss for low items is at most $5\delta P$.

\emph{Load of low items.}
Let $j$ be a bin with $U_j>0$.
Match the thickness kept for $j$ from piece $u$ of group $g$ with an equal amount of thickness that the reference sends to $j$ in the charged portion of $u$.
Let $i'$ be an item of the piece and $i$ an item of $R$ whose slices are matched.
They have the same record, so $r_{i',j}\le r_{i,j}+\delta$, and both densities are in $[\rho_g,(1+\delta)\rho_g)$.
Per unit of thickness, the cost of $i'$ in $j$ is
\[
  \frac{c_{i',j}}{\thi_{i'}}=r_{i',j}\,\frac{p_{i'}}{\thi_{i'}}\,\frac{U_j}{P}\le(1+\delta)\rho_g(r_{i,j}+\delta)\frac{U_j}{P}\le(1+\delta)\frac{c_{i,j}}{\thi_i}+(1+\delta)\delta\rho_g\frac{U_j}{P}.
\]
Summing over all matched slices, and using $\sum_g\rho_gA_g\le P$, the low items in $Q_j$ have total cost at most $(1+\delta)\Lambda_j^{\mathrm{low}}+(1+\delta)\delta U_j$, where $\Lambda_j^{\mathrm{low}}$ is the cost of the low items that the reference sends to $j$.
For a bin with $U_j=0$, all costs are zero.

\emph{High items.}
Number the high items of the pool and take an $(n,K_{\mathrm h})$-family of perfect hash functions (\cref{thm:hash}), using the identity if $K_{\mathrm h}=n$.
Guess a function $f$ injective on the high items of $R$. For each of its classes guess the destination of the reference item in that class, or that there is none.
There are $n^{O(1)}(1+d+b)^{K_{\mathrm h}}=n^{O(1)}$ guesses because $K_{\mathrm h}=O(\log(2n))$.
For a class guessed for a list $s$, create a color whose options are the singleton high items of that class eligible for $s$. Reject the guess if there is no such option.
For a bin $j$, select at most one eligible item per class guessed for $j$, maximizing total profit.
If $U_j>0$, round each selected cost up to a multiple of $\delta U_j/K_{\mathrm h}$.
Require that the rounded costs plus the unrounded cost of the low items already in $Q_j$ sum to at most $(1+5\delta)U_j$.
If $U_j=0$, allow only zero costs.
This multiple-choice knapsack problem has at most $K_{\mathrm h}$ classes and $O(K_{\mathrm h}/\delta)$ relevant rounded costs.
A standard dynamic program indexed by class and rounded total cost solves it in polynomial time.
Discard infeasible guesses.
The chosen items are added to $Q_j$.

For the correct guesses, the high items that the reference sends to $j$ are a feasible choice: their rounded costs exceed their costs by at most $\delta U_j$ in total, so together with the low items the cost is at most $\Lambda_j+(1+\delta)\delta U_j+\delta\Lambda_j^{\mathrm{low}}+\delta U_j\le(1+5\delta)U_j$.
Hence the high items in $Q_j$ have at least the profit of the high items that the reference sends to $j$.
For the lists, the choice that selects in every color the item of $R$ in this class keeps all high items of the lists, and each of them is a packet with its own thickness and length.

\emph{Summary.}
Property~\ref{pk:dom} holds, because the chosen packets for $s$ are dominated by the low items of $R_s$ in their charged portions and by the high items of $R_s$ themselves.
The profit is at least $P_0-(b+1)\delta P-5\delta P\ge(1-7(b+1)\delta)P_0$, which is property~\ref{pk:profit}.
The cost of $Q_j$ is at most $(1+5\delta)U_j\le(1+5\delta)(1+\delta)\Lambda_j\le(1+7\delta)\Lambda_j$, which is property~\ref{pk:load}.
The number of colors is at most $GqD+K_{\mathrm h}=O(\log(2n))$.
All sets are disjoint: the intervals cut from the pieces are disjoint, a low item is never high, and different classes of $f$ are disjoint.
The total number of guesses is $n^{O(1)}$, and every description is computed in polynomial time.
\end{proof}

\subsection{Separating the Two Orientations}\label{sec:pools}

In our application, an item may be eligible for horizontal and for vertical stacks.
The dynamic program of \cref{sec:dp} treats the two orientations in different ways, and it would use such an item twice.
The next lemma shows that one may fix in advance, for every item, the orientation in which it may be used in a stack.

\begin{definition}[Pools]\label{def:pools}
Consider an instance of \StackP.
An item is \emph{ambiguous} if it is eligible for a horizontal and for a vertical stack.
A \emph{pool partition} is a partition $J=J_{\hor}\dotcup J_{\ver}$; a solution \emph{respects} it if horizontal stacks only contain items of $J_{\hor}$ and vertical stacks only items of $J_{\ver}$.
(Bins may contain items of both parts.)
\end{definition}

\begin{lemma}[Choice of pools]\label{lem:pools}
Fix the numbers $d$ of stacks and $b$ of bins and $\delta\in(0,1/10]$ with $1/\delta\in\Z$.
Consider an instance of \StackP with at most $n$ items in which
\begin{itemize}
  \item for every stack $s$ there is a number $C_s>0$ such that every ambiguous item eligible for $s$ has length in $[C_s,2C_s]$ in $s$, and
  \item every bin $b$ has a cost type in $\{w,h,wh,1\}$, that is, $c_{j,b}$ equals $w_j$, $h_j$, $w_jh_j$ or $1$ for all items $j$ eligible for $b$.
\end{itemize}
In time $n^{O(1)}$ one can enumerate $n^{O(1)}$ pool partitions such that for every feasible solution, of profit $P_0$ and with bin loads $\Lambda_b$, there are an enumerated pool partition and a solution that respects it, satisfies \eqref{eq:budget} and \eqref{eq:length}, has profit at least $(1-18\delta)P_0$, and whose load in every bin $b$ is at most $(1+\delta)^2\Lambda_b$.
The exponents depend on $d$, $b$ and $\delta$.
\end{lemma}

\begin{proof}
Items that are not ambiguous are put into the part in which they can be used in a stack (into $J_{\hor}$ if they are eligible for no stack).
It remains to distribute the ambiguous items.
Always include one arbitrary completion, covering the case of zero reference profit.
Fix a feasible solution, the \emph{reference}, with $P_0>0$.
As in the proof of \cref{lem:packets}, guess $P$ with $P_0\le P\le(1+\delta)P_0$.
Ambiguous items with $p_j>P$ are not in the reference; ambiguous items with $p_j<\delta P/n$ are removed from the reference, which costs at most $\delta P$.
Both kinds are distributed arbitrarily.

\emph{Groups.}
Group the remaining ambiguous items by their eligibility sets and by geometric intervals for width, height and profit.
Use ratio $1+\delta$ for all grids. For each eligibility set start the first two grids at its least width and height, respectively. Start the profit grid at $\delta P/n$.
Write $[\rho_g,(1+\delta)\rho_g)$ for the profit interval of group $g$.
For a fixed eligibility set, all widths lie in $[C_s,2C_s]$ for an eligible horizontal stack $s$ and all heights in $[C_u,2C_u]$ for an eligible vertical stack $u$.
Hence there are $O(1)$ classes of widths and of heights per eligibility set, and the number $G$ of groups is $O(\log(2n))$.
Within a group, lengths and thicknesses in every stack, costs in every bin, and profits differ by factors less than $1+\delta$, $(1+\delta)^2$ and $1+\delta$, respectively.
If $G=0$, the current assignment already suffices. Otherwise put $D\coloneqq\max\{1,d\}$ and $\mu\coloneqq\delta P/(DG)$.
A group is \emph{high} if $\rho_g>\mu$ and \emph{low} otherwise.

\emph{High groups.}
The reference contains fewer than $P/\mu=DG/\delta$ items of high groups.
Put $K_{\mathrm h}=\min\{n,\ceil{DG/\delta}\}$ and take an $(n,K_{\mathrm h})$-family of perfect hash functions (\cref{thm:hash}), using the identity if $K_{\mathrm h}=n$.
Guess a function injective on the reference items of high groups, and assign each of its classes of high-group items to $J_{\hor}$ or $J_{\ver}$.
Among the $n^{O(1)}2^{K_{\mathrm h}}=n^{O(1)}$ guesses, one assigns every high-group item used in a stack to its correct orientation.

\emph{Low groups: how many items are needed.}
Let $g$ be a low group with $n_g$ items, of which the reference uses $m_g$ (in stacks or bins).
Guess $\beta_g\coloneqq\ceil{G\rho_gm_g/(\delta P)}$ and put $U_g\coloneqq\min\{n_g,\ceil{\beta_g\,\delta P/(G\rho_g)}\}$.
Since $\sum_g\rho_gm_g\le P$, we have $\sum_g\beta_g\le G/\delta+G$, so there are $2^{O(G)}=n^{O(1)}$ guesses for all groups together.
Moreover, $U_g\ge m_g$ and
\begin{equation}\label{eq:Ug}
  \begin{aligned}
  \sum_{g\text{ low}}\rho_gU_g
    &\le\sum_{g\text{ low}}\Bigl(\rho_gm_g+\frac{\delta P}{G}+\rho_g\Bigr)\le(1+2\delta)P,\\
  D\sum_{g\text{ low}}\rho_g&\le DG\mu=\delta P .
  \end{aligned}
\end{equation}

\emph{Low groups: which items are offered.}
Fix a low group $g$ and write $U\coloneqq U_g$. If $U=0$, assign the group arbitrarily and skip it, since then $m_g=0$ for the correct guess.
Let $A$ be the union of the $U$ items of smallest width and the $U$ items of smallest height of the group (ties broken by index); so $U\le\abs{A}\le2U$.
We first move the reference into $A$: as long as it uses an item of the group outside $A$ in a horizontal stack, replace it by an unused item among the $U$ items of smallest width; such an item exists because at most $m_g\le U$ items are in use and one of them is outside $A$.
The new item is not wider.
Proceed in the same way for vertical stacks with the $U$ items of smallest height, and for bins with any unused item of $A$.
(The solution obtained in this way need not be feasible; it only serves as a guide.)
Now sort $A$ by width and, independently, by height, and cut each of the two sorted sequences into consecutive intervals of $\ceil{\delta U}$ items (the last one may be shorter).
A \emph{cell} is the set of items that lie in a given interval of the first and a given interval of the second sequence; there are at most $(2/\delta+1)^2\eqqcolon C$ cells.
For every cell, guess the number of its items that the guide uses in horizontal stacks and the number that it uses in vertical stacks, both rounded down to a multiple of $r\coloneqq\max\{1,\floor{\delta U/C}\}$.
Guess counts between zero and $U$, rejecting guesses whose two counts sum to more than the cell size.
Since $U/r\le 2C/\delta$, there are $O(1)$ guesses per cell and group, and $n^{O(1)}$ guesses in total.
In each cell take the guessed numbers of \emph{horizontal} and \emph{vertical representatives}, in this order by index, and assign them to the corresponding pools. Distribute all remaining items arbitrarily.

\emph{Low groups: the new solution.}
For every threshold $z$, the number of horizontal representatives of width at most $z$ is at least the number of items of the group of width at most $z$ that the reference uses in horizontal stacks, minus $e\coloneqq2\ceil{\delta U}$.
Indeed, moving the reference into $A$ did not increase widths; the rounding loses fewer than $Cr\le\delta U$ items if $r\ge2$ and none if $r=1$; and all cells but those of one interval of the width order lie completely on one side of $z$.
Let $o_1,o_2,\dots$ be the positions that the reference fills with items of the group in horizontal stacks, in order of non-decreasing width of the item at the position.
Leave the first $e$ positions empty, or all positions if there are fewer.
For every remaining position $o_{e+q}$ use the horizontal representative of $q$-th smallest width.
Applying the counting bound at the width of $o_{e+q}$ shows that this representative exists and fits its width.
Vertical stacks are treated in the same way with heights.
The positions of the group in bins are filled with pairwise different items of $A$ that are not used in stacks; there are enough of them because $\abs{A}\ge U\ge m_g$ and no more items of $A$ are used in stacks than the reference uses items of the group in stacks.
Every such item costs at most $(1+\delta)^2$ times the item it replaces.

It remains to repair the thickness budgets.
All items of the group have thickness in $[\vartheta,(1+\delta)\vartheta)$ in horizontal stacks, for some $\vartheta>0$.
In every horizontal stack, consider the filled positions of the group in the order of the list, and empty the positions number $1,1+\sigma,1+2\sigma,\dots$ of this sequence, where $\sigma\coloneqq\floor{1/(2\delta)}$.
Among the first $q$ of these positions the new items have total thickness at most $(1+\delta)(q-\ceil{q/\sigma})\vartheta\le q\vartheta$, since $1/\sigma\ge2\delta$. This is at most the total thickness of the old items at these positions.
Doing this for all groups and both orientations, we obtain lists in which every prefix is at most as thick as the corresponding prefix of the reference and every item is at most as long as the item of the reference at its position.
With the interleavings of the reference (restricted to the filled positions), \eqref{eq:budget} and \eqref{eq:length} hold.

\emph{Loss.}
In a low group, at most $2e+\sum_s(q_s/\sigma+1)\le4\delta U_g+4+2.5\,\delta m_g+d$ positions are emptied, where $q_s$ is the number of filled positions in stack $s$ and we used $\sigma\ge1/(2.5\,\delta)$.
Every position had profit less than $(1+\delta)\rho_g$.
By~\eqref{eq:Ug}, the emptied positions have total profit at most $1.1\,(4.8+5+2.5)\,\delta P\le13.6\,\delta P$.
Every replacement keeps at least a $1/(1+\delta)$ fraction of the profit at its position, which costs at most $\delta P$ in total.
With the loss $\delta P$ from the items of small profit, the new solution has profit at least $P_0-15.6\,\delta P\ge(1-18\delta)P_0$.
The items of high groups and the items that are not ambiguous keep their positions, so the new solution respects the pool partition.
\end{proof}

\subsection{Blocks and Rainbow Selection}\label{sec:blocks}

\subparagraph*{Blocks.}
Consider a set $Q$ of items with thicknesses.
The \emph{class} of an item is the integer $e$ with $n^{6e}\le\thi<n^{6(e+1)}$.
For an integer $b_0\ge2$ and a residue $\varrho\in\{0,\dots,b_0-1\}$, we \emph{discard} the items whose class is congruent to $\varrho$ modulo $b_0$.
Two remaining items belong to the same \emph{block} if no class strictly between their classes is discarded, counting even unoccupied classes in this test.
Number the nonempty blocks in order of increasing thickness.
There are at most $n$ of them. Comparing with powers of $n^6$ determines the class indices and thus the blocks in polynomial time, since the absolute indices are bounded by the binary input length.
Within a block, thicknesses differ by a factor less than $n^{6(b_0-1)}$, and every item of a block is more than $n^6$ times thicker than every item of a lower block.
A packet made of items of one block is assigned to this block; since it has at most $n$ items,
\begin{equation}\label{eq:sep}
  \text{every packet of a block is more than } n^5 \text{ times thicker than every packet of a lower block.}
\end{equation}
For every set $R\subseteq Q$ there is a residue for which the discarded items of $R$ have profit at most $p(R)/b_0$.

\begin{lemma}[Rainbow selection]\label{lem:rainbow}
Let $o_1,\dots,o_r$ be a sequence of objects, each with a size and a profit.
\begin{enumerate}
  \item\label{rb:first} There is a set of \emph{marked} objects of profit at most $1/k$ of the total such that, for every threshold $z$ for which at least $k$ objects have size more than $z$, one of the first $k$ such objects of the sequence is marked.
  \item\label{rb:top} There is a set of marked objects of profit at most $1/k$ of the total such that, for every $q\ge k$, one of the $k$ largest objects among $o_1,\dots,o_q$ (ties broken by index) is marked.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{rb:first}, insert the objects one by one in order of non-increasing size (ties broken by index) and color them with $k$ colors such that, at every time, the first $k$ inserted objects in the order of the sequence have pairwise different colors.
This is possible: if a new object is among the first $k$ inserted objects of the sequence, it either increases their number, and gets an unused color, or it displaces one object from this set, and gets the color of the displaced object; otherwise it gets any color.
Colors are never changed.
For every threshold $z$, the objects of size more than $z$ are precisely the inserted objects at some time. When there are at least $k$ of them, every color occurs among the first $k$.
We mark the color class of smallest profit.
For~\ref{rb:top}, insert the objects in the order of the sequence and maintain pairwise different colors on the $k$ largest inserted objects, in the same way.
\end{proof}

\subsection{Few Runs}\label{sec:runs}

The next lemma is the heart of the algorithm.
It is used once with the vertical stacks as \emph{moving} stacks and, inside the transitions of the outer dynamic program, with the horizontal stacks as moving stacks.
A \emph{run} of a set $Z$ of elements in a sequence is a maximal set of consecutive elements of the sequence that belong to $Z$.

\subparagraph*{Setting.}
Let a charged solution feasible on the stacks be given, and let one side of the bipartition be the \emph{moving} side.
Partition the sequence on each moving stack into consecutive \emph{lists} and individual \emph{fixed steps}.
Each list consists of tight real steps carrying packets followed by one ghost, the \emph{padding} of the list.
We consider only the packets in these lists when counting packets or their profit.
There are at most $n$ such packets, with block numbers satisfying~\eqref{eq:sep}.
For every non-moving stack $v$, partition its local word into consecutive \emph{parts}, making every fixed step and every padding of its neighbors a singleton part.
Thus the packets in a part come from at most one list per moving neighbor.
For a threshold $\beta$, a packet is \emph{small} if its block is at most $\beta$ and \emph{big} otherwise.

\begin{lemma}[Few runs]\label{lem:runs}
In this setting one can delete packets of profit at most $3/k$ of their total profit and increase the padding charges to preserve the coordinates at both ends of each list.
One may transfer surviving packets to earlier packet positions of their own list, using the same transfers in every incident word, and then reorder packets within each part of each local word.
Parts are inherited from positions, so a transfer places the packet in the part of its destination.
The operations can be chosen to preserve feasibility on the stacks, leave all fixed and non-moving steps in their positions with unchanged charges, and ensure the following for every threshold $\beta$.
\begin{enumerate}
  \item\label{fr:list} in every list containing a small packet, fewer than $k$ big packets precede the last small packet;
  \item\label{fr:word} in every part of every local word, the small packets form at most $5k$ runs in the sequence of the packets of the part.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: transfers inside the lists.}
In every list, mark packets according to \cref{lem:rainbow}\,(\ref{rb:first}), with the block number as size, and delete the marked packets.
Transfer each surviving packet $B$ to the first earlier marked position of a higher block in its list, if one exists.
Apply the same substitution at that position on all incidences of the stack, ordering packets transferred together by non-decreasing block number with a common tie-breaking order.
Retain empty positions for bookkeeping and increase the padding charge so that the coordinate after the list is unchanged.

These operations preserve feasibility on the stacks.
By~\eqref{eq:sep}, the at most $n$ packets transferred to the position of a marked packet $B^\ast$ have total thickness less than $\thi_{B^\ast}$, and they are transferred from later positions of the list.
Hence, at every position of a local word, the coordinate of the moving stack did not increase, so all steps of other stacks still pass their length tests.
A transferred packet moves earlier on every incident edge, so the coordinates that it sees do not increase.
In particular a fixed real step still sees the same non-moving steps.

To see property~\ref{fr:list}, suppose the original list contains at least $k$ big packets.
Let $B^\ast$ be the first marked big packet. Fewer than $k$ big packets precede it.
Every small surviving packet after $B^\ast$ was transferred to the position of $B^\ast$ or of an earlier marked packet.
A big packet is only transferred to positions of big marked packets, hence not before the position of $B^\ast$, and at this position it comes after the small packets.
So the big packets before the last small packet are among those that precede $B^\ast$.
If the list contains fewer than $k$ big packets, there is nothing to show.
Property~\ref{fr:list} is preserved when further packets are deleted.

\emph{Step 2: reordering the parts.}
Expand any groups transferred together into individual positions and number the remaining positions afresh inside their inherited parts. In the rest of Step~2, deleted packets are those removed in this step alone.
In every part of every local word, mark packets according to \cref{lem:rainbow}\,(\ref{rb:first}), applied to the sequence of the packets of the part, again with the block number as size.
Delete all marked packets (of all parts and all local words), increasing the paddings as before.
Every packet lies in the local words of at most two non-moving stacks, so Steps~1 and~2 delete profit at most $3/k$ of the total.
Now fix a part of the local word of a non-moving stack $v$ and identify the positions of the part with the numbers $1,2,\dots$; the deleted packets keep their positions as empty places.
For a surviving packet $B$ at position $\pi(B)$, let its \emph{desired time} $t(B)$ be the position of the first deleted packet of a higher block that precedes $B$ in the part, and $t(B)\coloneqq\pi(B)$ if there is none.
Let its \emph{corrected time} $t'(B)$ be the maximum of $t(B')$ over $B'=B$ and all surviving packets $B'$ of the part that precede $B$ in the list of its stack.
Move each packet $B$ to position $t'(B)\le\pi(B)$ within the part.
Order packets at the same position first by stack and then by their old order.
Leave the non-moving steps in their original positions.
Since $t'$ is non-decreasing along the list of each stack, this preserves the lists and changes only the interleavings at $v$ within the part.

In this local change each moved packet reads a weakly smaller coordinate of $v$.
Applying the operation at its other neighbor, if present, has the same effect there.
Let $j$ be a step of $v$ at position $\pi(j)$ of the part.
The packets that precede $j$ now but not before satisfy $t(B)\le t'(B)<\pi(j)<\pi(B)$, so $t(B)$ is the position of a deleted packet of a higher block before $j$.
By~\eqref{eq:sep}, the at most $n$ packets with the same such desired time have total thickness less than the deleted packet at that time.
Its deletion saves that entire charge at $j$, because its padding lies after the part.
Summing over the distinct desired times bounds the extra charge by the savings across the neighbors of $v$.
Their sum is exactly what enters the length test of $j$, so feasibility on the stacks is preserved.

Property~\ref{fr:word}.
Fix $\beta$.
If no big packet of the part was deleted, the part contains fewer than $k$ big packets by the choice of the marks, and the small packets form at most $k$ runs.
Otherwise let $\pi^\ast$ be the position of the first deleted big packet of the part.
Fewer than $k$ big packets have a position before $\pi^\ast$.
A big packet after $\pi^\ast$ has desired time at least $\pi^\ast$, because only big packets have a higher block.
A small packet has desired time at most $\pi^\ast$.
We count the runs of small packets in the new order of the packets of the part.
\begin{itemize}
  \item At positions before $\pi^\ast$ there are fewer than $k$ big packets, hence at most $k$ runs.
  \item At position $\pi^\ast$, the packets of each of the two stacks are consecutive and in the order of their list. By property~\ref{fr:list}, the small packets among them form at most $k$ runs per stack.
  \item Consider a run that starts at a position after $\pi^\ast$ with a small packet $B$. Since $t(B)\le\pi^\ast<t'(B)$, some big packet $B_0$ precedes $B$ in the list of its stack and satisfies $t(B_0)=t'(B_0)=t'(B)$. In the new order, $B_0$ precedes $B$, and all packets between them belong to the same stack and are moved to the same position. Hence the packet immediately before $B$ in the new order is a packet of the stack of $B$ that precedes $B$ in the list, and it is big because the run starts at $B$. By property~\ref{fr:list}, each of the two stacks has fewer than $k$ big packets that precede a small packet, so there are fewer than $2k$ such runs.
\end{itemize}
In total there are at most $5k$ runs.
\end{proof}

\subsection{Rounding the Coordinates}\label{sec:rounding}

\begin{lemma}[Prefix rounding]\label{lem:rounding}
Consider a consecutive list of at most $n$ tight packets in a charged solution feasible on the stacks.
A packet can also be a single item. The list may have a trailing padding, and no block assumption is needed.
One can replace packets of profit at most $1/k$ of the profit of the list by ghosts and adjust charges without changing the order.
Write $Q_0$ for the starting coordinate, $\thi_q$ for the original thickness of packet $q$ and $\gamma_q,Q_q$ for the new charge and absolute end coordinate at its position.
The following properties hold for every packet position $q$.
\begin{enumerate}
  \item\label{pr:charge} $\gamma_q\ge\thi_q$ if packet $q$ is kept and $\gamma_q\ge\thi_q/2$ if it is replaced by a ghost; moreover $\gamma_q\le\thi_q+\mu_q/(8n)$, where $\mu_q$ is the $k$-th largest of $\thi_1,\dots,\thi_q$ (and $\mu_q\coloneqq0$ for $q<k$).
  \item\label{pr:prefix} $Q_q-Q_0\le\thi_1+\dots+\thi_q$.
  \item\label{pr:univ} $Q_q-Q_0$ belongs to the set $\calU_k(\Theta)$ of all numbers
  \[
    \sum_{a=1}^{k'}\frac{\vartheta_a}{f_a}+f\,\frac{\vartheta_0}{8n}\qquad\text{with } k'<k,\ \vartheta_0,\dots,\vartheta_{k'}\in\Theta\cup\{0\},\ f_a\in\{1,2\},\ f\in\{0,\dots,8n(n+1)\},
  \]
  where $\Theta$ is any set that contains the thicknesses of the packets of the list.
\end{enumerate}
Feasibility on the stacks is preserved. If a padding is present, one may increase its charge to restore the previous end coordinate. One may also omit the padding and start the next sublist at the rounded end coordinate.
\end{lemma}

Note that $\abs{\calU_k(\Theta)}\le(2\abs{\Theta}+2)^{k}\cdot 9n(n+1)$, which is polynomial if $\abs{\Theta}$ is.

\begin{proof}
Mark packets by \cref{lem:rainbow}\,(\ref{rb:top}) with the thickness as size, and replace the marked packets by ghosts.
Let $\alpha_q\coloneqq\thi_q/2$ if packet $q$ is marked and $\alpha_q\coloneqq\thi_q$ otherwise, and let $E_q$ be the sum of $\alpha_a$ over the $k-1$ largest packets among the first $q$ (over all of them if $q<k$).
Work with relative coordinates $D_0=0$ and, for $q\ge1$,
\[
  D_q\coloneqq E_q+\bigl\lceil D_{q-1}+\alpha_q-E_q\bigr\rceil_{\mu_q/(8n)},
  \qquad Q_q=Q_0+D_q .
\]
Here $\ceil{x}_\omega$ denotes the least multiple of $\omega$ at least $x$, and $\ceil{x}_0=x$.
Put $\gamma_q=D_q-D_{q-1}$.
By induction $D_{q-1}+\alpha_q\ge\sum_{a=1}^q\alpha_a\ge E_q$.
Thus $\alpha_q\le\gamma_q\le\alpha_q+\mu_q/(8n)$, proving~\ref{pr:charge}.
For $q<k$ there is no rounding, so $D_q=\sum_{a=1}^q\alpha_a=E_q$ and both remaining properties hold.
For $q\ge k$, monotonicity of $\mu_q$ and $q\le n$ give
\[
 D_q\le\sum_{a=1}^q\alpha_a+\mu_q/8
 \le\sum_{a=1}^q\thi_a-\mu_q/2+\mu_q/8 .
\]
The second inequality uses the marked packet among the $k$ largest, whose thickness is at least $\mu_q$. This proves~\ref{pr:prefix}.
For~\ref{pr:univ}, $E_q$ is a sum of $k-1$ terms $\vartheta/f$ of the required form.
All other packets in the prefix have thickness at most $\mu_q$, so $D_q-E_q$ is a nonnegative multiple of $\mu_q/(8n)$ bounded by $(q-k+1)\mu_q+\mu_q/8\le(n+1)\mu_q$.
Finally, by~\ref{pr:prefix}, every neighbor sees at most the previous charge of the list, both at intermediate positions and after the list, with either convention for its padding.
The length tests of the surviving packets are unchanged.
\end{proof}

Suppose that a list satisfies property~\ref{fr:list} of \cref{lem:runs}, and that \cref{lem:rounding} is applied to it with the same $k$.
Fix a threshold $\beta$ with at least one small packet before rounding, and let $D_\beta$ be the largest thickness of such a packet, including those subsequently replaced by ghosts.
At a step $q$ that carries (or carried) a small packet, fewer than $k$ big packets precede, so $\mu_q\le D_\beta$ and
\begin{equation}\label{eq:smallstep}
  \gamma_q\le 2D_\beta\ \text{ for small packets},\qquad \gamma_q\ge\tfrac12\thi_q>\tfrac12n^5D_\beta\ \text{ for big packets},
\end{equation}
where the second inequality uses~\eqref{eq:sep}.
These bounds apply also to replacement ghosts, which inherit their packet's block. Paddings are excluded.

\subsection{Skeletons and Fillings}\label{sec:skeleton}

Until \cref{sec:repair} assume that every stack has a neighbor. We handle isolated stacks in the exact-capacity algorithm.
For an edge $\{s,u\}$ between a horizontal stack $s$ and a vertical stack $u$, use the coordinate of $s$ as abscissa and that of $u$ as ordinate.
The interleaving defines a monotone \emph{path} from $(0,0)$, moving right at each step of $s$ and up at each step of $u$, by the charge of that step.
The length test of a step of $s$ reads the second coordinate at its start on each incident edge.
We pad lists to their final coordinates $T_s$ by trailing ghosts. A \emph{visit} to a point always means a visit at a step boundary, including the two ends of the path.
We erase zero-charge ghosts before reading off paths or summaries. They may serve as temporary position markers during rearrangements.

\begin{definition}[Skeleton, filling]\label{def:skeleton}
A \emph{skeleton} assigns to every edge $e=\{s,u\}$ a sequence of points $(0,0)=z^e_0\le z^e_1\le\dots\le z^e_{m_e}=(T_s,T_u)$ (coordinate-wise), and to every pair of consecutive points, called a \emph{segment}, a \emph{label}.
Consecutive points must be distinct. The \emph{size} is the largest $m_e$, or zero for an edgeless graph.
The \emph{scalars} of a stack $s$ are all its coordinates at the points of all incident edges.
For a set $\Lambda$ of labels and an edge $e$ at $s$, let $F^e_s(\Lambda)$ be the union of the half-open projections $(y,y']$ on $s$ of the segments of $e$ with labels in $\Lambda$.
We require this set to be independent of the incident edge for every $\Lambda$, and denote it by $F_s(\Lambda)$.
The scalars of $s$ cut $F_s(\Lambda)$ into \emph{elementary intervals}.

A \emph{filling} of the segments with labels in $\Lambda$ consists of
\begin{itemize}
  \item for every stack $s$ and every elementary interval $(y,y']$ of $F_s(\Lambda)$, a sequence of steps (real or ghost, with charges as in \cref{def:charged}) whose charges sum to $y'-y$;
  \item for every segment from $(y_s,y_u)$ to $(y'_s,y'_u)$ with label in $\Lambda$ of an edge $\{s,u\}$, an interleaving of the steps of $s$ in $(y_s,y_s']$ and the steps of $u$ in $(y_u,y_u']$; and
  \item sets $J_b$ of items for the bins,
\end{itemize}
with eligible assignments and no item used twice.
A step belongs to its designated elementary interval, even if it is a ghost of charge zero. Thus every step of $s$ belongs to exactly one selected segment of each incident edge.
The interleaving of that segment, started at its first point, defines the coordinate $x_{u,j}$ seen by step $j$.
A filling is \emph{feasible} if every real step passes~\eqref{eq:length}. Its profit counts each assigned item once, including bin items. We keep track of the bin loads separately.
\end{definition}

A charged solution feasible on the stacks \emph{follows} a skeleton if its path on every edge visits all the prescribed points in their order.
Every scalar then occurs between whole steps of its stack, so the solution induces a feasible filling of all segments. Conversely, concatenating a feasible filling of all segments gives a charged solution feasible on the stacks.

\begin{observation}[Gluing]\label{obs:glue}
Let $\Lambda_1,\Lambda_2$ be disjoint sets of labels of a skeleton.
The union of a feasible filling of the segments with labels in $\Lambda_1$ and a feasible filling of the segments with labels in $\Lambda_2$ that use disjoint sets of items is a feasible filling of the segments with labels in $\Lambda_1\cup\Lambda_2$.
\end{observation}

Indeed, the length test of a step only involves the interleavings of the segments that contain the step, and the points at which these segments start.
The observation holds on cycles as well; note that the interleavings of the edges need not come from a common linear order of all steps.

\begin{definition}[Stages and summaries]\label{def:summary}
A \emph{staged solution} is a charged solution feasible on the stacks together with a map assigning every step a \emph{stage} in $\{1,\dots,Z+1\}$.
For a \emph{cut} $c\in\{0,\dots,Z+1\}$, a step is \emph{done} if its stage is at most $c$ and \emph{pending} otherwise.
The \emph{summary} at the cut $c$ is the skeleton whose points are, on every edge, the points of the path between the runs of done and of pending steps of the interleaving, with the labels ``done'' and ``pending''.
\end{definition}

Both incident edges of a stack project onto the same done and pending intervals, since its list is common to both. Thus a summary is a skeleton.
At cut $0$ every edge has one pending segment, and at cut $Z+1$ it has one done segment.

\subparagraph*{Transitions between summaries.}
The \emph{transition skeleton} at stage $c$ partitions each edge word into maximal runs of three labels, according as the stage is less than $c$ (old), equal to $c$ (new), or greater than $c$ (future).
The stage-$c$ steps form a feasible filling of the new segments.
To test two guessed summaries we use the following rule.
Enumerate skeletons with these three labels and distinct consecutive labels on each edge. Keep a skeleton if its two projections are exactly the given summaries, where the projections are
\[
\begin{array}{c|ccc}
 & \text{old} & \text{new} & \text{future}\\ \hline
 \text{source} &\text{done}&\text{pending}&\text{pending}\\
 \text{target} &\text{done}&\text{done}&\text{pending}.
\end{array}
\]
In each projection \emph{merge consecutive segments with the same label}, deleting the intervening points.
Every boundary survives in at least one projection. Thus the transition skeleton is the common refinement, of size at most the sum of the two summary sizes.
For a transition inside prescribed segments of a fixed skeleton, apply this rule separately in each such segment, preserving all prescribed endpoints and leaving all other segments untouched.

An arbitrary feasible filling of the source done segments is also a filling of the old segments of the refinement.
Indeed, each added point subdivides a source pending segment.
If its projection on a stack has zero length, its scalar was already present.
Otherwise a new scalar is interior to pending mass on that stack and hence cannot split an old step, even on the opposite incidence.
Given a disjoint feasible filling of the new segments we may now apply \cref{obs:glue}.
Concatenating the corresponding lists and interleavings at the boundaries removed in the target projection preserves all coordinates read by the steps.
This proves the substitution property used by both programs.
We next bound the summaries and specify which items may be offered at each transition.

\subsection{The Outer Witness}\label{sec:outer}

Fix a pool partition $J=J_{\hor}\dotcup J_{\ver}$ (\cref{def:pools}), an integer $b_0\ge2$ and $\delta\in(0,1/10]$ with $1/\delta\in\Z$.
The thickness of an item of $J_{\ver}$ is its width, and the thickness of an item of $J_{\hor}$ is its height, also if the item is assigned to a bin.
The outer dynamic program inserts the items of $J_{\ver}$ block by block, in order of increasing width.
For a residue $\varrho$, number the blocks of $J_{\ver}$ from $1$ to $Z$.
Use \cref{lem:packets} with $C_0=6(b_0-1)$, the vertical stacks as lists and accuracy $\delta$.
Let $\Theta_{\ver}$ contain exactly the thicknesses of packets in the enumerated descriptions, over all blocks and residues. This set has polynomial size.
Let $\Theta_{\hor}$ be the set of the heights of the items of $J_{\hor}$.
For a vertical stack $u$ let $\calU_u\coloneqq\{0,T_u\}\cup\{y\in\calU_k(\Theta_{\ver}):y\le T_u\}$, and for a horizontal stack $s$ let $\calU_s\coloneqq\{0,T_s\}\cup\{y\in\calU_k(\Theta_{\hor}):y\le T_s\}$, with $\calU_k$ as in \cref{lem:rounding}.
Finally let
\[
  \mathcal{A}\coloneqq\bigl\{L_s-y-y':\ s\in S_{\hor},\ y\in\calU_u,\ y'\in\calU_{u'}\bigr\}\cup\{0\},
\]
where $u,u'$ are the neighbors of $s$, taking $y'=0$ in the one-neighbor case.
For a solution $Y$ respecting the partition, write $p_{\ver}(Y),p_{\hor}(Y)$ for the profits in the two pools, counting items in bins as well.
Write $\Lambda^{\ver}_j(Y),\Lambda^{\hor}_j(Y)$ for their contributions to the load of bin $j$.
For both witnesses put
\[
  \xi=\frac1{b_0}+7(b+1)\delta,\qquad r=1-\xi-\frac4k .
\]
We choose the parameters so that $r>0$.

\begin{lemma}[Outer witness]\label{lem:outer}
There are constants $R_1,R_2$, depending only on $k$ and $d$, such that the following holds.
Let $Y$ be a solution feasible on the stacks respecting the pool partition.
There exist a residue $\varrho$, descriptions $\mathcal D_c$ from \cref{lem:packets} for the blocks $c\in[Z]$, nested sets $\emptyset=W_0\subseteq W_1\subseteq\dots\subseteq W_Z\subseteq W_{Z+1}=(0,\infty)$ and a staged solution $X$ respecting the partition with the following properties.
\begin{enumerate}
  \item\label{ow:profit} We have $p_{\ver}(X)\ge r\,p_{\ver}(Y)$ and $p_{\hor}(X)\ge(1-1/k)p_{\hor}(Y)$.
  For every bin $j$, $\Lambda^{\ver}_j(X)\le(1+7\delta)\Lambda^{\ver}_j(Y)$ and its horizontal assignments are unchanged.
  \item\label{ow:ver} The real vertical steps carry packets chosen from the descriptions, at most one option per color, on the stack of that color.
  The surviving packet positions of block $c$ come from distinct colors of $\mathcal D_c$. Each such position, including a ghost replacing a packet, has stage $c$. Each vertical stack may also have one padding at stage $Z+1$, and has no other steps. The vertical items in bin $j$ form the union of the sets $Q_j$ of these descriptions.
  \item\label{ow:hor} The real steps of the horizontal stacks carry items of $J_{\hor}$. A step that carries an item of width $w$ has the stage $\min\{c:w\in W_c\}$.
  \item\label{ow:W} For $c\in[Z]$, the set $W_c$ is a union of at most $R_1$ intervals $(\alpha,\alpha']$ with $\alpha,\alpha'\in\mathcal{A}$.
  \item\label{ow:sum} All coordinates of a stack $s$ belong to $\calU_s$, and every summary has size at most $R_2$.
\end{enumerate}
\end{lemma}

In view of property~\ref{ow:hor}, we define the stage of \emph{every} item of $J_{\hor}$ of width $w$ as $\min\{c:w\in W_c\}$, whether or not $X$ uses it, and whether it uses it in a stack or in a bin.
Thus each horizontal item is offered in precisely one outer transition even if it is eligible at several stacks and bins.
\Cref{fig:activation} illustrates the sets $W_c$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.55,font=\small]
  \draw[->] (0,0)--(15.5,0) node[right] {width};
  \foreach \x/\lab in {15/{$A_0=L_s$},13.6/{},13.1/{},9.1/{},8.7/{},8.2/{},3.4/{},0.6/{}} {\draw (\x,0.15)--(\x,-0.15);}
  \node[above] at (15,0.2) {$A_0=L_s$};
  \fill[green!35] (13.1,-0.5) rectangle (15,-0.15);
  \fill[red!25] (9.1,-0.5) rectangle (13.1,-0.15);
  \fill[green!35] (8.2,-0.5) rectangle (9.1,-0.15);
  \fill[red!25] (3.4,-0.5) rectangle (8.2,-0.15);
  \fill[red!25] (0.6,-0.5) rectangle (3.4,-0.15);
  \node at (14.05,-0.95) {\scriptsize small};
  \node at (11.1,-0.95) {\scriptsize big step};
  \node at (8.65,-0.95) {\scriptsize small};
  \node at (5.8,-0.95) {\scriptsize big step};
  \node at (2.0,-0.95) {\scriptsize big step};
  \node[left] at (0,-0.35) {stack $s$};
  \draw[->] (0,-2.6)--(15.5,-2.6);
  \fill[red!25] (10.4,-3.1) rectangle (14,-2.75);
  \fill[green!35] (9.6,-3.1) rectangle (10.4,-2.75);
  \fill[red!25] (4.2,-3.1) rectangle (9.6,-2.75);
  \fill[green!35] (3.9,-3.1) rectangle (4.2,-2.75);
  \fill[red!25] (0.3,-3.1) rectangle (3.9,-2.75);
  \foreach \x in {14,10.4,9.6,4.2,3.9,0.3} {\draw (\x,-2.45)--(\x,-2.75);}
  \node[above] at (14,-2.5) {$L_{s'}$};
  \node[left] at (0,-2.95) {stack $s'$};
  \draw[->] (0,-4.6)--(15.5,-4.6);
  \draw[line width=2.2pt,green!50!black] (13.1,-4.6)--(15,-4.6);
  \draw[line width=2.2pt,green!50!black] (8.2,-4.6)--(9.1,-4.6);
  \draw[line width=2.2pt,green!50!black] (9.6,-4.6)--(10.4,-4.6);
  \draw[line width=2.2pt,green!50!black] (3.9,-4.6)--(4.2,-4.6);
  \node[left] at (0,-4.6) {$W_c$};
\end{tikzpicture}
\caption{Width intervals at two horizontal stacks, drawn schematically without paddings. A horizontal item of width $w$ lies in the batch just before the vertical step whose interval contains $w$, or in the last gap if it still fits there. The small vertical steps at cut $c$ contribute the green intervals. Their union over all stacks is $W_c$. Each component meets at most two big-step intervals (red) of each stack.}
\label{fig:activation}
\end{figure}

\begin{proof}
We modify the given solution in six steps.

\emph{Step 1 (blocks and packets).}
Choose a residue $\varrho$ for which the discarded items used by $Y$ have profit at most $p_{\ver}(Y)/b_0$, and remove them.
Apply \cref{lem:packets} separately to the remaining vertical blocks with the assignments of $Y$ as references.
Simultaneously replace the vertical items of each block in the bins by its sets $Q_j$, and the list of each vertical stack by all the packets chosen for it.
The tail inequalities in property~\ref{pk:dom} add over blocks. By \cref{lem:exchange} the new lists admit interleavings feasible on the stacks. All assignments are disjoint by the definition of a description and the separation of pools and blocks.

\emph{Step 2 (few runs).}
Append a padding to each vertical list to reach $T_u$, placing it last on every incident edge.
For each horizontal stack choose a local word with the paddings of its neighbors at the end.
Make these paddings singleton parts and take all preceding positions as one part if nonempty.
Apply \cref{lem:runs} with the vertical stacks moving.

\emph{Step 3 (vertical coordinates).}
Apply \cref{lem:rounding} with $\Theta=\Theta_{\ver}$ and $Q_0=0$ to each vertical list, adjusting its padding to reach $T_u$.
All vertical coordinates now lie in $\calU_u$, and replacement ghosts keep their packets' blocks.
Omit any zero padding.

\emph{Step 4 (as late as possible).}
For each horizontal stack $s$, append a padding reaching $T_s$ \emph{after all neighbor steps} in its local word, even if this needs only a zero marker.
Apply \cref{lem:alap} with $\Sigma$ the entire horizontal list including this marker and $Y$ in that lemma the set of horizontal items of the list.
Let $e_1,\dots,e_m$ be the neighbor steps and $A_0,\dots,A_m$ the availabilities in~\eqref{eq:avail}.
Each item fits at the first gap of the replacement window, and the window extends through gap $m$.
Thus an item of width $w$ is placed in the last gap $q$ with $A_q\ge w$.
For $q\in[m]$, the \emph{batch} immediately preceding $e_q$ comprises exactly the items with widths in $(A_q,A_{q-1}]$. The last gap contains precisely the items with $w\le A_m$.
Each $A_q$ belongs to $\mathcal A$ by Step~3.

\emph{Step 5 (horizontal coordinates).}
Apply \cref{lem:rounding} to each horizontal stack with $\Theta=\Theta_{\hor}$ and $Q_0=0$, treating every item as a packet and restoring $T_s$ via its padding.
Omit zero paddings. A replacement ghost keeps the width of the item as a label. The order of the remaining positions is unchanged.

\emph{Step 6 (stages).}
A vertical packet position of block $c$ gets stage $c$, including when occupied by a replacement ghost. All paddings on either side get stage $Z+1$.
For $c\in[Z]$ let
\[
  W_c\coloneqq\bigcup_{s\in S_{\hor}}\ \bigcup_{q:\ e_q\text{ has stage at most }c}(A_q,A_{q-1}]\cap(0,\infty),
\]
where $e_q$ and $A_q$ refer to the local word of $s$.
A horizontal step with width (label) $w$ gets the stage $\min\{c:w\in W_c\}$.

For~\ref{ow:profit}, Step~1 preserves at least $(1-\xi)p_{\ver}(Y)$ and gives the asserted vertical bin bound by summing~\ref{pk:load} over blocks.
Steps~2 and~3 lose at most a $4/k$ fraction of the vertical profit after Step~1, and $(1-4/k)(1-\xi)\ge r$.
On the horizontal side only Step~5 loses profit, at most $p_{\hor}(Y)/k$. Properties~\ref{ow:ver} and~\ref{ow:hor} hold by construction.

\emph{Property~\ref{ow:W}.}
Fix $c\in[Z]$. Call vertical packet positions of block at most $c$ small and the other packet positions big, including replacement ghosts but excluding paddings.
Put $R_1=5kd$. If no small position exists, $W_c$ is empty and no step is done.
Otherwise let $D$ be the largest thickness of a packet at a small position before Step~3.
The small positions form at most $5k$ runs in the sequence of vertical steps of each horizontal local word, by \cref{lem:runs}\,(\ref{fr:word}).
Rounding and moving horizontal steps do not change this order.
The intervals of each run are consecutive, with total length at most $2nD$ by~\eqref{eq:smallstep}.
Intersecting with $(0,\infty)$ preserves membership of the endpoints in $\mathcal A$ since $0\in\mathcal A$.
Thus $W_c$ is a union of at most $R_1$ intervals of length at most $2nD$ each.

\emph{Property~\ref{ow:sum}.}
The coordinates are in the sets $\calU_s$ by Steps~3 and~5.
For a nonempty collection of small positions at cut $c\in[Z]$, fix a horizontal stack $s$ and consider its local word.
If $e_q$ is small, then its whole batch is done, since $(A_q,A_{q-1}]\cap(0,\infty)\subseteq W_c$.
For a big position $e_q$, the full interval has length $A_{q-1}-A_q>n^5D/2$ by~\eqref{eq:smallstep}.
This exceeds the total length $2nDR_1$ bounding $W_c$, since we may assume $n^4>4R_1$.
A component of $W_c$ meeting three big intervals would contain the middle interval.
Hence at most $2R_1$ big positions have batches containing a done step.
Call those batches, the batches of at most two vertical paddings and the last gap \emph{exceptional}.
In each of them, non-increasing widths give at most $R_1$ done runs. A horizontal padding is last and pending.
All other batches of big steps consist of pending steps.
A run of small vertical steps forms one run of done steps together with the batches of its steps.
Altogether, the done steps form at most $5k+(2R_1+3)R_1$ runs in the local word of $s$.
The interleaving of an edge $\{s,u\}$ is obtained from the local word of $s$ by deleting the steps of the other neighbor, which does not increase the number of runs.
A word with $a$ done runs has at most $2a+1$ runs of either label combined.
Thus $R_2=2(5k+(2R_1+3)R_1)+1$ suffices, including the initial and final cuts.
\end{proof}

\subsection{The Inner Witness}\label{sec:inner}

Fix the staged solution $X$ of \cref{lem:outer} and a stage $c\in[Z+1]$.
Let $\Gamma$ be the transition skeleton of the stage $c$, and let $J^{(c)}_{\hor}$ be the set of the items of $J_{\hor}$ of stage $c$, that is, of width in $W_c\setminus W_{c-1}$.
The stage-$c$ steps of $X$ fill the new segments of $\Gamma$.
Include in this filling just the bin items in $J^{(c)}_{\hor}$.
The vertical bin items from $\mathcal D_c$ will enter separately in the outer transition, taking $\mathcal D_{Z+1}$ to be empty.
Each real vertical step uses a color of $\mathcal D_c$, so there are at most $\kappa_0\log(2n)$ such steps.
The horizontal items in this filling may have arbitrarily many height scales.
We now make the horizontal stacks move and insert the items of $J^{(c)}_{\hor}$ in blocks by increasing height.

A \emph{list} is an elementary interval of $F_s(\{\text{new}\})$ for a horizontal stack $s$; since a stack has at most $4R_2+2$ scalars, there are at most $R_{\mathrm{L}}\coloneqq(4R_2+2)d$ lists.
For a residue $\varrho'$, let the blocks of $J^{(c)}_{\hor}$ (with respect to the heights) be numbered $1,\dots,Z'$.
To prepare a single coordinate universe, enumerate the pairs $W\subseteq W'$ of activation sets allowed by \cref{lem:outer}\,(\ref{ow:W}), including $W=\emptyset$ and allowing $W'=(0,\infty)$.
For each pair consider the items of $J_{\hor}$ of width in $W'\setminus W$.
Enumerate their blocks for all residues and apply \cref{lem:packets} with $C_0=6(b_0-1)$, accuracy $\delta$ and every sequence of at most $R_{\mathrm L}$ list owners in $S_{\hor}$.
Each list inherits the eligibility of its owner.
Let $\Theta'_{\hor}$ be the set of all packet thicknesses obtained. There are polynomially many pairs and a bounded number of owner sequences, hence $\Theta'_{\hor}$ has polynomial size.
For each horizontal $s$ put
\[
 \calU'_s=\calU_s\cup
 \{y+y': y\in\calU_s,\ y'\in\calU_k(\Theta'_{\hor}),\ y+y'\le T_s\}.
\]

\begin{lemma}[Inner witness]\label{lem:inner}
There is a constant $R_3$, depending only on $k$ and $d$, such that the following holds for every stage $c$ of $X$.
There exist a residue $\varrho'$, descriptions $\mathcal{D}'_{c'}$ from \cref{lem:packets} for its horizontal blocks $c'\in[Z']$ with the lists defined above, and a feasible filling $X^{(c)}$ of the new segments of $\Gamma$ with inner stages in $\{1,\dots,Z'+1\}$ satisfying the following properties.
\begin{enumerate}
  \item\label{iw:profit} The profit of $X^{(c)}$ is at least the profit of the stage-$c$ vertical steps of $X$ plus $r$ times the profit of the items of $J^{(c)}_{\hor}$ used by $X$, including bin items. Each bin load is at most $(1+7\delta)$ times the load of those horizontal items in the same bin in $X$.
  \item\label{iw:ver} The vertical steps are those of stage $c$ of $X$, with the same charges.
  \item\label{iw:hor} The real horizontal steps carry packets chosen from the descriptions, at most one option per color and each packet in its specified list.
  The positions of block $c'$ come from distinct colors of $\mathcal D'_{c'}$. Every such position, including a replacement ghost, has inner stage $c'$. The only other horizontal steps are at most one padding per list at stage $Z'+1$.
  Bin $j$ contains the union of the $Q_j$ sets of the horizontal descriptions.
  \item\label{iw:sum} All coordinates of a horizontal stack $s$ belong to $\calU'_s$. At each inner cut $c'\in\{0,\dots,Z'+1\}$ the interleaving of each new segment has at most $R_3$ boundaries between done and pending runs.
\end{enumerate}
\end{lemma}

\begin{proof}
We start with the stage-$c$ filling described above, leaving all other assignments fixed.
During the construction use the full edge words of $X$. We show that the changes preserve the prescribed visits of $\Gamma$ and affect only its new segments.

\emph{Step 1 (tight lists).}
In each horizontal list, remove ghosts and make each real step tight.
At the original position of its last step insert a padding after any surviving step there, restoring the right endpoint of the list.
Retain even a zero padding as a marker. No charge read by a neighbor increases.
The list has no prescribed scalar in its interior, so on each incidence the replacement stays inside a single new segment.

\emph{Step 2 (blocks and packets).}
Choose the residue $\varrho'$ minimizing the discarded profit of the items of $J^{(c)}_{\hor}$ in the filling.
Remove those bin items and turn each discarded list item into a ghost of the same charge for the moment.
Apply \cref{lem:packets} to every remaining block using its assignments to the lists and bins as the reference.
Replace the horizontal bin contents by the resulting sets $Q_j$.
In each list apply \cref{lem:alap} to the entire subword from its first step through its padding, with the packets chosen for that list across all blocks.
The tail inequalities follow by summing~\ref{pk:dom} over blocks.
The final ghost restores the original endpoint even if no packet remains.
As in Step~1 the replacement preserves all visits of $\Gamma$.
All replacements use disjoint assignments from the current pool, as required for simultaneous exchange.

\emph{Step 3 (parts of a local word).}
For each vertical stack $u$ choose a local word grouping the steps of the two neighbors separately within each gap, including the first and last gaps.
For each incident edge and each prescribed vertex of $\Gamma$ on it, use the visit between steps inherited from the filling, placing even a zero end marker on the side of the visit belonging to its list.
Lift that visit to \emph{one} cut of the local word with that projection, for instance the earliest such cut.
The projection may stay at the same vertex while many steps of the other neighbor occur. We impose no additional cuts for these positions.

The union of the lifted cuts divides the word into at most $2(2R_2+1)+1$ subwords.
Each nonempty edge projection of a subword lies in a single segment of $\Gamma$.
If the subword contains a step of $u$, the projected segments agree on its label. Hence either the whole subword belongs to the stage-$c$ filling or none of it does.
Otherwise the subword lies in one gap of $u$. Its stage-$c$ steps are again consecutive, because each neighbor contributes a single block of steps with a common label.
In every subword take the stage-$c$ portion as one part, split off its horizontal paddings as singleton parts, and give every inactive step a singleton part.
There are at most $R'_3=8R_2+2R_{\mathrm L}+5$ parts containing a horizontal packet, since there are at most $R_{\mathrm L}$ paddings.

Apply \cref{lem:runs} with horizontal stacks moving, keeping horizontal steps outside the lists fixed.
The first transfer of that lemma may cross a cut lifted from the other edge of $u$.
However, its two positions lie in the same elementary list on the moving stack and hence in the same new segment on each of its own edges.
At every prescribed visit on these edges the list has either completed, including its adjusted padding, or has yet to start.
The second transfer stays in the same part and preserves the moving list orders.
The padding of each list again restores its endpoint.
Thus all prescribed visits survive, and fixed real steps read unchanged coordinates.
Each transfer uses an existing packet position, so no additional part acquires packets.

\emph{Step 4 (coordinates).}
Apply \cref{lem:rounding} to each list with $\Theta=\Theta'_{\hor}$ and $Q_0$ its left endpoint, which belongs to $\calU_s$ because it is a scalar of $\Gamma$.
Restore the right endpoint with the padding and erase zero paddings.
The coordinates inside the lists now belong to $\calU'_s$.

\emph{Step 5 (stages).}
A horizontal packet position of block $c'$ has inner stage $c'$, even if replaced by a ghost. Paddings have stage $Z'+1$.
Give each vertical step in the filling the stage of the next horizontal packet position in its part of the local word of $u$, or $Z'+1$ if none follows. This includes the vertical ghosts and assigns each step a single stage on both incident edges.

Step~2 retains at least a $1-\xi$ fraction of the original horizontal profit of the filling, and Steps~3 and~4 together retain at least a $1-4/k$ fraction of the result.
Together with~\ref{pk:load} and the unchanged vertical steps, this proves~\ref{iw:profit}--\ref{iw:hor}.
For~\ref{iw:sum}, at any nonterminal inner cut, the done horizontal packet positions form at most $5k$ runs among the packet positions of each part by \cref{lem:runs}\,(\ref{fr:word}).
Inserting vertical steps with the stage of the next packet position gives at most $5k+1$ done runs in that part.
In a part with no packet position all steps of the filling are pending.
Projecting to one edge and restricting to a single new segment cannot increase the number of done runs.
Each run contributes at most two boundaries, so $R_3=2(5k+1)R'_3$ suffices. At the terminal cut all steps are done.
\end{proof}

\subsection{The Two Dynamic Programs}\label{sec:dp}

We first state the subproblem that is solved at the innermost level.
Its proof is the subject of \cref{sec:cycles}.

\begin{definition}[Colored filling problem]\label{def:colored}
An instance consists of a stack graph without isolated stacks, its spans and budgets, a skeleton with labels \emph{free} and \emph{blocked}, a finite set $\calU_s$ of admissible coordinates for each stack $s$ containing its scalars, and a set of \emph{colors}.
Every color $\chi$ has a stack $s(\chi)$, a set $\mathrm{Int}(\chi)$ of elementary intervals of $F_{s(\chi)}(\{\text{free}\})$, and a set of options, each with positive length, thickness and profit.
A solution is a feasible filling of the free segments without bins, with all coordinates admissible. Each real step uses an option of a color $\chi$ on stack $s(\chi)$ in an interval of $\mathrm{Int}(\chi)$. Each color may be used at most once.
Options are specific to their colors. In the applications, different colors use disjoint sets of items.
\end{definition}

\begin{lemma}[Colored fillings]\label{lem:colored}
Fix constants $d,R,\kappa$ and $\delta\in(0,1)$. For the ambient size parameter $n\ge2$ put $M=\ceil{\kappa\log(2n)}$.
Consider an instance of the colored filling problem with at most $d$ stacks, a skeleton of size at most $R$ and at most $M$ colors.
There is an algorithm returning a feasible filling of profit at least $(1-\delta)$ times the maximum profit among feasible fillings with at most $M$ steps, or reporting that no such bounded filling exists.
Its running time is polynomial in $n$, the number of options, the sizes of the coordinate sets and the encoding length.
\end{lemma}

\subparagraph*{The relaxed problem.}
A solution is \emph{$\gamma$-relaxed feasible} if it is feasible on the stacks and the load of every bin $j$ is at most $(1+\gamma)\mathrm{cap}_j$.
A \emph{load vector} has one entry per bin $j$ on the grid of nonnegative multiples of $\delta\,\mathrm{cap}_j/(2n)$ up to $(1+12\delta)\mathrm{cap}_j$.
On adding a set of items to a bin we round its total cost up to the grid and add that amount to the entry.
We add vectors already on the grid without further rounding.
For a zero capacity we allow only zero cost and use only the entry zero.
Discard transitions exceeding any entry bound.
Disjointness gives at most $n$ nonempty additions per bin, so the recorded load exceeds the true load by at most $\delta\,\mathrm{cap}_j/2$.

\begin{theorem}[Relaxed solver]\label{thm:relaxed}
For fixed $d,b$ and $\epsilon\in(0,1)$, and every sufficiently small $\delta>0$ with $1/\delta\in\Z$, the following holds.
Given a pool partition and an instance of \StackP with at most $d$ stacks, none isolated, at most $b$ bins and at most $n$ items, an algorithm computes a $12\delta$-relaxed feasible solution respecting the partition.
Its profit is at least $(1-\epsilon)P$ for every solution of profit $P$ respecting the partition, feasible on the stacks and of load at most $(1+\delta)^2\mathrm{cap}_j$ in every bin $j$.
The running time is $n^{O(1)}$ times a polynomial in the encoding length.
\end{theorem}

\begin{proof}
Choose $b_0,k$ large enough and $0<\delta\le1/10$ small enough, with integral reciprocal, that $(1-\delta)(1-\xi-5/k)\ge1-\epsilon$.
Use $R_1,R_2,R_3$ from \cref{lem:outer,lem:inner}.
Both tables start with only the stated initial entry, of profit zero.
At every step retain the most profitable feasible filling found for each state, with pointers for reconstruction.
Use the projection and merging rule of \cref{sec:skeleton} in both tables.

\emph{The inner dynamic program.}
Its input is an outer transition skeleton $\Gamma$ of size at most $2R_2$, a vertical description $\mathcal D$, a set $J'\subseteq J_{\hor}$ activated in this outer transition and a residue $\varrho'$ defining the height blocks $1,\dots,Z'$ of $J'$.
The lists are the horizontal elementary intervals of the new part of $\Gamma$, as in \cref{sec:inner}.
A state consists of
\begin{itemize}
  \item a cut $c'\in\{0,\dots,Z'+1\}$ and a refinement of $\Gamma$ dividing each new segment into alternating done and pending segments with at most $R_3$ additional points, using $\calU'_s$ on horizontal stacks and $\calU_u$ on vertical stacks,
  \item a set $\Xi$ of \emph{reserved} colors of $\mathcal D$, and a load vector.
\end{itemize}
Only the new segments of $\Gamma$ can be subdivided.
The stored filling covers the done segments. Its real vertical steps use distinct colors in $\Xi$, possibly a proper subset.
Its real horizontal steps use packets from the processed blocks of $J'$, and its bins hold the corresponding horizontal $Q_j$ sets.
Initially $c'=0$, all new segments are pending, $\Xi=\emptyset$ and the load vector is zero.

For a transition to cut $c'$ from $c'-1$, enumerate the allowed pairs of refinements with their common transition skeleton inside the new segments of $\Gamma$. Use distinct labels for the inner transition and the unchanged segments of $\Gamma$.
Enumerate $\Xi'\supseteq\Xi$ among the vertical colors, and a description $\mathcal D'$ from \cref{lem:packets} for block $c'$ of $J'$ with the specified lists.
At $c'=Z'+1$ take the empty description.
Add the sets $Q_j$ of $\mathcal D'$ to the bins and their rounded costs to the vector.
In the transition skeleton declare the segments changing from pending to done free, and all others blocked.
Use the following colors in \cref{lem:colored}, with the coordinate sets of the inner states.
\begin{itemize}
 \item Each color of $\mathcal D'$ is allowed in the free elementary intervals contained in the list of that color.
 \item Each vertical color in $\Xi'\setminus\Xi$ is allowed in all free elementary intervals of its stack.
\end{itemize}
Use distinct color names for the two descriptions.
Skip a failed call. Otherwise glue the returned filling and the new bin sets to the stored filling and merge the segments as prescribed.
Reserve all of $\Xi'$ even if some offered colors go unused.
This prevents a repeated vertical color. The horizontal items occur in disjoint blocks, and in each description the different colors and the bin assignments use disjoint items.
Thus the resulting filling is feasible.
At cut $Z'+1$ require all new segments to be done and return the best filling for each attained load vector, maximizing over the reserved sets.

\emph{The outer dynamic program.}
For each residue $\varrho$ take the width blocks $1,\dots,Z$ of $J_{\ver}$.
A state consists of a cut $c\in\{0,\dots,Z+1\}$, a summary of size at most $R_2$ with coordinates in the outer sets $\calU_s$, an activation set $W$ and a load vector.
For $1\le c\le Z$ allow all unions of at most $R_1$ intervals $(\alpha,\alpha']$ with $0\le\alpha<\alpha'$ in $\mathcal A$.
Initially $c=0$, $W=\emptyset$, each edge has one pending segment and the load vector is zero.
Require $W=(0,\infty)$ at cut $Z+1$.
The stored filling covers the done segments and uses only vertical items from processed blocks and horizontal items of width in $W$.

From cut $c-1$ to $c$ enumerate all allowed summary transitions with transition skeleton $\Gamma$, all admissible pairs $W\subseteq W'$ and the descriptions $\mathcal D$ of vertical block $c$ (the empty description at $Z+1$).
For every inner residue $\varrho'$ run the inner program for $\Gamma,\mathcal D$ and
\[
  J'=\{i\in J_{\hor}:w_i\in W'\setminus W\}.
\]
For each returned filling, add its load vector and the rounded costs of the vertical sets $Q_j$ of $\mathcal D$ to the source vector.
Glue this filling and the vertical bin assignments to the stored filling, adding their profits, and merge to the target summary.
The different vertical blocks are disjoint, as are the successive differences $W'\setminus W$ along any sequence of transitions.
Within the transition the vertical options are disjoint from the vertical bin sets. Hence no item is repeated.

Take the best terminal filling over all residues with one done segment per edge.
Expand packets, remove ghosts and tighten all real steps. This preserves the profit and can only reduce the coordinates read in the length tests.
The load vector bounds the actual loads, proving $12\delta$-relaxed feasibility.

\emph{Bounds on the colored calls.}
Let $\kappa_0$ bound the color coefficient of \cref{lem:packets} for both applications, using up to $\max\{d,R_{\mathrm L}\}$ lists.
Choose a constant $\kappa$ such that
\[
 \ceil{\kappa\log(2n)}\ge 2\kappa_0\log(2n)+R_{\mathrm L}+d .
\]
Every call uses at most two such palettes, and the common refinement has at most $2R_2(2R_3+1)$ segments per edge.
These are the bounds used in \cref{lem:colored} with accuracy $\delta$.

\emph{Profit and loads.}
Let $Y$ be any comparison solution in the statement, of profit $P$.
Take $X$, its descriptions and the activation sets from \cref{lem:outer}, and take the fillings $X^{(c)}$ for its successive transitions from \cref{lem:inner}.
The combined bin assignments consist of the vertical bin items of $X$ and the horizontal bin items of the $X^{(c)}$.
The horizontal bin items of $X$ serve only as the reference for the latter.
Consequently the combined cost in bin $j$ satisfies
\[
 \begin{aligned}
 \Lambda^{\ver}_j(X)+\sum_c \operatorname{load}_j(X^{(c)})
 &\le(1+7\delta)\bigl(\Lambda^{\ver}_j(Y)+\Lambda^{\hor}_j(Y)\bigr)\\
 &\le(1+7\delta)(1+\delta)^2\mathrm{cap}_j
 \le(1+11\delta)\mathrm{cap}_j .
 \end{aligned}
\]
The last bound uses $\delta\le1/10$.
After upward rounding the final vector and all its nonnegative partial sums fit the table bounds.

Fix $c$. By~\ref{iw:sum}, the inner summaries of $X^{(c)}$ together with the colors of the vertical real steps already done and the rounded horizontal loads form possible inner states.
Consecutive summaries satisfy the transition rule. Offer exactly the additional vertical colors of the witness at this transition, together with the witness horizontal description.
The steps of inner stage $c'$ constitute a feasible colored filling.
Every nonpadding step is a chosen packet position of one of the two descriptions, even if subsequently replaced by a ghost.
There was at most one chosen packet per color, and there are at most $R_{\mathrm L}+d$ paddings.
Thus the witness fits the step bound of \cref{lem:colored}.
Induction over $c'$ now gives at each of these states a value at least $(1-\delta)$ times the profit of the witness steps already done, plus the full profit of the processed horizontal bin sets.
Indeed, a better source filling can be substituted by \cref{sec:skeleton}, and unused reserved colors cannot be required by a later witness transition.
The call approximates only the new step profit.

By~\ref{ow:W} and~\ref{ow:sum} the outer summaries and activation sets of $X$ are likewise enumerated.
At each outer cut use the cumulative rounded loads just described.
Writing $p(X^{(c)})$ for the profit of the filling, induction over these cuts adds at least $(1-\delta)p(X^{(c)})$ and the full profit of the vertical bin sets at each stage $c$.
Hence the terminal value is at least
\[
 \begin{aligned}
 &(1-\delta)\bigl(p_{\ver}(X)+r\,p_{\hor}(X)\bigr)\\
 &\quad\ge(1-\delta)r\bigl(p_{\ver}(Y)+(1-1/k)p_{\hor}(Y)\bigr)\\
 &\quad\ge(1-\delta)(1-\xi-5/k)P\ge(1-\epsilon)P ,
 \end{aligned}
\]
where the first expression uses~\ref{iw:profit} and the first inequality uses~\ref{ow:profit}.

\emph{Running time.}
The vertical packet descriptions and the input heights determine the outer coordinate sets.
These determine the activation endpoints, the possible pairs of activation sets, and in turn the inner packet and coordinate sets. Each step produces polynomially many values by \cref{lem:packets,lem:rounding}, and the number of such steps is independent of the number of blocks.
Summaries and their transition skeletons use a bounded number of coordinates.
Each vector has at most $b$ entries with $O(n/\delta)$ possible values each, and a reserved set has at most $2^{\kappa_0\log(2n)}$ possibilities.
Each program has polynomially many states and transitions, enumerating descriptions one block at a time.
Each outer transition runs polynomially many inner programs, each using polynomially many calls to \cref{lem:colored}.
All numerical guesses use input values, sums, grid multiples and powers of rational numbers of polynomial binary length.
In particular the geometric profit and density grids have $O(\log(2n))$ levels up to constant factors, and the amounts added to load vectors are rounded only once.
All arithmetic therefore has polynomial bit complexity.
\end{proof}

\subsection{Exact Capacities}\label{sec:repair}

It remains to choose the pools and to repair the bins.

\begin{theorem}[\StackP]\label{thm:stack}
Let $d$, $b$ and $\epsilon\in(0,1)$ be constants.
There is an algorithm that, given an instance of \StackP with at most $d$ stacks, $b$ bins and $n$ items that satisfies the two hypotheses of \cref{lem:pools}, computes a feasible solution of profit at least $(1-\epsilon)$ times the optimum in time $n^{O(1)}$ times a polynomial in the encoding length.
\end{theorem}

\begin{proof}
First convert each isolated stack $s$ to a bin of capacity $T_s$.
Keep exactly the eligible items with $\len_i\le L_s$ and give them cost $\thi_i$ in that bin.
This preserves the optimum, since after enforcing exact capacities the assigned items can be listed in any order.
The new bins have a permitted cost type, and removing stacks cannot create ambiguous items.
Use the resulting constant bin bound in the following algorithms.

Let $h=\ceil{4/\epsilon}$ and choose $\delta\le\epsilon/100$ with integral reciprocal small enough for \cref{thm:relaxed} at accuracy $\epsilon/4$.
Fix an optimal solution.

\emph{Heavy items.}
For each bin $j$, guess the set $H_j$ of its first $h$ items in order of decreasing profit, breaking ties by increasing index, or the entire set if it has fewer than $h$.
Reject guesses with ineligible items, overlaps or costs exceeding the bin capacities.
Fix these assignments, remove the guessed items and subtract their costs from the respective capacities.
If $\abs{H_j}<h$ close that bin to further assignments.
Otherwise retain for $j$ only eligible items following the last guessed item in that order.
There are $n^{O(1)}$ guesses.
For the correct guess the remaining part of the optimum is feasible for this \emph{residual} instance, and any item still eligible for $j$ has profit at most $p(H_j)/h$.

\emph{Pools and relaxed solution.}
Apply \cref{lem:pools} with accuracy $\delta$ to the residual instance.
The eligibility restrictions at bins preserve its hypotheses. Use the residual capacities in every subsequent load computation.
Run \cref{thm:relaxed} on each enumerated partition and keep the most profitable result for this heavy-item guess.
For the correct guess, \cref{lem:pools} supplies a comparison solution preserving at least a $1-18\delta$ fraction of the remaining optimum with bin loads at most $(1+\delta)^2$ times the residual capacities.
Thus the relaxed solution loses at most an $18\delta+\epsilon/4\le\epsilon/2$ fraction of the remaining optimum.

\emph{Repair.}
For each residual bin $j$ of load $\Lambda>\mathrm{cap}_j$ we have $\mathrm{cap}_j>0$.
Remove positive-cost items in order of non-decreasing profit per unit cost until the bin fits.
The items before the last removal have cost less than $\Lambda-\mathrm{cap}_j\le12\delta\Lambda$ and the smallest ratios. Their profit is therefore at most $12\delta$ times the profit in that bin.
The last item has profit at most $p(H_j)/h\le(\epsilon/4)p(H_j)$.
After adding back the heavy items, the total loss in this repair is at most an $\epsilon/4+12\delta\le\epsilon/2$ fraction of the combined profit before repair.
Restore the isolated stacks and return the best repaired solution over the guesses.
For the correct guess the two retained fractions give at least $(1-\epsilon/2)^2\ge1-\epsilon$ times the optimum.
\end{proof}

\section{Colored Fillings on Paths and Cycles}\label{sec:cycles}

In this section we prove \cref{lem:colored}.
Let an instance of the colored filling problem (\cref{def:colored}) be given, and let $M\coloneqq\ceil{\kappa\log(2n)}$ bound the number of steps and the number of colors.
We work with at most $M$ steps. Reject instances missing a mandatory endpoint, and report infeasibility within this bound if no feasible shape is found. In the analysis, fix an optimal filling subject to the step bound, the \emph{reference}.

\subparagraph*{Guessing the shape.}
Guess the number of steps in every free elementary interval and the interleaving in each free segment. The shape specifies ranks and the interval and segment incidences of each rank. In particular these incidences are specified even for a step that will receive charge zero. A rank may later be filled either by a ghost or by a real option. The choice is made by the dynamic program.
There are boundedly many intervals and segments, so the counts have at most $(M+1)^{O(1)}$ choices. Each step occurs on at most two edges, and each interleaving is a binary word. Thus there are $2^{O(M)}=n^{O(1)}$ shapes. Reject inconsistent counts and unfilled positive intervals.
For a fixed shape the steps of a stack $s$ are numbered $1,\dots,d_s$ in axis order and identified by their stack and rank.
For every edge $\{s,u\}$, the interleavings of its free segments, in the order of the segments, form one linear order of all steps of $s$ and $u$, the \emph{edge order}.
We choose after each rank a coordinate from $\calU_s$ within its elementary interval, endpoints included. A step starts at the preceding coordinate, except that the first rank of each interval starts at its prescribed left endpoint. Its increment is nonnegative for a ghost and at least the thickness for a real option. The last coordinate of an interval must be its right endpoint. A real option must be allowed in its interval, use a previously unused color and pass its length test. Erase zero ghosts only after constructing the filling.
The value that a step $j$ of $s$ reads on the edge $\{s,u\}$ is
\begin{equation}\label{eq:read}
  x_{u,j}=\max\{y^{-}_{u}(j),\ y^{\mathrm{seg}}_{u}(j)\},
\end{equation}
where $y^{-}_u(j)$ is the coordinate of $u$ after its last step that precedes $j$ in the edge order (the term is omitted if there is no such step), and $y^{\mathrm{seg}}_u(j)$ is the coordinate of $u$ at the first point of the segment that contains $j$.

\subparagraph*{The precedence graph.}
Let $\mathcal{H}$ be the directed graph on the steps that has an arc from every step to its successor in each edge order.
(The order of the steps of a stack is contained in the edge orders.)

\emph{The acyclic case.}
Suppose that $\mathcal{H}$ is acyclic, and process the steps in a topological order.
When a step $j$ of $s$ is processed, the steps of a neighbor $u$ that have been processed are exactly those that precede $j$ in the edge order: the earlier ones are predecessors of $j$, and the later ones are successors.
Hence~\eqref{eq:read} can be evaluated from the current coordinate of $u$.
At each prefix store the maximum profit for each vector of last coordinates and set of colors used so far. Initially there is no previous rank and the profit is zero and the used set is empty. Try a ghost and every allowed option, with each legal next coordinate, using the interval convention above. Update by adding the profit of the chosen option (zero for a ghost). The segment-start term in~\eqref{eq:read} accounts for any blocked gap, even if no rank of the neighbor has yet occurred. Thus identical states have identical continuations.
At each prefix there are at most $2^M\prod_s(1+\abs{\calU_s})$ states. There are boundedly many stacks and $2^M=n^{O(1)}$.

If the graph of the stacks is a path $s_1,\dots,s_g$, then $\mathcal{H}$ is acyclic: a linear order of all steps that is compatible with all edge orders is obtained by starting with the edge order of $\{s_1,s_2\}$ and inserting, for $q=3,\dots,g$, the steps of $s_q$ according to the edge order of $\{s_{q-1},s_q\}$, each immediately before the next step of $s_{q-1}$ in that order (or at the end).
So for paths the lemma holds, even with $\delta=0$.
Different connected components of the graph of the stacks are processed one after the other; only the set of the used colors is passed on.

\subparagraph*{Strongly connected components.}
In general, we process the strongly connected components of $\mathcal{H}$ in a topological order of its condensation, again with the coordinates of all stacks and the set of the used colors as state between two components.
A component with one step is processed as above.
Let $Z$ be a strongly connected component with more than one step.
\begin{itemize}
  \item The steps of $Z$ on a stack have consecutive ranks. If $x$ and $z$ are in $Z$ and $x$ precedes $y$ precedes $z$ on that stack, an incident edge order gives paths from $x$ to $y$ and from $y$ to $z$. Since $z$ reaches $x$, also $y\in Z$.
  \item $Z$ contains steps of all stacks of a cycle $s_1,\dots,s_g$ of the graph of the stacks: otherwise the stacks that $Z$ meets would induce paths, and the insertion argument above would give a linear order of the steps of $Z$ compatible with all arcs inside $Z$.
  \item Let $j\in Z$ be a step of $s$ and $u\sim s$. Every step $v\notin Z$ of $u$ that precedes $j$ in the edge order lies in an earlier component, and its rank is below the ranks of the steps of $Z$ on $u$ (otherwise $v$ and a step of $Z$ would be mutually reachable). Conversely, every step $v$ of $u$ below the ranks of $Z$ precedes $j$ in the edge order, for the same reason. Hence the value~\eqref{eq:read} is determined by the coordinates of the steps of $Z$ on $u$ before $j$ and by the coordinate of $u$ in the state before $Z$.
\end{itemize}
So it suffices to solve the following problem for every pair of states before and after $Z$: compute the best transition for the steps of $Z$ under each of the residue restrictions defined below.
We only count the steps of $Z$ now; let $d_i\ge1$ be the number of steps of $Z$ on $s_i$, and let indices of stacks be taken modulo $g$.

\subparagraph*{Unrolling a component.}
For every stack $s_i$, the first step of $Z$ on $s_i$ has an incoming arc from a step of $Z$.
This step lies on a neighbor of $s_i$, so on one of the two edges at $s_i$, the first step of the neighbor precedes the first step of $s_i$; we say that this edge \emph{points to} $s_i$.
Every edge points to at most one of its two stacks, and there are $g$ edges and $g$ stacks, so every edge points to exactly one stack and every stack has exactly one edge pointing to it.
Hence we can number the stacks around the cycle such that, for every $i$, the edge $\{s_i,s_{i+1}\}$ points to $s_i$: the first step of $s_{i+1}$ precedes the first step of $s_i$ in their edge order.

For $0\le a<d_i$ let $f_i(a)$ be the number of steps of $s_{i+1}$ that precede the step of rank $a+1$ of $s_i$ in their edge order, and let $f_i(d_i)\coloneqq d_{i+1}$.
Then $f_i$ is non-decreasing, $f_i(0)\ge1$, and the first $a$ steps of $s_i$ together with the first $f_i(a)$ steps of $s_{i+1}$ form a prefix of the edge order.
Let $F\coloneqq f_g\circ\dots\circ f_1\colon\{0,\dots,d_1\}\to\{0,\dots,d_1\}$.

\begin{claim}\label{cl:F}
$F(a)>a$ for every $a<d_1$.
\end{claim}

\begin{claimproof}
We have $F(0)\ge1$.
Suppose that the claim fails and let $a$ be the smallest number with $F(a)\le a<d_1$.
Then $a\ge1$ and $F(a-1)\ge a$, so $F(a)=a$ by monotonicity.
Let $a_1\coloneqq a$ and $a_{i+1}\coloneqq f_i(a_i)$ for $i\in[g]$; then $a_{g+1}=a_1$.
The set $Z'$ of the first $a_i$ steps of every stack $s_i$ is a prefix of every edge order, so no arc leads from $Z\setminus Z'$ to $Z'$.
Since $0<a<d_1$, both sets are nonempty, which contradicts the strong connectivity of $Z$.
\end{claimproof}

Let $u_0\coloneqq0$ and $u_{t+1}\coloneqq F(u_t)$; by \cref{cl:F}, there is $\varGamma\le d_1$ with $u_\varGamma=d_1$.
Put $a^{-1}_i=0$ and $a_1^{\varGamma+1}=d_1$. For $0\le t\le\varGamma$ put $a^t_1=u_t$ and $a^t_{i+1}=f_i(a^t_i)$ for $1\le i<g$. Thus $f_g(a^t_g)=a^{t+1}_1$, including at the terminal rank.
The \emph{fragment} $B_{i,t}$ consists of the steps of $s_i$ with ranks in $(a^{t-1}_i,a^t_i]$.
Arrange the fragments in the sequence
\begin{equation}\label{eq:fragments}
  B_{1,0},B_{2,0},\dots,B_{g,0},\ B_{1,1},B_{2,1},\dots,B_{g,1},\ \dots,\ B_{1,\varGamma},\dots,B_{g,\varGamma}.
\end{equation}
For $i<g$, the pairs $(a^t_i,a^t_{i+1})$, $t=0,\dots,\varGamma$, are prefixes of the edge order of $\{s_i,s_{i+1}\}$, so this edge order is the concatenation of interleavings of $B_{i,t}$ and $B_{i+1,t}$ for $t=0,\dots,\varGamma$.
The pairs $(a^t_g,a^{t+1}_1)$ are prefixes of the edge order of $\{s_g,s_1\}$, so this edge order is the concatenation of interleavings of $B_{g,t}$ and $B_{1,t+1}$ (where $B_{1,0}$ is empty and $B_{g,\varGamma}$ stands alone).
Consequently, every fragment is interleaved only with its predecessor and its successor in the sequence~\eqref{eq:fragments}, and the variable term $y^-_u(j)$ in~\eqref{eq:read} comes from a rank of that adjacent fragment or its starting cut. The prescribed segment start may dominate this term across a blocked gap.
See \cref{fig:unroll}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.22cm,y=0.93cm,font=\small,
 frag/.style={draw=blue!60!black,fill=blue!6,rounded corners=1pt,minimum width=1.24cm,minimum height=0.58cm,inner sep=1pt},
 link/.style={thick,blue!60!black}]
\foreach \i in {1,2,3,4} {
  \node[frag] (a\i) at ({1.55*(\i-1)},1) {$B_{\i,0}$};
  \node[frag] (b\i) at ({1.55*(4-\i)},0) {$B_{\i,1}$};
  \node[frag] (c\i) at ({1.55*(\i-1)},-1) {$B_{\i,2}$};
}
\node[frag,fill=white,draw=gray] at (a1) {$\emptyset$};
\node[frag,fill=orange!22,draw=orange!70!black] at (c1) {$B_{1,2}$};
\foreach \i/\j in {1/2,2/3,3/4} {
 \foreach \r in {a,b,c} {\draw[link] (\r\i)--(\r\j);}
}
\draw[link,dashed] (a4.east) -- ++(.42,0) |- (b1.east);
\draw[link,dashed] (b4.west) -- ++(-.42,0) |- (c1.west);
\draw[link,dashed] (c4.east) -- ++(.42,0) node[right] {$\cdots$};
\end{tikzpicture}
\caption{Pairs of fragments on a cycle of four stacks, read across successive rows in alternating directions. Solid links are within a round. A dashed link joins $B_{4,t}$ to $B_{1,t+1}$. Each link represents a single interleaving. Dependencies that cross between consecutive interleavings on an original edge are replaced by fixed boundary coordinates. The highlighted fragment illustrates a separator for residue zero modulo two.}
\label{fig:unroll}
\end{figure}

\subparagraph*{Separators.}
Put $\beta=\ceil{1/\delta}$. For a residue $\varrho$ modulo $\beta$, require every rank in each $B_{1,t}$ with $t\equiv\varrho\pmod\beta$ to be a ghost. Use these fragments as \emph{separators}, adding the empty $B_{1,0}$ and an empty sentinel $B_{1,\varGamma+1}$ at the end if necessary. Empty fragments keep their place. There are fewer than $g\beta$ intervening fragments between consecutive separators.

For fixed endpoints a ghost separator may be filled greedily. At each internal rank use the least admissible coordinate at least its start, subject to the prescribed interval and its mandatory right endpoint if this rank ends an interval. Keep the final coordinate fixed. Reject inconsistent guesses. This rule never increases an intermediate coordinate of a feasible separator with those endpoints, by induction over its ranks. It preserves all endpoint constraints, and by~\eqref{eq:read} can only help real steps on other stacks.

\subparagraph*{A dynamic program over separators.}
A cut at a rank records the coordinate after that rank, with the incoming component coordinate used at rank zero (use zero if no preceding rank exists). A jump to the beginning of a later elementary interval is prescribed separately. In particular, cuts at the same rank share a value, including across empty fragments. Fix the incoming and outgoing component states. At a separator $B_{1,t}$ record
\begin{itemize}
 \item its two cut values on stack $s_1$,
 \item the cut values on each other stack $s_i$ at rank $a_i^{t-1}$, and
 \item the exact set of colors already used before the separator.
\end{itemize}
Use the incoming and outgoing data at the two sentinels. Validate the separator by the greedy rule. For consecutive separator states, guess the cut values at the ends of every intervening fragment, respecting the two states, all shared ranks and all required interval ends. These $O(g\beta)$ choices of coordinates give polynomially many possibilities.

With the cuts fixed, use a separate copy of the axis for each intervening fragment. Build a new precedence graph as follows.
\begin{enumerate}
\item Keep rank order inside each copy.
\item For every pair of consecutive copies retain the order of its single pair interleaving from~\eqref{eq:fragments}. Include only arcs internal to that word. In particular omit \emph{all} arcs crossing between successive pair interleavings of an original edge, even if the two ranks are on different stacks.
\end{enumerate}
The copies form a path, so the insertion argument gives a topological order. To justify the omissions, consider a rank in the first copy of a pair. Its preceding neighbor ranks on this edge consist of a fixed prefix, ending at the starting cut of the other copy, followed by precisely the ranks of the other copy already processed in the pair. Thus its reading is the maximum in~\eqref{eq:read} using the other copy's current cut value, initialized at its starting cut. The same holds for the second copy. An empty copy supplies just its cut value. At a separator the shape specifies exactly how many of its ranks precede the query, so the greedy separator provides that reading. The exterior end of the sequence uses the corresponding component boundary. No omitted arc is needed for a length test.

Use the acyclic program with one current cut value per copy and a common set of colors. Enforce all guessed ending cuts and both color states. Guessed cuts respect rank order on the original stacks, so concatenation restores the original shape and the same readings. Conversely any feasible filling with those endpoints and canonical separators can be processed in this order. The separator table maximizes the sum of the intervening profits. It is exact for each fixed residue with the ghost restriction. Enumerate residues independently in each nontrivial component.

\begin{proof}[Proof of \cref{lem:colored}]
For the reference, choose in each nontrivial strongly connected component a residue minimizing profit on its separators. Every rank of its first stack is counted in one residue, with the extra sentinels empty. The loss is at most $1/\beta$ of the profit of the component. Replace these ranks by ghosts of the same charges, then use the greedy coordinates. Endpoint values, ranks, interval incidences, edge orders and hence the component graph are unchanged. The set of used colors can shrink. Denote the resulting feasible filling by $Y$.

In the enumeration of the shape of $Y$, induct over the components using the boundary coordinates and the \emph{actual} color sets of $Y$. Initially the assertion holds with value zero. The choice in $Y$ on the next component is available from the corresponding state, since only its incoming cuts and already used colors matter. The exact local table for its chosen residue, or the singleton update, attains at least that increment at the outgoing state of $Y$. Thus the final value is at least $p(Y)$, which is at least $(1-\delta)$ times the reference profit. This also proves detection of infeasibility within the step bound. Conversely all returned steps pass the original tests and colors are used at most once.
The number of shapes is polynomial. For each shape a table uses $O(g\beta+d)$ coordinates and a subset of at most $M$ colors. Enumeration of its transitions, including options and guessed boundary values, is polynomial for fixed parameters.
\end{proof}

\section{Putting It All Together}\label{sec:together}

By \cref{thm:structure}, a near-optimal structured packing exists, and by \cref{thm:stack} we can solve \StackP.
What is missing is a way to find the structure: its strips, auxiliary rectangles and containers have real side lengths.
We show that all of them may be taken from sets of polynomial size, and that the layout can then be found by linear programming.

\subparagraph*{Candidate values.}
Let $W_I,H_I$ be the sets of input widths and heights, respectively. For a finite set $\Theta$ and an integer $\varkappa$, let $\Theta^{(\varkappa)}$ consist of all sums of at most $\varkappa$ elements of $\Theta$ plus an integer multiple $f\vartheta$ with $\vartheta\in\Theta$ and $0\le f\le n$. Repetitions are allowed. We recall the inward rounding argument of~\cite{FiveThirds26}, including the area slack needed by the algorithm. Its one-dimensional part follows~\cite[Lemma~60]{GalvezGIHKW21}.

\begin{lemma}[Inward rounding]\label{lem:inward}
Let $\zeta\in(0,1)$, let $\varkappa\ge1/\zeta$ be an integer and let $\sigma\in(0,1/12)$.
Let $X\ne\emptyset$ be a set of items packed in a container $C$, where, if $C$ is an area container, its smallness is at most $\sigma$.
Then there are a set $X'\subseteq X$ with $p(X')\ge(1-\max\{\zeta,6\sigma\})p(X)$ and a container $C'\subseteq C$ with the same lower left corner, width in $W_I^{(\varkappa)}$ and height in $H_I^{(\varkappa)}$, in which $X'$ is packed. The type stays the same, except that an area container may become horizontal, vertical or an area container with smallness $\sigma'=\sigma/(1-\sigma)$ satisfying $\area(X')\le(1-2\sigma')\area(C')$.
\end{lemma}
\begin{proof}
For a singleton use its exact dimensions. In a horizontal container use the maximum width and put $m=\ceil{1/\zeta}$. Sum the heights exactly if there are at most $m$ items. Otherwise let $D$ consist of the $m$ tallest, $j$ be a least profitable item in $D$, and $R=X\setminus D$. Omit $j$ and take height
\[
 \sum_{i\in D\setminus\{j\}}h_i+
 h_j\left\lceil\frac{\sum_{i\in R}h_i}{h_j}\right\rceil .
\]
The multiplier is at most $\abs{R}$, and the extra height from rounding is covered by the omitted item. Its profit is at most $\zeta p(X)$. Transpose for vertical containers.

Let the area container have dimensions $a,b$ and let $w,h$ be the maximum item width and height in it. If $a>nw$, use a vertical container of dimensions $nw,h$ and keep every item. The case $b>nh$ is symmetric. Otherwise take $a'=\floor{a/w}w$, $b'=\floor{b/h}h$. The multipliers are at most $n$, each side retains at least a fraction $1-\sigma$, and relative smallness becomes at most $\sigma'$.
Order items by decreasing profit per unit area and take the shortest prefix of profit at least $(1-6\sigma)p(X)$. Before the last item this prefix has used at most a fraction $1-6\sigma$ of the total item area, by its average density. Since each item has area at most $\sigma^2ab$, the selected area is at most
\[
 (1-6\sigma+\sigma^2)ab\le(1-\sigma)(1-3\sigma)ab
 \le (1-2\sigma')a'b'.
\]
Apply \cref{lem:fits} to this prefix.
\end{proof}

\begin{lemma}[Polynomially many structures]\label{lem:candidates}
For every $\eta\in(0,1/20]$ and $c\in\N$ there are a constant $c'$ and, for every instance, sets $\calL_1,\calL_2,\calL_3$ of numbers that can be computed in polynomial time, such that the following holds.
If the instance has a structured packing with parameters $(c,\eta)$ and profit $P$, then it has a structured packing with parameters $(c',\eta')$, where $\eta'\coloneqq\eta/(1-\eta)$, and profit at least $(1-7\eta)P$ in whose structure
\begin{enumerate}
  \item the side lengths of all containers lie in $\calL_1$, and the items in every area container have total area at most $(1-2\eta')$ times the area of the container;
  \item the side lengths of all auxiliary rectangles lie in $\calL_2$;
  \item every $c_s$ is an input width or height. There are positive $\hat L_s,\hat T_s\in\calL_3$ with $\hat L_s\le L_s$ and $\hat T_s\le T_s$ such that the stack solution is feasible for these smaller spans and budgets in the same layout.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $c'=c$. Remove auxiliary rectangles absent from the lists, including their contents. Remove empty containers and auxiliary rectangles with no contents. Restrict lists and edge orders accordingly. This loses no counted profit. The empty structure covers the case of no items.
\emph{Containers.}
Apply \cref{lem:inward} with $\zeta\coloneqq\eta$, $\varkappa\coloneqq\ceil{1/\eta}$ and $\sigma\coloneqq\eta$ to every nonempty container, and remove the empty ones.
This loses at most a $6\eta$ fraction of the profit in the containers, the new containers lie inside the old ones, and their side lengths lie in $\calL_1\coloneqq W_I^{(\varkappa)}\cup H_I^{(\varkappa)}$.

\emph{Auxiliary rectangles.}
Consider an auxiliary rectangle with its at most $c$ containers.
Any two of them are separated by a vertical or by a horizontal line; fix one such relation for every pair.
In each dimension these directed separation constraints form an acyclic graph. A directed cycle would give a strict increase back to the same coordinate, since dimensions are positive. Choose the earliest coordinates satisfying the constraints by longest paths from a source of coordinate zero, weighting a predecessor by its width or height. Each coordinate is a sum of the corresponding dimensions of other containers and is at most its former value, since that placement was feasible.
All containers then lie in a rectangle with the same lower left corner whose width and height are sums of at most $c$ numbers of $\calL_1$ and are not larger than before.
We replace the auxiliary rectangle by this rectangle; the solution of \StackP stays feasible, since an item of a list may be replaced by a shorter and thinner one.
Let $\calL_2$ be the set of all sums of at most $c$ numbers of $\calL_1$.

\emph{Stacks.}
Choose $c_s$ as the minimum length of an original item in stack $s$ if one is present. The old factor-two condition implies the same condition with this minimum. For a stack containing only auxiliary rectangles use any input width for $c_s$.
Regard the solution of \StackP as a charged solution.
The auxiliary rectangles divide the list of every stack into at most $c+1$ sublists of items of $I$.
Apply \cref{lem:rounding} with $k=\ceil{1/\eta}$, treating each original item as one packet and using $\Theta=W_I\cup H_I$. Use the coordinates relative to the beginning of each sublist. Keep the ghosts replacing marked items, omit any end padding that would restore the former sublist total, and leave the auxiliary steps tight. The lost profit is at most an $\eta$ fraction of the original items in the lists. By property~\ref{pr:prefix}, starting each subsequent sublist at the preceding rounded endpoint never increases an absolute coordinate or a reading.
Remove stacks without a surviving real step, restricting the graph and interleavings. For each remaining stack take $\hat T_s$ to be its final coordinate and $\hat L_s$ the maximum left side of~\eqref{eq:length} over its real steps, including auxiliary steps. These values are positive and at most $T_s,L_s$, respectively. Removing all ghosts and tightening the real steps now gives a feasible ordinary solution for these bounds.
By induction from the first sublist every coordinate used in computing the bounds is a sum of at most $c+1$ elements of $\calU_k(\Theta)$ and at most $c$ elements of $\calL_2$. Put these sums, including zero, in $\calL_3$ and also include $\len+y+y'$ for any two such sums and $\len\in W_I\cup H_I\cup\calL_2$. This includes both bounds, using zero for an absent neighbor. The sets are polynomial in size for fixed $c,\eta$. The object counts have not increased, and the two losses together are at most $7\eta P$.
\end{proof}

\subparagraph*{The algorithm.}
Let $\eps\in(0,1)$ be given (for $\eps\ge1$ we run the algorithm with $\eps=1/2$).
Let $\eta\coloneqq\eps/(4(c_{\mathrm{st}}+8))\le1/20$, let $c=c(\eta)$ be the constant of \cref{thm:structure}, and let $c'$ and $\calL_1,\calL_2,\calL_3$ be as in \cref{lem:candidates}.
After the preprocessing of \cref{sec:prelim}, the algorithm enumerates all \emph{guesses} that consist of
\begin{itemize}
  \item a simple bipartite graph $G$ of maximum degree two with at most $c'$ stacks and, for every stack $s$, an orientation, numbers $c_s\in W_I\cup H_I$ and $\hat L_s,\hat T_s\in\calL_3$, an outer side, and for every edge the ends of the two strips at which the corner lies;
  \item at most $c'$ auxiliary rectangles with side lengths in $\calL_2$, each with a stack;
  \item at most $c'$ containers with types and side lengths in $\calL_1$ (area containers with smallness $\eta'=\eta/(1-\eta)$), each of them free or assigned to an auxiliary rectangle;
  \item for every pair of objects that must be interior-disjoint (two free containers, a free container and a strip, two non-adjacent strips, or two containers in the same auxiliary rectangle), one of the four relations left, right, below, above; and
  \item a value $P_\ast\in\{(1+\eta)^g\,p_{\max}: g=0,\dots,\ceil{\log_{1+\eta}n}+1\}$, where $p_{\max}$ is the largest profit of an item.
\end{itemize}
Restrict all dimensions, spans and thickness budgets to $(0,1]$. Reject incompatible directions, ends and assignments. There are $n^{O_\eps(1)}$ guesses.
For every guess, the algorithm proceeds as follows.

\emph{(1) Layout.}
The first linear program uses the four bounding coordinates of each strip and the lower left coordinates of each free container. Require containment in $K$, longitudinal and transverse lengths at least $\hat L_s,\hat T_s$, respectively, and the guessed separations as weak inequalities. At an edge, impose containment of the neighbor's transverse interval in the long interval of the strip, with the neighbor's outer endpoint equal to the guessed end. Impose these constraints in both directions. The choice of distinct ends for a degree-two stack enforces~\ref{lay:ends} of \cref{def:layout}. All these constraints are linear.
A second linear program uses local lower left coordinates to place the containers in each auxiliary rectangle, imposing containment and the corresponding guessed separations.
If a program is infeasible, the guess is discarded.

\emph{(2) The instance of \StackP.}
The stacks are those of $G$ with the spans $\hat L_s$ and the budgets $\hat T_s$.
Every container is a bin: a horizontal container of size $a\times b$ has capacity $b$, and an item $j$ with $w_j\le a$ is eligible with cost $h_j$; vertical containers are symmetric; an area container has capacity $(1-2\eta')ab$, and an item with $w_j\le\eta'a$ and $h_j\le\eta'b$ is eligible with cost $w_jh_j$; a singleton container has capacity $1$, and every item that fits into it is eligible with cost $1$.
The items are those of $I$, where $j$ is eligible for a stack $s$ if its length in $s$ lies in $[c_s,2c_s]$, and the auxiliary rectangles, each of which has profit $P_\ast$ and is eligible only for its stack.
The instance satisfies both hypotheses of \cref{lem:pools}. Every ambiguous item is original and has length in $[c_s,2c_s]$ on every eligible stack $s$. Each bin uses a single cost function from $\{w,h,wh,1\}$. In the solver we use $\max\{2,n+A\}$ as the bound on the number of items, where $A\le c'$ counts the auxiliary rectangles in the guess.
The algorithm computes a solution with \cref{thm:stack} for the accuracy $\epsilon'\coloneqq\eta/(2c'+2)$.

\emph{(3) The packing.}
The contents of the containers of every auxiliary rectangle that is not in a list are removed.
The lists are realized in the layout by \cref{lem:realize}, with the containers of the auxiliary rectangles inside them, and the containers are filled by \cref{lem:fits}.
The algorithm returns the best packing found, scaled back to the original knapsack.

\mainthm*

\begin{proof}
\emph{Feasibility.}
Every packing produced in step~(3) is feasible: the strips form a layout for the spans $\hat L_s$ and budgets $\hat T_s$, so \cref{lem:realize} applies; the free containers are interior-disjoint from the strips and from each other by the guessed relations; and by the conditions of the bins, \cref{lem:fits} packs the items assigned to a container (an area container with smallness $\eta'<1/2$ receives area at most $(1-2\eta')ab$).

\emph{Profit.}
We may assume $\OPT>0$.
By \cref{thm:structure,lem:candidates}, there is a structured packing with parameters $(c',\eta')$ and profit $P_{\mathrm{ref}}\ge(1-(c_{\mathrm{st}}+7)\eta)\OPT$ that corresponds to a guess: its layout and the positions of its containers satisfy the linear programs, and $P_\ast$ can be chosen with $\OPT\le P_\ast\le(1+\eta)\OPT$, since $p_{\max}\le\OPT\le np_{\max}$.
Consider this guess, and let $A\le c'$ be the number of its auxiliary rectangles.
We may assume that all of them occur in the lists of the structured packing (otherwise remove the others from the guess).
The structured packing is a feasible solution of the instance of step~(2) of value $P_{\mathrm{ref}}+AP_\ast$.
Let the solution computed in step~(2) contain $A'$ auxiliary rectangles and real profit $P'$, so that $P'+A'P_\ast\ge(1-\epsilon')(P_{\mathrm{ref}}+AP_\ast)$.
In step~(3), the contents of $A-A'$ auxiliary rectangles are removed.
The contents of one auxiliary rectangle form a feasible packing on their own, so their profit is at most $\OPT\le P_\ast$.
Hence the returned packing has profit at least
\[
  P'-(A-A')P_\ast\ \ge\ (1-\epsilon')(P_{\mathrm{ref}}+AP_\ast)-AP_\ast\ \ge\ P_{\mathrm{ref}}-\epsilon'\bigl(1+A(1+\eta)\bigr)\OPT\ \ge\ P_{\mathrm{ref}}-\eta\OPT .
\]
Altogether the profit is at least $(1-(c_{\mathrm{st}}+8)\eta)\OPT=(1-\eps/4)\OPT\ge\OPT/(1+\eps)$.

\emph{Running time.}
All parameters are fixed for the requested accuracy. One may use a smaller positive rational accuracy, integer upper bounds for the absolute loss coefficients and a positive rational lower bound for $r_{\mathrm{RA}}$. The following order makes the dependence of the enumeration on these constants explicit.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Parameters chosen & Information used\\
\midrule
$\eta,D,\delta,M$ in \cref{cor:acute} & Accuracy and absolute loss coefficients\\
$r,\sigma,m,\lambda$ in \cref{thm:structure} & $\eta,M$ and the augmentation threshold\\
$\kappa_1$ in \cref{lem:corridors} & $\eta,\lambda$ and the partition bounds of \cref{app:obstacles}\\
$c,c'$ in \cref{thm:structure,lem:candidates} & $\kappa_1,M,m$ and the two augmentation counts\\
$\epsilon'$ and the solver parameters & $\eta,c'$ and the resulting stack and bin bounds\\
\bottomrule
\end{tabular}
\end{center}
In particular, the bound on cuts is fixed before the choice of $\lambda$. Only the resulting count bounds are needed by the algorithm. No description of the near-optimal packing before rounding is required.
The sets $\calL_1,\calL_2,\calL_3$ have size $n^{O_\eps(1)}$, so there are $n^{O_\eps(1)}$ guesses.
For every guess, the linear programs have a bounded number of variables and constraints and coefficients of polynomial encoding length, and \cref{thm:stack} runs in time $n^{O_\eps(1)}$ times a polynomial in the encoding length.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

We obtained a PTAS for weighted two-dimensional geometric knapsack without rotations. The structural reduction turns a near-optimal packing into containers and stacks with pairwise interleavings. The algorithm exploits boundedly many runs at each scale to represent these interleavings with polynomially many states for fixed accuracy.

The dependence of the exponent on $\eps$ is very large. The $k$-Sum lower bound of Kar, Khan and Wiese~\cite{KarKW26} excludes a running time $f(\eps)\,\mathrm{poly}(\Lin)$ under their conjecture. Can the exponent be made polynomial in $1/\eps$, or even linear in $1/\eps$?

A second question concerns arbitrary profits and $90^\circ$ rotations in a square knapsack. Kar, Khan and Wiese~\cite{KarKW26} give a polynomial-time approximation ratio of $190/127+\eps$. The same item could be offered to different stacks with exchanged dimensions, so a scheme would need a way to control its use across orientations. Finally, it would be interesting to investigate whether the shifting and ordering arguments improve approximation factors in three-dimensional knapsack or for independent sets of rectangles.

\section*{Declaration of Generative AI Use}

GPT-6.3 Astra, Claude Fable 5.2, and Deep Review have been used to obtain the result and write the proofs. 
Independent human verification is pending.

\bibliography{references}

\clearpage
\appendix

\section{A corridor partition in the presence of obstacles}\label{app:obstacles}

We prove \cref{lem:obstacles}. The argument below refines a corridor by placing marks on the transverse axes of its strips. In a cycle a mark transported once around the cycle need not return to its starting point. We close the resulting sequence at two inexpensive intervals. This gives another way to handle the spirals in the obstacle construction of~\cite[Appendix~C]{FiveThirds26}, building on~\cite[Appendix~B]{GalvezGIHKW21}.

\subparagraph*{The external input.}
Put $\xi=\delta_{\rm cor}$ and $\alpha=1/\ceil{1/\min\{\eps_{\rm cor},1/2\}}$. For $\xi\ge1$ there are no items or obstacles and one strip suffices. Assume $\xi<1$. We first ignore the obstacles. We need at most $N_0(\alpha,\xi)$ corridors of width at most $\xi$, each with at most $B=2+\ceil{1/\alpha}$ strips. After discarding profit at most $c_0\alpha p(X)$ for an absolute constant $c_0$, every remaining item except at most $N_0(\alpha,\xi)$ crossing items must lie inside one corridor at its given position.

We derive this form of the partition of Adamaszek and Wiese~\cite{AdamaszekW15} from the full conference version of G{\'a}lvez et al.~\cite[Appendix~A, Lemmas~15 and~16]{gálvez2017approximatinggeometricknapsacklpackings}. The definition preceding Lemma~16 bounds the \emph{maximum} thickness over the strips. The use of a fixed placement is explicit in their Appendix~A.7.1. See also~\cite[Lemma~26 and Appendix~B]{GalvezGIHKW21} and~\cite[Lemma~6 of the full version]{KarKW26}.

Take $m=\ceil{2/\xi}$, $\rho=\alpha/m$ and $\gamma=\alpha/m^2$. Designate as crossing every item with shorter side greater than $\gamma/2$. By area, there are at most $2/(\xi\gamma)$ of them. All other items have one side longer than $\xi$ and the other at most $\gamma/2$. If this set is empty a mesh of width at most $\xi$ suffices. Otherwise we may pass to integral data as follows. On each axis map the distinct edge coordinates of these items to rationals within $\gamma/20$, preserving strict order and fixing $0$ and $1$. Interpolate linearly between consecutive coordinates. The map and its inverse move each coordinate by at most $\gamma/20$. Thus the long sides still exceed $\rho$ and the short sides are at most $\gamma$. Clear denominators by a common scaling of the square and scale the rational profits to integers as well.

The prescribed packing is optimal for the instance consisting of just these items. All are skewed for the pair $(\eps_{\rm large},\eps_{\rm small})=(\rho,\gamma)$, the first pair in the proof of Lemma~15 for accuracy $\alpha$ and $f(x)=mx$. There are no intermediate items. Lemma~16 gives the claimed bounds on loss, counts and bends after enlarging $N_0$ to include the designated exceptions. In normalized coordinates its width bound is $\rho$. The strip description immediately following that lemma gives one rectangle for each pair of facing edges. Consecutive rectangles overlap at the turn in the product of their two thickness intervals, with the two exterior chains forming the sides of the turn. An open corridor has one more strip than bends and a closed one has as many strips as bends. Undo the scaling and pull back all edges by the inverse maps. This preserves containment, cuts and the original positions, and each thickness is at most $\rho+\gamma/10<\xi$.

Set the crossing items aside. By \cref{lem:strip-curves} each other retained item is assigned to one strip, is longer than $\xi$ along it and lies in its private region. Throughout this proof, whenever we mark a transverse coordinate in a strip, add to the crossing set all its assigned items whose open transverse intervals contain the mark. There are fewer than $1/\xi$ of them, since their longitudinal intervals have disjoint interiors on this line. All our counts refer to the current assignment. We keep the original position of each remaining item.

\subparagraph*{Refining along matched marks.}
Include the endpoints on every transverse axis. Suppose that at each corner we have chosen an ordered list of points of the boundary curve, including its ends, projecting onto precisely the marks on each of the two axes. A coordinate may repeat. The two corners of a strip must induce the same \emph{set} of marks on it. Split each strip into bands between consecutive distinct marks. We describe how far to extend each band into its two corners.

At one corner take transverse coordinates $x,y$ of the two strips measured from the outer vertex. The curve goes from $(0,0)$ to $(a,b)$ in the corner $[0,a]\times[0,b]$. A band of the first strip runs parallel to the $y$-axis and approaches the corner from the side $y=b$. For consecutive chosen points $(x_0,y_0),(x_1,y_1)$, extend the first band $[x_0,x_1]$ down to $y_0$ if $x_1>x_0$, and extend the second band $[y_0,y_1]$ left to $x_0$ if $y_1>y_0$. Each positive band occurs once on this edge. When both increments are positive the bands share exactly the rectangle
\[
 [x_0,x_1]\times[y_0,y_1],
\]
and the intervening subcurve separates their private regions. When just one increment is positive the band has a straight end here. These rectangles and straight extensions cover the old corner. Indeed, for an interior $x$ of a first band, every height below $y_0$ belongs to an earlier second band and every height above $y_1$ belongs only to the first band. Inside $[y_0,y_1]$ the two are paired. Taking closures deals with endpoints. The old private region on each open band is contained in its extension, so all items still assigned to the band remain inside. The same description applies at the other end independently. Omit zero-area pieces. Only the paired rectangles overlap in positive area, and a band has at most one neighbor at each end. Thus the new pieces form corridors, with no increase of width. This description keeps the cut between coincident sides even when two bands belong to the same new corridor.

A new cycle must follow an old cycle without backtracking, since a band uses each end at most once. In the consistent axis orientations described below, positive pairs match bands in order. One circuit therefore defines an increasing partial injection on the ordered bands of the starting strip. A periodic band is fixed, since a strict increase or decrease would persist under iteration. Hence a new cycle uses just one band of each original strip. Joining the two respective sets of band endpoints through the paired corners gives nested boundary polygons within the old annulus. Each follows the cyclic strip order once, with the two sides separated by positive band widths. Nonconsecutive parts cannot meet across the original boundaries, which are simple and disjoint. An open parent can only give paths.

\subparagraph*{Inserting one prescribed mark.}
If the mark is present already, nothing is required. On an open corridor propagate it in both directions. At a corner choose any curve point with the prescribed projection, and use its other projection on the next strip. Endpoints propagate by the corresponding endpoints. This supplies the matched marks, with at most one extra coordinate per strip.

Now consider a closed corridor of $g$ strips and a mark in its first strip. Orient the transverse axes so every corner curve is nondecreasing. To see consistency, going around the rectilinear centerline, the choice switches between the outer and inner vertex at successive contacts precisely at a change of turn sign. The number of such changes is even. A simultaneous reversal of all axes is still possible. The local rule above always uses coordinates measured from the outer vertex, reversing both axes at a corner if necessary.

Fix a positive integer $L$. For $-L-1\le t\le L+1$ choose coordinates $x_{i,t}$ in strip $i$, with $x_{1,0}$ the given mark, so that
\[
 (x_{i,t},x_{i+1,t})\ \text{lies on corner } i\quad(1\le i<g),\qquad
 (x_{g,t},x_{1,t+1})\ \text{lies on the last corner}
\]
whenever the indices exist. We can make every sequence nondecreasing in $t$, after a possible simultaneous reversal. Here is a justification covering flat portions of curves. Normalize both axes at each corner to $[0,1]$ and parametrize each staircase continuously in order by $z\in[0,1]$. Mix its two coordinates with $(z,z)$ with weight $\nu>0$ on the latter, $\nu<1$. The resulting curves are graphs of increasing homeomorphisms. Composing them around the cycle and iterating forward and backward from the prescribed mark gives the stated finite array. The orbit of an increasing homeomorphism is monotone, and the same direction holds at each intermediate strip. Take a subsequence of constant direction as $\nu$ decreases to zero and a limit of the finite array. Uniform convergence and closedness give the required incidences on the original curves. Only the limiting marks are used.

Write $u_t=x_{1,t}$ and $v_t=x_{g,t}$. On the last curve consider, for $t=-L,\ldots,-1$ and $t=1,\ldots,L$, the rectangle
\[
 D_t=[v_{t-1},v_t]\times[u_t,u_{t+1}].
\]
Its opposite endpoints $(v_{t-1},u_t),(v_t,u_{t+1})$ are on the curve. We can reroute this subcurve via $(v_t,u_t)$ using just two axis-parallel segments. The change is confined to $D_t$. Charge to $t$ the items of strip $g$ whose entire transverse interval is contained in $[v_{t-1},v_t]$ and those of strip~$1$ whose entire interval lies in $[u_t,u_{t+1}]$. Each positive-thickness item is charged at most once. Choose a cheapest negative index $\ell$ and a cheapest positive index $h$. Discard the items charged to those indices and test all four interval endpoints for each of the two chosen rectangles, setting aside crossing items as before. Thus no remaining item of either strip meets the interior of a changed rectangle. These additional tests need not create geometric subdivisions. The two reroutings preserve monotonicity, also when a rectangle degenerates, and together cost at most $2p_Q/L$, where $p_Q$ is the current profit in this corridor.

Use the marks $x_{i,t}$ for $\ell\le t\le h$ and the endpoints on every strip. Keep the indicated pairs on all but the last corner. On the last corner choose, between the endpoints, in order,
\[
 (v_\ell,u_\ell),\qquad
 (v_t,u_{t+1})\quad(\ell\le t<h),\qquad
 (v_h,u_h).
\]
The two new pairs lie on the rerouted curve and the intervening pairs were preserved. Repeated points may be suppressed. The projections are exactly the required marks, including $u_0$. This closes both ends of the sequence without any further propagation. The matched refinement now applies. Each old strip creates at most $2L+2$ bands and uses at most $2L+7$ new transverse tests, including those for the reroutings.

\subparagraph*{All obstacles and the bounds.}
In each original corridor prescribe on every horizontal strip the heights of the horizontal obstacle edges within its transverse range, and on every vertical strip the corresponding vertical edge coordinates. At most $H=2sB$ prescriptions are needed per original corridor. Process them one at a time with $L=\max\{1,\ceil{2H/\alpha}\}$. Each original strip's descendants have disjoint transverse interiors until the obstacles are removed. A new prescription therefore requires at most one insertion in a current corridor, and an earlier prescription remains in force. If there is no band at the prescribed level there is nothing to cut. Writing $p_C$ for the starting profit in an original corridor, the cost is at most $2Hp_C/L\le\alpha p_C$.

In the resulting subdivision every obstacle that meets the interior of a band in positive area occupies its full thickness there, over an interval of its longitudinal axis. Moreover, every corner rectangle has its interior either entirely in the obstacle or disjoint from it, by the prescriptions on both axes. Remove the obstacle portions from all bands. This cuts the bands into rectangles and leaves each surviving corner intact at its prescribed ends. Thus only paths and cycles of thinner strips remain. No retained item is cut, since the items avoid the obstacles. This reasoning also covers edges of obstacles coincident with cuts. If any unused part of the square needs to be covered, subdivide it by the grid of all rectangle edges and a uniform mesh of spacing at most $\xi$. Use each vacant grid cell as a single-strip corridor.

For example, there are at most $B(2L+2)^H$ bands per original corridor before removing obstacles, each yielding at most $s+1$ rectangles afterwards. This bounds the number of bends independently of $\xi$. The number of additional crossing items per original corridor is at most
\[
 H B(2L+2)^H(2L+7)\ceil{1/\xi}.
\]
The mesh and the total number of corridors are bounded in terms of $\alpha,\xi,s$ only. Take $X_{\rm corr}$ to be all items outside the discarded sets and $X_{\rm cross}$ to consist of the original and new crossing items in $X_{\rm corr}$. Summing the additional losses over the disjoint assignments proves \cref{lem:obstacles} with $c_{\rm cor}=c_0+1$.

\end{document}